\pdfoutput=1
\documentclass[12pt,reqno,a4paper]{amsart}

\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,bm,etoolbox}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{xcolor}
\definecolor{LinkBlue}{RGB}{0,51,153}
\definecolor{ReferencePurple}{RGB}{76,29,111}
\usepackage[
  colorlinks=true,
  linkcolor=LinkBlue,
  citecolor=ReferencePurple,
  urlcolor=ReferencePurple,
  pdftitle={Sharp Spatial Integrability for Navier-Stokes Nonuniqueness},
  pdfauthor={Ruiyi Zhang and Xiaoxin Zheng}
]{hyperref}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\makeatletter
\AtBeginDocument{\setlength{\linespacing}{\baselineskip}}
\g@addto@macro\@adjustvertspacing{\setlength{\jot}{5pt}}
\patchcmd{\abstract}{\Small}{\small}{}{}
\renewcommand\section{\@startsection{section}{1}\z@
  {1.1\linespacing\@plus.4\linespacing}{.55\linespacing}%
  {\normalfont\scshape\centering}}
\renewcommand\subsection{\@startsection{subsection}{2}\z@
  {.95\linespacing\@plus.3\linespacing}{.45\linespacing}%
  {\normalfont\normalsize\bfseries}}
\DeclareRobustCommand{\SkipTocEntry}[5]{}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\curl}{\operatorname{curl}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Om}{\Omega_D}
\newcommand{\sn}[3]{\lvert#1\rvert_{#2,#3;d}}
\newcommand{\sless}{\mathrel{\lesssim_{\!*}}}
\newcommand{\nontoc}[1]{\addtocontents{toc}{\SkipTocEntry}\subsection*{#1}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\title[Sharp Spatial Integrability for Navier--Stokes Nonuniqueness]{Sharp Spatial Integrability for\\ Navier--Stokes Nonuniqueness}
\author[R.~Zhang]{Ruiyi Zhang}
\address{School of Mathematical Sciences, Beihang University, Beijing 100191, P. R. China}
\email{ruiyizhang@buaa.edu.cn}
\author[X.~Zheng]{Xiaoxin Zheng}
\address{School of Mathematical Sciences, Beihang University, Beijing 100191, P. R. China}
\email{xiaoxinzheng@buaa.edu.cn}

\begin{document}

\begin{abstract}
On the three-dimensional torus we construct unforced Navier--Stokes flows with any prescribed nonnegative Lipschitz energy of compact support. The same distributional solution belongs to $C_t L^q_x$ for every $1\le q<3$ and to $C_t W^{1,p}_x$ for every $1\le p<3/2$. It starts from rest and lies outside weak $L^3$ whenever the energy is positive. Strong continuity into weak $L^3$ would imply uniqueness from rest. We select short trajectories of Hill's spherical vortex to control cumulative impulses after damped transport and heat evolution. Independent transport and heat times allow us to estimate the diffusion commutator. A cutoff on solenoidal tests confines the vorticity to a ball of radius proportional to the square root of the energy.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

We consider the unforced incompressible Navier--Stokes equations with unit viscosity,
\begin{equation}\label{eq:NS}
 \partial_t\boldsymbol{u}-\Delta\boldsymbol{u}+\Div(\boldsymbol{u}\otimes\boldsymbol{u})+\nabla\pi=\boldsymbol{0},\qquad
 \Div\boldsymbol{u}=0,\qquad (t,\boldsymbol{x})\in\R\times\T^3.
\end{equation}
Here $\T^3=\R^3/\Z^3$ has volume one. The zero solution has a simple uniqueness property. If a solution is continuous into $L^3$ and vanishes at one time, it vanishes at every later time. How close can a solution that starts from rest come to this threshold? We show that it can be continuous into all the spaces strictly below $L^3$, with its entire kinetic energy prescribed.

We work with distributional solutions. Thus $\boldsymbol{u}$ is locally square integrable, is solenoidal, and satisfies
\begin{equation}\label{eq:weak}
 \int_{\R\times\T^3}
 \bigl[\boldsymbol{u}\cdot(\partial_t+\Delta)\boldsymbol{\phi}
             +(\boldsymbol{u}\otimes\boldsymbol{u}):\nabla\boldsymbol{\phi}\bigr]\dd\boldsymbol{x}\dd t=0
\end{equation}
for every smooth solenoidal test field $\boldsymbol{\phi}$ compactly supported in time. We use the conventions
\[
 (\boldsymbol{u}\otimes\boldsymbol{v})_{ij}=u_i v_j,\qquad
 (\nabla\boldsymbol{u})_{ij}=\partial_j u_i,\qquad
 (\Div\mathbf{R})_i=\sum_{j=1}^3\partial_j R_{ij}.
\]
All constructed velocities have spatial mean zero. We normalize the energy and the pressure by
\[
 E_{\boldsymbol{u}}(t)=\int_{\T^3}|\boldsymbol{u}(t,\boldsymbol{x})|^2\dd\boldsymbol{x},\qquad
 \int_{\T^3}\pi(t,\boldsymbol{x})\dd\boldsymbol{x}=0.
\]
With the convention that kinetic energy is half of this integral, one prescribes twice the desired profile for $E_{\boldsymbol{u}}$. There is no energy inequality in the definition. In fact an unforced solution satisfying the global energy inequality from zero initial velocity is identically zero.

\nontoc{Main results}

\begin{theorem}\label{thm:main}
Let $E\in C^\infty_c(\R)$ be nonnegative. There exists a distributional solution of \eqref{eq:NS} such that, for every time $t$,
\begin{equation}\label{eq:profile}
 E_{\boldsymbol{u}}(t)=E(t),\qquad \supp_t\boldsymbol{u}=\supp E.
\end{equation}
The same solution satisfies
\begin{align}
 \boldsymbol{u}\in{}& \bigcap_{1\le q<3}C(\R;L^q(\T^3)),
 \label{eq:spaces-u}\\
 \boldsymbol{u}\in{}& \bigcap_{1\le p<3/2}C(\R;W^{1,p}(\T^3)).
 \label{eq:spaces-grad}
\end{align}
It can be chosen so that
\begin{equation}\label{eq:rough}
 E(t)>0\quad\Longrightarrow\quad \boldsymbol{u}(t)\notin L^{3,\infty}(\T^3).
\end{equation}
\end{theorem}

For example, fix $T>0$ and put
\[
 s(t)=4t/T-2,\qquad
 E(t)=\begin{cases}
 \exp\bigl(-1/(1-s(t)^2)\bigr),& |s(t)|<1,\\
 0,& |s(t)|\ge1.
 \end{cases}
\]
The resulting velocity satisfies
\[
 \boldsymbol{u}(0)=\boldsymbol{0},\qquad E_{\boldsymbol{u}}(T/2)=\e^{-1},\qquad
 \supp_t\boldsymbol{u}=[T/4,3T/4]\Subset(0,T).
\]
For every nonzero $E$ in Theorem~\ref{thm:main} there are uncountably many velocities with the stated properties. Indeed, at a time of positive energy, the spatial translation orbit in $L^2$ is a connected set with more than one element. An invariant field would be constant and hence zero.

The proof of Theorem~\ref{thm:main} uses the Lipschitz continuity of the square root of a nonnegative smooth function of compact support on the whole line. On a closed interval even a smooth nonnegative energy may have a simple zero at an endpoint. We give a second construction to cover this case.

\begin{theorem}\label{thm:local}
Let $E$ be a nonnegative compactly supported Lipschitz function on $\R$. Fix $\boldsymbol{x}_0\in\T^3$ and $c>0$ with
\[
 c(1+\|E\|_\infty)^{1/2}<1/40.
\]
There exists a solution satisfying \eqref{eq:profile} to \eqref{eq:rough} and
\begin{equation}\label{eq:curl-supp}
 \supp\curl\boldsymbol{u}(t)\subset\overline{B(\boldsymbol{x}_0,c\sqrt{E(t)})}
 \qquad(t\in\R).
\end{equation}
Here the support is that of the spatial distribution at the given time.
\end{theorem}

Any nonnegative Lipschitz function on $[0,T]$ admits a compactly supported nonnegative Lipschitz extension to $\R$, obtained by joining the two endpoint values linearly to zero outside the interval. Restriction then gives the prescribed energy on $[0,T]$. The zero initial trace requires exactly $E(0)=0$. Compact temporal support in $(0,T)$ requires $E$ to vanish in neighborhoods of both endpoints. Outside the ball in \eqref{eq:curl-supp}, the velocity is harmonic and may be nonzero.

The exponent $3$ has a direct interpretation in the distributional category. Throughout the paper $L^{3,\infty}$ denotes the spatial Lorentz space with quasi-norm
\[
 \|\boldsymbol{f}\|_{3,\infty}=\sup_{\lambda>0}
 \lambda\,|\{\boldsymbol{x}:|\boldsymbol{f}(\boldsymbol{x})|>\lambda\}|^{1/3}.
\]

\begin{proposition}\label{prop:endpoint}
Let $\boldsymbol{u}$ solve \eqref{eq:NS} in distributions on $(0,T)\times\T^3$ and be strongly continuous from $[0,T]$ to $L^{3,\infty}$ in the displayed quasi-norm. If $\boldsymbol{u}(0)=\boldsymbol{0}$, then $\boldsymbol{u}=\boldsymbol{0}$.
\end{proposition}

We give a self-contained negative Sobolev norm proof in Section~\ref{sec:closing}. It needs no energy inequality. The continuity in Proposition~\ref{prop:endpoint} is important. A uniform bound of the quasi-norm alone does not supply the smallness used in that proof. Since $W^{1,3/2}$ embeds continuously into $L^3$, the same zero-trace obstruction occurs at the endpoint of \eqref{eq:spaces-grad}. We will also obtain
\begin{align}
 \boldsymbol{u}\in{}& C(\R;H^s(\T^3)), && 0\le s<1/2,\label{eq:other1}\\
 \boldsymbol{u}\in{}& C^\alpha(\R;L^q(\T^3)), && 2\le q<3,\quad 0<2\alpha<3/q-1.
 \label{eq:other2}
\end{align}
Proposition~\ref{prop:tail} quantifies the loss at exponent three in terms of the distribution function.

\nontoc{The spatial endpoint and the energy class}

On Euclidean space the natural rescaling and the corresponding change of a mixed norm are
\begin{gather*}
 \boldsymbol{u}_\lambda(t,\boldsymbol{x})=\lambda\boldsymbol{u}(\lambda^2 t,\lambda\boldsymbol{x}),\qquad
 \pi_\lambda(t,\boldsymbol{x})=\lambda^2\pi(\lambda^2 t,\lambda\boldsymbol{x}),\\
 \|\boldsymbol{u}_\lambda\|_{L^s_t L^q_x}
 =\lambda^{1-2/s-3/q}\|\boldsymbol{u}\|_{L^s_t L^q_x}.
\end{gather*}
The last identity uses the rescaled time interval. The spatial endpoint of the scale-invariant line is $s=\infty$, $q=3$. In the energy theory initiated by Leray \cite{Leray} and Hopf \cite{Hopf}, integrability on this line plays a central role in weak--strong uniqueness and regularity. For $q>3$ see Prodi \cite{Prodi} on uniqueness, Serrin \cite{Serrin} on interior regularity and Giga \cite{Giga} on scale-invariant mixed norms. The endpoint regularity theorem of Escauriaza, Seregin and \v{S}ver\'ak \cite[Theorem~1.3]{ESS} concerns Leray--Hopf solutions of the Cauchy problem on $\R^3$ with a bound in $L^\infty_t L^3_x$. The notation in the title of \cite{ESS} denotes a mixed norm. The Lorentz norm in Proposition~\ref{prop:endpoint} is taken in space alone. Local energy inequalities enter a different part of the regularity theory, as in the partial regularity theorem of Caffarelli, Kohn and Nirenberg \cite{CKN}.

For the Cauchy problem, critical spaces also arise from the heat equation. The theories of Fujita and Kato \cite{FK}, Fabes, Jones and Rivi\`ere \cite{FJR} and Kato \cite{Kato} explain the significance of the half derivative in $L^2$ and of the exponent three in Lebesgue spaces. Furioli, Lemari\'e-Rieusset and Terraneo \cite{FLRT} and Lions and Masmoudi \cite{LM} studied uniqueness of mild solutions in the critical Lebesgue class. Lions and Masmoudi also treat very weak solutions on the torus. Okabe and Tsutsui \cite{OT} give related uniqueness criteria for weak mild solutions in weak $L^n$ on $\R^n$. For a comparison with the zero solution on the torus, Proposition~\ref{prop:endpoint} uses a direct energy estimate on one inverse derivative. It determines the upper endpoint for the problem studied here, even without assuming a mild formulation.

The initial value problem in the energy class has recently seen several different nonuniqueness constructions. Jia and \v{S}ver\'ak developed a theory of forward self-similar solutions and related instability of their profiles to nonuniqueness \cite{JS,JSb}. Albritton, Bru\`e and Colombo used an unstable flow in similarity variables to produce distinct Leray solutions with a common force and zero initial velocity \cite{ABC}, and developed a gluing argument in bounded domains \cite{ABCg}. In the unforced problem, Hou, Wang and Yang \cite{HWY} give a computer-assisted construction based on an unstable self-similar profile. George, Yang, Song, Hou and Anandkumar \cite{George} report a formalization of that construction. Hou, Qin, Song and Zhang \cite{HQSZ} give a viscous cascade construction. Their solutions have common nonzero initial data on $\R^3$, are smooth at positive times, and satisfy the energy equality. The bounds of \cite[Theorem~1.1]{HQSZ} include
\begin{gather*}
 \boldsymbol{u}\in C_t L^2_x\cap L^\infty_t L^{3,\infty}_x,\\
 \boldsymbol{u}\in L^s_t L^q_x
 \qquad(1\le s\le\infty,\ 2\le q\le\infty,\ 2/s+3/q>1).
\end{gather*}
The first pair of bounds already implies $C_t L^q_x$ for all $2\le q<3$. Indeed the weak cubic bound extends to every time by $L^2$ continuity and Fatou's lemma, and for $2<q<3$ one can apply the following interpolation estimate to time differences,
\[
 \|\boldsymbol{f}\|_q\lesssim_q \|\boldsymbol{f}\|_2^\lambda\|\boldsymbol{f}\|_{3,\infty}^{1-\lambda},
 \qquad \lambda=6/q-2.
\]
This follows by integrating the smaller of the quadratic and weak cubic distribution bounds for $\boldsymbol{f}$. The value of the initial trace is therefore essential in formulating the sharpness question. At zero trace the energy inequality would preclude every positive energy in Theorem~\ref{thm:main}.

A related distinction concerns smoothness for strictly positive times. Koch and Tataru \cite{KT} proved global existence for small $\mathrm{BMO}^{-1}$ data with uniqueness in a small ball of their solution space. Bourgain and Pavlovi\'c \cite{BP} showed norm inflation in the critical Besov space $\dot B^{-1}_{\infty,\infty}$. Coiculescu and Palasek \cite{CP} produced two solutions smooth for positive times from common critical data. See also the two-dimensional construction of Miao, Nie and Ye \cite{MNYtwo} and the periodic Besov results of Chen, Liu and Yin \cite{CLY}. Fujii \cite{Fujii} treats critical Besov classes on Euclidean space, including nonuniqueness from zero. Cheskidov, Dai and Palasek \cite{CDP} study branching through a singular time by an inverse cascade. These results highlight the roles of the trace topology and the times at which regularity is lost. For instance, if a periodic solution with a strong zero $L^2$ trace were smooth at all positive times, then for $0<s<t$ it would satisfy
\[
 E_{\boldsymbol{u}}(t)+2\int_s^t\|\nabla\boldsymbol{u}(r)\|_2^2\dd r=E_{\boldsymbol{u}}(s).
\]
Letting $s$ tend to zero rules out such a nontrivial evolution. In our construction the loss of critical regularity occurs at every time of positive energy.

\nontoc{Convex integration and concentration}

Scheffer \cite{Sch} constructed a nonzero Euler flow on the plane with compact support in space and time. Shnirelman \cite{Shn} obtained compact temporal support on the two-dimensional torus. De Lellis and Sz\'ekelyhidi introduced the differential inclusion approach to Euler \cite{DL09}, studied admissibility \cite{DL10}, and constructed continuous dissipative flows \cite{DL13}. For background on the differential inclusion and the role of weak closure see \cite{DL12,DL22}. Weak limits can carry oscillations and concentrations, as emphasized by DiPerna and Majda \cite{DM}. Sz\'ekelyhidi and Wiedemann \cite{SW} showed how to generate measure-valued Euler flows of bounded energy by weak solutions.

The prescription of energy in the inviscid problem is closely tied to Onsager's conjecture \cite{Ons}. The commutator estimate of Constantin, E and Titi \cite{CET} gives conservation above the one-third exponent. Isett \cite{Isett} constructed nontrivial Euler flows with compact temporal support below that threshold. At the same exponents, Buckmaster, De Lellis, Sz\'ekelyhidi and Vicol \cite{BDSV} prescribed smooth strictly positive energy profiles. The stationary flows of Daneri and Sz\'ekelyhidi \cite{DS} provide a useful geometric representation of positive stresses. Intermittent variants of concentrated flows occur in the transport equation with Sobolev drifts \cite{MS} and in Baire category methods for convex integration \cite{SS}. We refer to Buckmaster and Vicol \cite{BVS} for the development of these ideas in turbulence.

Viscosity changes the cost of a concentrated perturbation. In the periodic three-dimensional problem, Buckmaster and Vicol \cite[Theorem~1.2]{BV} prescribed smooth nonnegative energy and obtained continuous-in-time control in a positive Sobolev space. In the discussion following that theorem they proposed nonuniqueness in $C_t L^q_x$ for every spatial exponent below three and at least two. Buckmaster, Colombo and Vicol \cite{BCV} constructed solutions with a small singular set of times. Cheskidov, Zeng and Zhang \cite{CZZ} obtained infinitely many global weak solutions with continuous energy for arbitrary solenoidal initial data of finite energy. This fixes the initial field and imposes continuity on the ensuing energy. Miao and Zhao \cite{MZ} treated prescribed energy with a fixed Lebesgue exponent slightly above two using normalized intermittent jets. Theorem~\ref{thm:main} realizes the full intersection in \eqref{eq:spaces-u} with a common energy curve.

Cheskidov and Luo formulated a two-part conjecture on periodic weak solutions in the range $2/s+3/q>1$. In their notation the space at $s=\infty$ is
\[
 X^{\infty,q}([0,T];\T^3)=C([0,T];L^q(\T^3)).
\]
In dimension three, Theorem~\ref{thm:main} gives both conclusions of \cite[Conjecture~1.4 in the preprint]{CL} for $s=\infty$ and $1\le q<3$. Indeed, the compactly supported example above and the zero solution share their initial trace, and the example violates the energy inequality from that trace.

The complementary endpoint of the mixed-norm line concerns the time exponent two. Cheskidov and Luo \cite{CL} reached $L^s_t L^\infty_x$ for $1\le s<2$ on tori. Their two-dimensional work \cite{CLtwo} treats the critical role of the spatial exponent two. In the whole space, Miao, Nie and Ye constructed nonunique finite-energy flows \cite{MNY} and obtained nonuniqueness in $L^s_t L^\infty_x$ for $1\le s<2$ on $\R^3$ \cite{MNYs}. Concentration on very short time intervals is effective when the norm is integrated in time. Here the energy increment is bounded at every time, including times when two consecutive intervals contribute to the same velocity.

The effect of changing the dissipation can be seen in the hypodissipative work of Colombo, De Lellis and De Rosa \cite{CDR}, in the results of Luo and Titi below the Lions exponent \cite{LT}, and in the work of Li, Qu, Zeng and Zhang beyond that exponent \cite{LQZZ}. Dimension also affects the spatial concentration available to a stationary flow. Luo \cite{Luo} constructed stationary weak solutions in high dimensions. Zhao \cite{Zhao} obtained compactly supported stationary finite-energy solutions in three dimensions using a logarithmic transverse profile. Li \cite{Li} studies space-time localization for the system with variable density. In Theorem~\ref{thm:local} the support of vorticity shrinks with the energy, while the velocity retains all the integrability in \eqref{eq:spaces-u}.

To see a constraint of the transverse construction, fix the outer radius and the length of the tube. The radial integral for a transverse derivative of a regularized logarithm satisfies
\begin{align*}
 I_q(\eps)
 ={}& \int_0^1\left(\frac{r}{r^2+\eps^2}\right)^q r\dd r\\
 ={}& \eps^{2-q}\int_0^{1/\eps}\frac{s^{q+1}}{(1+s^2)^q}\dd s,
\end{align*}
so that
\[
 I_2(\eps)\asymp\log(1/\eps),\qquad
 I_q(\eps)\asymp_q\eps^{2-q}\qquad(q>2).
\]
The corresponding $L^2$-normalized $L^q$ cost grows as
\[
 \frac{\eps^{2/q-1}}{\sqrt{\log(1/\eps)}}\qquad(q>2).
\]
Our construction uses a three-dimensional core whose translation contributes to its stress. The calculation above concerns the indicated fixed tube only.

\nontoc{Moving vortices and short trajectories}

Translation permits a leading-order cancellation unavailable to an isolated static core. Hill's spherical vortex \cite{Hill} is a traveling solution of the Euler equations with an explicit interior velocity and a potential exterior flow. Friedman and Turkington \cite{FT} constructed steady vortex rings by a variational method. Choi \cite{Choi} proved orbital stability of the spherical vortex in an axisymmetric setting. Our argument uses the exact traveling identity and the spatial decay of a single profile. No stability estimate for the Euler evolution is needed.

Bru\`e, Colombo and Kumar \cite{BCK} used a translating dipole and time averaging to obtain two-dimensional Euler solutions with vorticity in a Lebesgue space of exponent greater than one. The closest antecedent to the present work is the construction of Nguyen and Wang \cite{NW}. They introduced moving Hill vortices into a three-dimensional viscous iteration. They obtain approximate prescription of two traces and nonuniqueness for a dense set of initial data. Their gradient estimate and its consequence by Sobolev embedding are
\begin{align*}
 \nabla\boldsymbol{u}\in{}& C_t L^{\bar p}_x,&
 \bar p={}& \frac{6}{5}+5\cdot 10^{-5},\\
 \boldsymbol{u}\in{}& C_t L^{\bar q}_x,&
 \bar q={}& \frac{3\bar p}{3-\bar p}
           =\frac{72003}{35999}=2+\frac{5}{35999}.
\end{align*}
Their discussion in \cite[Section~7]{NW} identifies a restriction coming from the relation between orbit spacing, core radius and amplitude decay in long-orbit averaging. In \cite[Section~8]{NW} they ask whether the energy can be prescribed while retaining this gradient regularity. Theorems~\ref{thm:main} and \ref{thm:local} give such a prescription up to every gradient exponent below $3/2$. Their separate question about density of pairs of velocity traces concerns approximation of two vector fields. Our results prescribe a scalar function and do not address that separate problem.

In the first construction each cell carries at most one primary path. Its initial position need not agree with the terminal position of the preceding path. Switching a pulse on and off creates a force whose spatial integral need not vanish before projection. The motion turns the time integral of that force into the divergence of a positive tensor. More precisely, for a direction $\boldsymbol{\xi}$, a Lipschitz scalar amplitude $A$ vanishing at the ends of a time interval $I$, and $\boldsymbol{X}'=A\boldsymbol{\xi}$, one has
\begin{equation}\label{eq:idea}
 \int_I A'(t)\boldsymbol{\xi}\,\delta_{\boldsymbol{X}(t)}\dd t
 =\Div\int_I A(t)^2\boldsymbol{\xi}\otimes\boldsymbol{\xi}\,\delta_{\boldsymbol{X}(t)}\dd t.
\end{equation}
In the rescaled variables we multiply this identity by the input mass $\kappa_V r^3$ of a core. For the amplitudes below, on a window of length comparable to $\tau$, the resulting vector measure has total variation at most
\[
 \kappa_V r^3\int_I|A'(t)|\dd t\le C m^C\tau.
\]
Here $m$ is the step index with a fixed initial offset. The expression on the right of \eqref{eq:idea} gives a further derivative at low frequencies. We use both estimates for the same impulse.

The first use of \eqref{eq:idea} is to represent an old error by an average over a family of possible paths. Inverting a short translation average in each direction, with a positive band-limited majorant, gives an exact representation up to an isotropic tensor. A second pulse supplies the difference between the nominal energy of the selected path and the prescribed energy increment. Its full impulse vanishes in expectation after projection. We couple these two choices in each time interval.

The second use is to estimate a deterministic realization of the averages. We apply the floating variable method of Beck and Fiala \cite{BF} with disjoint cardinality constraints of the type studied by Doerr \cite{Doerr}. We use the relation between integration on rectangles and mixed variation, familiar in discrepancy theory \cite{AD}. The rows in the finite rounding problem here encode spatial derivatives of potentials \emph{after} evolution. For an interval of indices we stop transport at the last time of that interval and allow heat evolution to continue for an arbitrary extra time. This gives a bound for the selected sum of potentials simultaneously at two different times. The two times are precisely the variables in the integral formula for the commutator of transport and diffusion.

The third step is to allow transport over long times. The deformation of the old flow need not have an integrable bound uniform in the iteration. We add a positive zeroth-order coefficient on the potential and estimate it again as an error in the momentum equation. The coefficient depends on position and on the frequency band. Its cost is controlled by pairing different parts of it with the $L^1$ and $L^\infty$ bounds on the same potential. This pairing pays for the extra zeroth-order term in the momentum equation while keeping the transport bounds independent of the time interval.

To indicate the scaling, let $L$ be a typical travel distance in the original coordinates and $B$ a parameter tending to infinity. The radius, speed, time and energy of a full pulse have orders
\[
 r_{\mathrm{phys}}=\frac{L}{B},\qquad
 A_{\mathrm{phys}}=\frac{B^2}{L},\qquad
 \tau_{\mathrm{phys}}=\frac{L^2}{B^2},\qquad
 \delta=BL.
\]
The viscous force and a compactly supported representative of the modulation force before projection both have spatial $L^1$ cost of order $B$ at this scale. A force at this size is allowed to survive if it is the divergence, modulo a gradient, of a tensor with mass much smaller than $\delta$. The distinct estimates on these two quantities lead to the spatial gain
\[
 \|\boldsymbol{v}_{n+1}-\boldsymbol{v}_n\|_{C_t L^q_x}
 \lesssim B_n^{\,2-3/q}L_n^{\,3/q-1},\qquad 2\le q\le 3.
\]
The parameters are independent of $q$. We arrange
\[
 \log B_n=o\bigl(\log(1/L_n)\bigr).
\]
The precise summation is given in Section~\ref{sec:closing}.

The last ingredient concerns localization. Local potentials for linear conservation laws, as in \cite{DL09,Raita}, make it possible to control the support of derivatives of the fields. Bogovski\u{\i} \cite{Bog} constructed a right inverse of the divergence with support control. Costabel and McIntosh \cite{CM} study this operator and regularized Poincar\'e operators in the de Rham complex. Localized symmetric divergence solvers occur in the nonperiodic Euler construction of Isett and Oh \cite{IO} and the extension theorem of Enciso, Pe\~nafiel-Tom\'as and Peralta-Salas \cite{EPT}. We give the kernels we need and their endpoint estimates. Our cutoff acts by duality on solenoidal test fields. By retaining an input supported in a ball before applying the Leray projection, we can shrink the support of vorticity with the energy without imposing compact support on the exterior potential flow.

\nontoc{Organization and notation}

Section~\ref{sec:pulses} states the iteration and constructs the families of short trajectories. Section~\ref{sec:correction} selects the impulses and estimates the time correction. Section~\ref{sec:closing} places the actual cores, proves Theorem~\ref{thm:main} and Proposition~\ref{prop:endpoint}, and derives the quantitative estimates. Section~\ref{sec:local} proves Theorem~\ref{thm:local}. The first construction is independent of the localization argument.

Throughout the paper, scalar quantities, radii, times, and exponents are written in regular italic. Three-dimensional vector fields, vector measures, spatial coordinates, and paths are set in bold italic, such as $\boldsymbol{u}$, $\boldsymbol{v}$, $\boldsymbol{w}$, $\boldsymbol{x}$, $\boldsymbol{y}$, $\boldsymbol{\xi}$, $\boldsymbol{F}$, $\boldsymbol{X}$. Matrices and $3\times 3$ stress tensors are set in bold upright, such as $\mathbf{I}$, $\mathbf{R}$, $\mathbf{H}_d$, $\mathbf{Q}_{r,\boldsymbol{\xi}}$, $\mathbf{M}_j$. Linear and nonlinear operators on function spaces, dyadic scale families, and majorants appear in calligraphic script, such as $\mathcal{D}_\nu$, $\mathcal{P}_d$, $\mathcal{K}_d$, $\mathcal{S}_{\ell_*}$, $\mathcal{U}_d$, $\mathcal{W}_{\ell_*}$, $\mathcal{M}$, with blackboard bold for $\PP$ and $\EE$.

We use Lebesgue measure, without normalizing by the volume of any rescaled torus. Spatial norms without an indicated domain refer to the torus in use. Estimates are uniform in time, with essential suprema for time derivatives. The total variation of a finite vector or matrix measure is denoted by $\|\cdot\|_{\TV}$. Time integrals of measure-valued sources are defined by testing against continuous functions. The pairings with trigonometric polynomials are measurable whenever the Fourier coefficients are measurable. Under a uniform total variation bound, uniform approximation by these polynomials gives measurability for every continuous test function. The integral over any bounded time interval then defines a bounded linear functional on continuous functions, hence a finite measure. We write $\lesssim$ for an inequality up to a fixed constant. Dependencies on fixed data and the separate convention $\sless$ are specified below. The frequency-localized estimates used here are derived from kernels. We refer to \cite{BCD} for Littlewood--Paley theory and to \cite{Galdi} for the background on solenoidal fields.

\section{The iteration and families of short trajectories}\label{sec:pulses}

\subsection{Two residual estimates and the induction}\label{sub:step}

For $D > 0$, let $\Om = \R^3/(D\Z)^3$ and let $\mathcal{Q}_D = [-D/2, D/2]^3$ be its central period cube. We take the inverse Laplacian to vanish on constants. The projection $\PP$ onto solenoidal fields of mean zero has symbol
\[
 \widehat{\PP}(\boldsymbol{k})
 = \mathbf{I} - \frac{\boldsymbol{k}\otimes\boldsymbol{k}}{|\boldsymbol{k}|^2}
 \qquad \bigl(\boldsymbol{k} \in \tfrac{2\pi}{D}\Z^3\setminus\{\boldsymbol{0}\}\bigr),
 \qquad
 \widehat{\PP}(\boldsymbol{0}) = 0.
\]
For a mean-zero solenoidal velocity $\boldsymbol{v}$ define
\begin{equation}\label{eq:DefF}
 \mathcal{D}_\nu(\boldsymbol{v})
 = \partial_t\boldsymbol{v} - \nu\Delta\boldsymbol{v} + \PP\Div(\boldsymbol{v}\otimes\boldsymbol{v}).
\end{equation}
For $\boldsymbol{F} = \PP\boldsymbol{F}$ introduce two norms. Both suprema range over smooth real vector fields with $\boldsymbol{\phi} = \PP\boldsymbol{\phi}$.
\begin{equation}\label{eq:norms}
 [\boldsymbol{F}]_0 = \sup_{\|\boldsymbol{\phi}\|_\infty \le 1} |\ip{\boldsymbol{F}}{\boldsymbol{\phi}}|,
 \qquad
 [\boldsymbol{F}]_1 = \sup_{\|\nabla\boldsymbol{\phi}\|_\infty \le 1} |\ip{\boldsymbol{F}}{\boldsymbol{\phi}}|.
\end{equation}
We refer to these bounds as the force and stress estimates, respectively. They can use different representatives of the same projected distribution. In particular,
\begin{equation}\label{eq:dualraw}
 [\PP\boldsymbol{f}]_0 \le \|\boldsymbol{f}\|_{\TV},
 \qquad
 [\PP\Div\mathbf{R}]_1 \le \|\mathbf{R}\|_{\TV}.
\end{equation}
Here $\boldsymbol{f}$ and $\mathbf{R}$ are finite measures and no symmetry is required of $\mathbf{R}$. For smooth densities the right sides are $L^1$ norms.

Conversely, either finite norm in \eqref{eq:norms} gives a representative in \eqref{eq:dualraw} with that norm. To see this, extend the functional on smooth solenoidal fields by Hahn--Banach in the uniform norm and use the measure representation theorem. For the second assertion extend the functional on the subspace of gradients of these test fields given by
\[
 \nabla\boldsymbol{\phi} \longmapsto -\ip{\boldsymbol{F}}{\boldsymbol{\phi}}.
\]
The imposed zero mean makes this well-defined. These representations will only be used at a fixed time. All time averages are taken on the original fields or after applying explicit finite-rank multipliers. In particular, we require no measurable selection of representing measures.

Fix the physical scaling exponents and a sufficiently large integer $N$. At step $n \ge 0$ put $m = N + n$ and set
\begin{gather}
 \gamma_1 = \frac{1}{1000}, \quad
 \gamma_2 = \frac{1}{100}, \quad
 B_n = \exp(m^3), \quad
 \rho_m = \exp(-m), \label{eq:basic}\\
 \delta_0 = 1 + \max E, \quad
 \delta_{n+1} = \delta_n B_n^{-\gamma_1}, \quad
 L_n = \delta_n/B_n, \quad
 D_n = 1/L_n. \label{eq:delta}
\end{gather}
We use the velocity and time units
\begin{equation}\label{eq:units}
 U_n = \frac{\sqrt{B_n}}{L_n},
 \qquad
 t_n^* = \frac{L_n}{U_n}.
\end{equation}
We use the following convention, with fixed constants independent of $n$ and $N$,
\[
 X \sless Y \quad\Longleftrightarrow\quad X \le C m^C Y,
 \qquad
 X = O_*(Y) \quad\Longleftrightarrow\quad |X| \sless Y.
\]
The constants may depend on the energy profile, on cutoff functions, and, in Section~\ref{sec:local}, on $c$. All powers of logarithms of the ratios occurring below are included in this convention. In fact,
\begin{gather}
 \log D_n
 = m^3 - \log\delta_0 + \gamma_1\sum_{i=0}^{n-1}(N+i)^3
 \lesssim_E m^4, \label{eq:logD}\\
 B_{n+1}/B_n = \exp(3m^2 + 3m + 1). \label{eq:ratio}
\end{gather}
For fixed $N$ the first line has leading term $\gamma_1 n^4/4$. We will keep the powers of $B_n$ explicit. The losses in $\sless$ will be incurred afresh at every step from fixed induction bounds.

At each stage of the induction, our approximations $\boldsymbol{v}_n$ are real, mean-zero, and solenoidal on the original torus. They are smooth in space and locally Lipschitz in time into every $C^k_x$. We take time derivatives almost everywhere. One justification is to take difference quotients on a common set of full measure at a countable dense set of points, for every spatial derivative. A bound in $C^{k+1}$ on the quotients then gives convergence in $C^k$ by compactness and uniqueness of the possible limit. We require
\begin{gather}
 E(t) \le 2\delta_n \quad\Longrightarrow\quad \boldsymbol{v}_n(t) = \boldsymbol{0}, \label{eq:zero}\\
 \min(E(t),\delta_n) \le E(t) - \|\boldsymbol{v}_n(t)\|_2^2 \le 10\delta_n, \label{eq:gap}\\
 B_n^{-1}[\mathcal{D}_1(\boldsymbol{v}_n)]_0
 + \delta_n^{-1}[\mathcal{D}_1(\boldsymbol{v}_n)]_1 \le \rho_m,
 \qquad
 \|\Delta\boldsymbol{v}_n\|_1 \le B_n. \label{eq:budget}
\end{gather}
The last line is uniform in time with the preceding convention. The residual vanishes almost everywhere on the set in \eqref{eq:zero}, by the zero-set property of a Lipschitz function applied to the components at the dense set of points. We start with $\boldsymbol{v}_0 = \boldsymbol{0}$. We will also retain the decomposition of each increment specified just below.

To carry out one step of the iteration, suppress the subscript $n$ on the units and pass to the rescaled variables
\begin{gather}
 \boldsymbol{x}_{\mathrm{phys}} = L\boldsymbol{x}, \qquad
 t_{\mathrm{phys}} = t^* t, \qquad
 \boldsymbol{v}(t,\boldsymbol{x}) = U^{-1}\boldsymbol{v}_n(t^* t, L\boldsymbol{x}), \label{eq:rescale}\\
 \nu = t^*/L^2 = B^{-1/2}, \qquad
 e(t) = \delta^{-1}E(t^* t), \qquad
 \eta = B^{-\gamma_1}. \label{eq:edef}
\end{gather}
In the new variables $\boldsymbol{F} = \mathcal{D}_\nu(\boldsymbol{v})$ is formally and distributionally
\[
 \boldsymbol{F}(t,\boldsymbol{x}) = (t^*/U)\mathcal{D}_1(\boldsymbol{v}_n)(t^* t, L\boldsymbol{x}).
\]
The change of spatial variables intertwines the two Leray projections. The conversion factors for energy and the two residual norms follow from
\[
 U^2 L^3 = \delta,
 \qquad
 (U/t^*)L^3 = B,
 \qquad
 (U/t^*)L^4 = \delta.
\]
The last factor includes one $L$ because the test norm involves a derivative. For the Laplacian we obtain
\[
 \|\Delta\boldsymbol{v}(t)\|_{L^1(\Om)}
 = \frac{1}{UL}\|\Delta\boldsymbol{v}_n(t^* t)\|_{L^1(\T^3)}
 \le B^{-1/2} B = \sqrt{B}.
\]
Thus the hypotheses become
\begin{gather}
 [\boldsymbol{F}]_0 + [\boldsymbol{F}]_1 \le \rho_m,
 \qquad
 \|\Delta\boldsymbol{v}\|_1 \le \sqrt{B}, \label{eq:oldF}\\
 e_0(t) = e(t) - \|\boldsymbol{v}(t)\|_2^2,
 \qquad
 \min(e(t),1) \le e_0(t) \le 10, \label{eq:oldgap}\\
 e(t) \le 2 \quad\Longrightarrow\quad \boldsymbol{v}(t) = \boldsymbol{0}. \label{eq:oldzero}
\end{gather}

We also retain structural information about earlier increments. In the units of the step at which it was added, an increment has the form $\boldsymbol{w} + \boldsymbol{z}$, where the correction $\boldsymbol{z}$ satisfies
\begin{equation}\label{eq:keepz}
 \|\boldsymbol{z}\|_\infty + \|\nabla\boldsymbol{z}\|_\infty \le 1.
\end{equation}
The field $\boldsymbol{w}$ is a sum of pulses. Use consecutive time cells $I_j$ of length $\tau$, with midpoints $s_j$, and the enlarged windows $\widetilde{I}_j$ given by
\begin{equation}\label{eq:tau}
 \tau = B^{-3/2},
 \qquad
 \widetilde{I}_j = [s_j - 2\tau/3,\, s_j + 2\tau/3].
\end{equation}
Each cell carries at most $48$ pulses. Two suffice for the first construction. A pulse is zero off $\widetilde{I}_j$, and on that full window has the form
\begin{equation}\label{eq:wave}
 \boldsymbol{w}_*(t,\boldsymbol{x}) = A(t)\boldsymbol{W}_{r,\boldsymbol{\xi}}(\boldsymbol{x} - \boldsymbol{X}(t)).
\end{equation}
Here $\boldsymbol{W}_{r,\boldsymbol{\xi}}$ is the fixed profile of \eqref{eq:periodic} below. The radius and unit direction are constant on the window. The amplitude is nonnegative and Lipschitz, with zero endpoint values. The path is Lipschitz on the entire window, including the set where the amplitude vanishes. We choose $0 < c_1 < C_1$ once, using the fixed profiles and their amplitude and radius bounds in \eqref{eq:options}, before taking $N$ large. As detailed after \eqref{eq:drift}, we reserve an extra unit in $C_1$ for the rescaled drift. We retain
\begin{equation}\label{eq:keepw}
\begin{gathered}
 c_1 B^{-1} \le r \le C_1 B^{-1+\gamma_2/3},
 \qquad
 A \le C_1 B^{3/2},\\
 A r^3 \le C_1\tau,
 \qquad
 A^2 r^3 \le C_1,
 \qquad
 |\boldsymbol{X}'| \le C_1 B^{3/2}.
\end{gathered}
\end{equation}
These conditions concern each past step in its own units. Only a bounded number of windows of that step meet any given time. No bound on an old amplitude derivative or a high spatial derivative of an old correction is carried into the next step.

\begin{proposition}[Iteration step]\label{prop:step}
Let $E \in C^\infty_c(\R)$ be nonnegative as in Theorem~\ref{thm:main}. Under the preceding induction hypotheses, for sufficiently large $N$ there is an increment $\boldsymbol{w} + \boldsymbol{z}$ as in \eqref{eq:keepz} to \eqref{eq:keepw}. Write $\boldsymbol{v}^+ = \boldsymbol{v} + \boldsymbol{w} + \boldsymbol{z}$ and $\boldsymbol{F}^+ = \mathcal{D}_\nu(\boldsymbol{v}^+)$. The new velocity has the same smoothness and solenoidality as $\boldsymbol{v}$ and satisfies
\begin{gather}
 e \le 2\eta \ \Longrightarrow\ \boldsymbol{v}^+ = \boldsymbol{0},
 \qquad
 \min(e,\eta) \le e - \|\boldsymbol{v}^+\|_2^2 \le 10\eta, \label{eq:newgap}\\
 [\boldsymbol{F}^+]_0 \sless 1,
 \qquad
 [\boldsymbol{F}^+]_1 \sless B^{-\gamma_2},
 \qquad
 \|\Delta\boldsymbol{v}^+\|_1 \sless \sqrt{B}, \label{eq:newres}\\
 \|\boldsymbol{w} + \boldsymbol{z}\|_2 \lesssim 1,
 \qquad
 \|\boldsymbol{w} + \boldsymbol{z}\|_\infty \lesssim B^{3/2},
 \qquad
 \|\nabla\boldsymbol{z}\|_1 \sless \sqrt{B}, \label{eq:newinc}\\
 \|\nabla\boldsymbol{w}\|_1 \sless B^{-1/2},
 \qquad
 \|\nabla\boldsymbol{w}\|_\infty \lesssim B^{5/2}. \label{eq:newgrad}
\end{gather}
\end{proposition}

We prove the proposition through Section~\ref{sub:assembly}. We first fix the old velocity, the possible pulses in every cell, and all linear evolution operators. One simultaneous selection fixes the ideal sources and the correction. We then choose the actual centers, keeping those ideal sources unchanged.

For reference, the following table records the main objects of one step in the order in which they are fixed. Each row uses the preceding data. All time cells are processed together in the selection row.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Objects & Role & Definition or bound\\
\midrule
$\boldsymbol{F}, e_0$ & Old residual and energy gap & \eqref{eq:oldF}, \eqref{eq:oldgap}\\
$\ell_*, d, \mathcal{K}_d$ & Cutoff, wavelength and potential & \eqref{eq:h}, \eqref{eq:kd}\\
$\mathbf{H}_d, m_{d,\boldsymbol{\xi}}$ & Tensor and densities of starting points & \eqref{eq:Hd}, \eqref{eq:positive}\\
$A, r, \boldsymbol{X}^0$ & Candidate pulses on full windows & \eqref{eq:main-pulse}, \eqref{eq:fill}\\
$\boldsymbol{\mu}_j, \boldsymbol{q}_j, \boldsymbol{G}_j$ & Source, impulse and centered impulse & \eqref{eq:mean} to \eqref{eq:Gdata}\\
$\boldsymbol{u}_d, \mathcal{U}_d$ & Drift and damped transport & \eqref{eq:fine}, \eqref{eq:transport}\\
$\{l(j)\}_{j=1}^M$ & One complete option per cell & Lemma~\ref{lem:choose}\\
$\boldsymbol{Z}_d^0, \boldsymbol{\Psi}_d, \boldsymbol{z}_d$ & Short primitive, evolved sum and curl & \eqref{eq:short}, \eqref{eq:pot}\\
$\boldsymbol{V}_0, \boldsymbol{X}, \boldsymbol{w}$ & Drift of a core, actual path and pulses & \eqref{eq:V01}, \eqref{eq:center}\\
$\boldsymbol{v}^+, \boldsymbol{F}^+$ & New velocity and residual & \eqref{eq:assemble}\\
\bottomrule
\end{tabular}
\end{center}
In particular $\boldsymbol{u}_d$ transports a potential at wavelength $d$, whereas $\boldsymbol{V}_0$ transports a new core. Each is determined by the old field. An option $l(j)$ specifies $\boldsymbol{\mu}_j$, $\boldsymbol{q}_j$, $\boldsymbol{G}_j$ and all ideal trajectory parameters. The selection uses no information about the eventual shifts of the actual centers.

\subsection{Frequency bounds and the traveling profile}\label{sub:hill}

We first introduce frequency multipliers on the large torus $\Om$. Choose $\ell_*$ and a set of dyadic wavelengths $\mathcal{W}_{\ell_*}$ so that
\begin{equation}\label{eq:h}
 B^{-\gamma_2} \le \ell_* < 2B^{-\gamma_2},
 \qquad
 D/\ell_* \in 2^{\N},
 \qquad
 \mathcal{W}_{\ell_*} = \{\ell_*, 2\ell_*, \dots, D\}.
\end{equation}
Let $\chi$ be a smooth real radial function on $\R^3$, equal to one on the unit ball and zero outside the ball of radius two. Use the frequency variable $\boldsymbol{k} \in 2\pi\Z^3/D$. Define
\[
 \widehat{\mathcal{P}_d\boldsymbol{f}}(\boldsymbol{k})
 = \bigl(\chi(d\boldsymbol{k}) - \chi(2d\boldsymbol{k})\bigr)\widehat{\boldsymbol{f}}(\boldsymbol{k}),
 \qquad
 \mathcal{S}_{\ell_*} = \sum_{d\in\mathcal{W}_{\ell_*}} \mathcal{P}_d.
\]
Some of the largest bands may be empty. On nonzero modes the symbol of $\mathcal{S}_{\ell_*}$ is $\chi(\ell_*\boldsymbol{k})$, and at the origin it is zero. In particular it need not be idempotent. Set
\begin{equation}\label{eq:kd}
 \mathcal{K}_d = \curl(-\Delta)^{-1}\mathcal{P}_d,
 \qquad
 T_d^0 = d^2/\nu,
 \qquad
 \sigma_d = \min(1, d^{-1}).
\end{equation}
The identity $\curl\curl = \nabla\Div - \Delta$ gives
\[
 \mathcal{K}_d\PP = \mathcal{K}_d,
 \qquad
 \curl\mathcal{K}_d = \PP\mathcal{P}_d.
\]

\begin{lemma}\label{lem:kernel}
For $p \in \{1,\infty\}$, integers $j \ge 0$, $i = 0,1$, $t \ge 0$, and a finite vector measure $\boldsymbol{f}$,
\begin{equation}\label{eq:heat}
 \|\partial_t^i\nabla^j \e^{\nu t\Delta}\mathcal{K}_d\boldsymbol{f}\|_p
 \lesssim_j
 d^{1-j-3(1-1/p)}(T_d^0)^{-i}\e^{-c_0 t/T_d^0}\|\boldsymbol{f}\|_{\TV}.
\end{equation}
For $\boldsymbol{f} = \Div\mathbf{R}$ one can replace $\|\boldsymbol{f}\|_{\TV}$ by $d^{-1}\|\mathbf{R}\|_{\TV}$. For a projected distribution $\boldsymbol{G} = \PP\boldsymbol{G}$ one has
\begin{gather}
 \|\mathcal{P}_d\boldsymbol{G}\|_1
 \lesssim \min\bigl([\boldsymbol{G}]_0,\, d^{-1}[\boldsymbol{G}]_1\bigr), \label{eq:bandF}\\
 [\mathcal{S}_{\ell_*}\boldsymbol{G}]_i
 \lesssim [\boldsymbol{G}]_i \qquad (i = 0,1), \label{eq:low}\\
 [(\mathrm{id} - \mathcal{S}_{\ell_*})\boldsymbol{G}]_0
 \lesssim [\boldsymbol{G}]_0,
 \qquad
 [(\mathrm{id} - \mathcal{S}_{\ell_*})\boldsymbol{G}]_1
 \lesssim \ell_*[\boldsymbol{G}]_0. \label{eq:high}
\end{gather}
The constants are independent of $D$.
\end{lemma}

\begin{proof}
On putting $\boldsymbol{\zeta} = d\boldsymbol{k}$, the heat factor is $\exp(-t|\boldsymbol{\zeta}|^2/T_d^0)$. The remaining normalized multiplier is smooth and supported on a fixed annulus. Each fixed number of derivatives of the heat factor there is bounded by a fixed polynomial in $t/T_d^0$ times a decaying exponential. Absorbing the polynomial by decreasing $c_0 > 0$, integration by parts in the inverse Fourier transform gives the kernel bound
\[
 C_{j,M} d^{1-j-3}(T_d^0)^{-i}\e^{-c_0 t/T_d^0}
 \sum_{\boldsymbol{\ell}\in\Z^3}
 \left(1 + \frac{|\boldsymbol{x} + D\boldsymbol{\ell}|}{d}\right)^{-M}.
\]
For $M > 3$ the sum is uniformly bounded for $d \le D$, and its integral on $\Om$ is $O(d^3)$. One extra spatial derivative costs $d^{-1}$. This proves \eqref{eq:heat} and the assertion for divergences. The argument also applies to band multipliers of any fixed order, including compositions with $\PP$. Use the two representations in \eqref{eq:dualraw} to obtain \eqref{eq:bandF}.

The low pass is convolution by a periodized Schwartz kernel of bounded $L^1$ norm followed by removal of the mean. Transferring it to the test field proves \eqref{eq:low} and the first estimate of \eqref{eq:high}. To prove the other one take $\boldsymbol{G} = \PP\boldsymbol{f}$, $\|\boldsymbol{f}\|_{\TV} \le [\boldsymbol{G}]_0$, and define
\[
 \mathbf{R}_{\mathrm{hi}}
 = \sum_{\lambda = \ell_*/2,\, \ell_*/4,\, \dots}
   \nabla\Delta^{-1}\mathcal{P}_\lambda\boldsymbol{f}.
\]
Each summand has $L^1$ norm at most $C\lambda\|\boldsymbol{f}\|_{\TV}$. Telescoping on nonzero modes yields
\[
 \PP\Div\mathbf{R}_{\mathrm{hi}} = (\mathrm{id} - \mathcal{S}_{\ell_*})\boldsymbol{G},
 \qquad
 \|\mathbf{R}_{\mathrm{hi}}\|_1 \lesssim \ell_*\|\boldsymbol{f}\|_{\TV}.
\]
\end{proof}

We next record an integrable traveling identity using the following normalization of Hill's vortex \cite{Hill,NW}. For a unit vector $\boldsymbol{\xi}$, write $z_\parallel = \boldsymbol{y}\cdot\boldsymbol{\xi}$, $s = |\boldsymbol{y} - z_\parallel\boldsymbol{\xi}|^2$, and $r_{\boldsymbol{y}} = |\boldsymbol{y}|$. In $\R^3$ let
\[
 \boldsymbol{\psi}_{\boldsymbol{\xi}}(\boldsymbol{y})
 = \frac{15}{4}(1 - r_{\boldsymbol{y}}^2)_+\boldsymbol{\xi},
 \qquad
 \boldsymbol{V}_{\boldsymbol{\xi}} = \PP_{\R^3}\boldsymbol{\psi}_{\boldsymbol{\xi}}.
\]
In the next computation only, suppress $\boldsymbol{\xi}$ from $\boldsymbol{\psi}_{\boldsymbol{\xi}}$ and $\boldsymbol{V}_{\boldsymbol{\xi}}$. Let $\varphi_0$ be the radial solution decaying at infinity of $\Delta\varphi_0 = \boldsymbol{\psi}\cdot\boldsymbol{\xi}$. Direct integration gives
\[
 \frac{\varphi_0'(r_{\boldsymbol{y}})}{r_{\boldsymbol{y}}}
 = \frac{15}{4r_{\boldsymbol{y}}^3}\int_0^{\min(r_{\boldsymbol{y}},1)} (1 - r^2)r^2\dd r
 = \begin{cases}
    5/4 - 3r_{\boldsymbol{y}}^2/4, & r_{\boldsymbol{y}} \le 1,\\
    1/(2r_{\boldsymbol{y}}^3), & r_{\boldsymbol{y}} > 1.
   \end{cases}
\]
Consequently,
\begin{equation}\label{eq:hill}
 \boldsymbol{V} = \boldsymbol{\psi} - \nabla\partial_{\boldsymbol{\xi}}\varphi_0
 = \begin{cases}
    (5/2 - 3r_{\boldsymbol{y}}^2)\boldsymbol{\xi} + (3/2)z_\parallel\boldsymbol{y}, & r_{\boldsymbol{y}} \le 1,\\[2pt]
    -\boldsymbol{\xi}/(2r_{\boldsymbol{y}}^3) + 3z_\parallel\boldsymbol{y}/(2r_{\boldsymbol{y}}^5), & r_{\boldsymbol{y}} > 1.
   \end{cases}
\end{equation}
The traces agree, the first derivatives are bounded, and the exterior derivatives of order $j$ are $O_j(r_{\boldsymbol{y}}^{-3-j})$. In particular $\boldsymbol{V}$ is Lipschitz, $\nabla\boldsymbol{V} \in L^1$, and $\nabla^2\boldsymbol{V}$ is a finite measure. The last assertion includes the surface measure from the jump of $\nabla\boldsymbol{V}$.

\begin{lemma}\label{lem:hill}
There is an integrable scalar $q_{\boldsymbol{\xi}}$ such that
\begin{equation}\label{eq:travel}
 \Div(\boldsymbol{V}_{\boldsymbol{\xi}}\otimes\boldsymbol{V}_{\boldsymbol{\xi}}
      - \boldsymbol{\psi}_{\boldsymbol{\xi}}\otimes\boldsymbol{\xi})
 = \nabla q_{\boldsymbol{\xi}}.
\end{equation}
In the above normalization,
\begin{gather}
 \int_{\R^3}\boldsymbol{\psi}_{\boldsymbol{\xi}}\dd\boldsymbol{y}
 = \kappa_V\boldsymbol{\xi},
 \qquad
 \kappa_V = 2\pi, \label{eq:J}\\
 \int_{\R^3}\boldsymbol{V}_{\boldsymbol{\xi}}\otimes\boldsymbol{V}_{\boldsymbol{\xi}}\dd\boldsymbol{y}
 = \kappa_V\boldsymbol{\xi}\otimes\boldsymbol{\xi} + \frac{2\pi}{7}\mathbf{I},
 \qquad
 C_V := \int_{\R^3}|\boldsymbol{V}_{\boldsymbol{\xi}}|^2\dd\boldsymbol{y}
 = \frac{20\pi}{7}. \label{eq:CV}
\end{gather}
\end{lemma}

\begin{proof}
Differentiating the compact input gives
\[
 \curl\boldsymbol{V} = \curl\boldsymbol{\psi}
 = \frac{15}{2}(\boldsymbol{\xi}\times\boldsymbol{y})\ind_{\{r_{\boldsymbol{y}}<1\}}.
\]
Inside the unit ball the two scalar products in the vector triple product are
\[
 (\boldsymbol{V} - \boldsymbol{\xi})\cdot\boldsymbol{y}
 = \frac{3}{2}z_\parallel(1 - r_{\boldsymbol{y}}^2),
 \qquad
 (\boldsymbol{V} - \boldsymbol{\xi})\cdot\boldsymbol{\xi}
 = \frac{3}{2}(1 - r_{\boldsymbol{y}}^2 - s).
\]
Using $\nabla s = 2(\boldsymbol{y} - z_\parallel\boldsymbol{\xi})$ gives
\begin{align*}
 (\boldsymbol{V} - \boldsymbol{\xi})\times\curl\boldsymbol{V}
 ={}& \frac{45}{4}\bigl(z_\parallel(1 - r_{\boldsymbol{y}}^2)\boldsymbol{\xi}
      - (1 - r_{\boldsymbol{y}}^2 - s)\boldsymbol{y}\bigr)\ind_{\{r_{\boldsymbol{y}}<1\}}\\
 ={}& {-}\frac{45}{8}\nabla\bigl(s(1 - r_{\boldsymbol{y}}^2)_+\bigr).
\end{align*}
The scalar on the right is continuous at the sphere. The standard cross product formula and $\boldsymbol{\psi} - \boldsymbol{V} = \nabla\partial_{\boldsymbol{\xi}}\varphi_0$ yield
\begin{gather*}
 (\boldsymbol{V}\cdot\nabla)\boldsymbol{V} - \partial_{\boldsymbol{\xi}}\boldsymbol{\psi}
 = \nabla\bigl(|\boldsymbol{V}|^2/2 - \boldsymbol{\psi}\cdot\boldsymbol{\xi}\bigr)
   - (\boldsymbol{V} - \boldsymbol{\xi})\times\curl\boldsymbol{V},\\
 q_{\boldsymbol{\xi}}
 = |\boldsymbol{V}|^2/2 - \boldsymbol{\psi}\cdot\boldsymbol{\xi}
   + \frac{45}{8}s(1 - r_{\boldsymbol{y}}^2)_+.
\end{gather*}
For clarity the two expressions for the scalar are
\[
 q_{\boldsymbol{\xi}} = \begin{cases}
  (15s - 9s^2 + 9z_\parallel^4 - 5)/8, & r_{\boldsymbol{y}} \le 1,\\
  (r_{\boldsymbol{y}}^2 + 3z_\parallel^2)/(8r_{\boldsymbol{y}}^8), & r_{\boldsymbol{y}} > 1.
 \end{cases}
\]
Both traces equal $1/2 - 3s/8$. All terms of the tensor in \eqref{eq:travel} have matching traces as well. This proves the distributional identity, with every tensor entry and the scalar in $L^1(\R^3)$.

The input mass and the kinetic energy can be computed using the orthogonal projection and spherical averages. They are
\begin{align*}
 \kappa_V ={}& 15\pi\int_0^1 (1 - r^2)r^2\dd r = 2\pi,\\
 C_V ={}& \int_{\R^3}\boldsymbol{\psi}\cdot\boldsymbol{V}\dd\boldsymbol{y}\\
 ={}& 15\pi\int_0^1 (1 - r^2)
      \left(\frac{5}{2} - 3r^2 + \frac{1}{2}r^2\right)r^2\dd r
      = \frac{20\pi}{7}.
\end{align*}
For a constant matrix $\mathbf{M}$, test \eqref{eq:travel} with $\mathbf{M}\boldsymbol{y}\,\chi(\boldsymbol{y}/R)$ and send $R$ to infinity. The term where the derivative hits the cutoff is bounded by a constant times the integral of the absolute values of the inputs on the annulus. Thus
\[
 \int \boldsymbol{V}\otimes\boldsymbol{V}
 = \kappa_V\boldsymbol{\xi}\otimes\boldsymbol{\xi} + \mathbf{I}\int q_{\boldsymbol{\xi}},
 \qquad
 \int q_{\boldsymbol{\xi}} = \frac{C_V - \kappa_V}{3} = \frac{2\pi}{7}.
\]
\end{proof}

To smooth and periodize the profile, mollify at scale $\eps = B^{-4}$ on the unit profile by a fixed smooth nonnegative radial kernel of integral one supported in the unit ball, using a subscript $\eps$. For a function $H$ on $\R^3$ denote by $[H(\cdot/r)]_D$ its periodization after scaling by $r$. We periodize the input and the integrable flux, putting
\begin{gather}
 \boldsymbol{\psi}_{r,\boldsymbol{\xi}}^D
 = [(\boldsymbol{\psi}_{\boldsymbol{\xi}})_\eps(\cdot/r)]_D,
 \quad
 \boldsymbol{W}_{r,\boldsymbol{\xi}}
 = \PP\boldsymbol{\psi}_{r,\boldsymbol{\xi}}^D, \label{eq:periodic}\\
 \mathbf{M}_{r,\boldsymbol{\xi}}^D
 = [(\boldsymbol{V}_{\boldsymbol{\xi}}\otimes\boldsymbol{V}_{\boldsymbol{\xi}})_\eps(\cdot/r)]_D,
 \quad
 \mathbf{Q}_{r,\boldsymbol{\xi}}
 = \boldsymbol{W}_{r,\boldsymbol{\xi}}\otimes\boldsymbol{W}_{r,\boldsymbol{\xi}}
   - \mathbf{M}_{r,\boldsymbol{\xi}}^D. \label{eq:periodicQ}
\end{gather}
The periodic projection removes the mean. Since \eqref{eq:travel} uses integrable quantities, it passes to the torus by convolution, scaling, and periodization. In particular
\begin{equation}\label{eq:periodic-travel}
\begin{gathered}
 \PP\Div\mathbf{M}_{r,\boldsymbol{\xi}}^D
 = \partial_{\boldsymbol{\xi}}\boldsymbol{W}_{r,\boldsymbol{\xi}},\\
 \PP\Div(\boldsymbol{W}_{r,\boldsymbol{\xi}}\otimes\boldsymbol{W}_{r,\boldsymbol{\xi}})
 - \partial_{\boldsymbol{\xi}}\boldsymbol{W}_{r,\boldsymbol{\xi}}
 = \PP\Div\mathbf{Q}_{r,\boldsymbol{\xi}}.
\end{gathered}
\end{equation}
The untruncated velocity has a borderline nonintegrable tail at infinity. Its translates need never be summed in this argument.

\begin{lemma}\label{lem:periodic}
Assume $r \le D/100$. Write $\boldsymbol{W} = \boldsymbol{W}_{r,\boldsymbol{\xi}}$, $\mathbf{Q} = \mathbf{Q}_{r,\boldsymbol{\xi}}$, $s_{\boldsymbol{x}} = \dist(\boldsymbol{x},\boldsymbol{0})$, and $\mathcal{L}_r = 1 + \log(D/r)$. Uniformly in the direction,
\begin{align}
 |\boldsymbol{W}(\boldsymbol{x})| + (r + s_{\boldsymbol{x}})|\nabla\boldsymbol{W}(\boldsymbol{x})|
 \lesssim{}& (1 + s_{\boldsymbol{x}}/r)^{-3}, \label{eq:tail}\\
 \|\boldsymbol{W}\|_1 + \|s_{\boldsymbol{x}}\nabla\boldsymbol{W}\|_1
 \lesssim{}& r^3\mathcal{L}_r, \label{eq:massw}\\
 \|\nabla\boldsymbol{W}\|_1 + r\|\nabla^2\boldsymbol{W}\|_1
 \lesssim{}& r^2, \label{eq:gradw}\\
 \|\mathbf{Q}\|_1 + r\|\nabla\mathbf{Q}\|_1
 \lesssim{}& r^3\bigl(\eps + (r/D)^3\mathcal{L}_r\bigr), \label{eq:errorw}\\
 \bigl|\|\boldsymbol{W}\|_2^2 - C_V r^3\bigr|
 \lesssim{}& r^3\bigl(\eps + (r/D)^3\mathcal{L}_r\bigr). \label{eq:energyw}
\end{align}
\end{lemma}

\begin{proof}
Let $\boldsymbol{V}_r = (\boldsymbol{V}_{\boldsymbol{\xi}})_\eps(\cdot/r)$ on $\mathcal{Q}_D$. Subtract the Euclidean fundamental solution of the Laplacian from the periodic Green function. On the cube enlarged by $2r$ in every direction the difference is smooth. In fact the singularity at zero cancels and the other lattice points lie a fixed fraction of $D$ away. By scaling from the unit torus its derivatives of order $j$ are bounded by $C_j D^{-1-j}$. The potential part of the projection uses two derivatives of this kernel. Including the constant removed from the input, we obtain
\begin{equation}\label{eq:greencomp}
 \|\nabla^j(\boldsymbol{W} - \boldsymbol{V}_r)\|_{L^\infty(\mathcal{Q}_D)}
 \lesssim_j r^3 D^{-3-j}.
\end{equation}
Use \eqref{eq:hill}, the uniform Lipschitz bound on the unit profile, and \eqref{eq:greencomp} to get \eqref{eq:tail}. Radial integration gives, in particular,
\begin{align*}
 \int_{\mathcal{Q}_D}\bigl(|\boldsymbol{W}| + s_{\boldsymbol{x}}|\nabla\boldsymbol{W}|\bigr)
 \lesssim{}& r^3\int_0^{D/r}\frac{t^2}{(1+t)^3}\dd t,\\
 \int_{\mathcal{Q}_D}|\nabla\boldsymbol{W}|
 \lesssim{}& r^2\int_0^\infty\frac{t^2}{(1+t)^4}\dd t,\\
 \int_{\mathcal{Q}_D}|\nabla^2\boldsymbol{W}|
 \lesssim{}& r\|\nabla^2\boldsymbol{V}_{\boldsymbol{\xi}}\|_{\TV} + r^3 D^{-2}.
\end{align*}
This proves the next two estimates.

Use the weighted norm on the central cube
\[
 N_r(\mathbf{H}) = \|\mathbf{H}\|_{L^1(\mathcal{Q}_D)} + r\|\nabla\mathbf{H}\|_{L^1(\mathcal{Q}_D)}.
\]
Split $\mathbf{Q}$ into the difference of the two velocity squares, the mollification error in the central copy, and the negative of all other copies of the flux. The first term satisfies
\begin{align*}
 N_r(\boldsymbol{W}\otimes\boldsymbol{W} - \boldsymbol{V}_r\otimes\boldsymbol{V}_r)
 \lesssim{}& r^3 D^{-3}
   \bigl(\|\boldsymbol{W}\|_1 + \|\boldsymbol{V}_r\|_{L^1(\mathcal{Q}_D)} + r^3\bigr)\\
 \lesssim{}& r^6 D^{-3}\mathcal{L}_r.
\end{align*}
Here the terms differentiated on $\boldsymbol{W} - \boldsymbol{V}_r$ carry the extra factor $r/D$. For a derivative on the other factor we used
\[
 r\bigl(\|\nabla\boldsymbol{W}\|_1 + \|\nabla\boldsymbol{V}_r\|_{L^1(\mathcal{Q}_D)}\bigr)
 \lesssim r^3\bigl(1 + \|\nabla\boldsymbol{V}_{\boldsymbol{\xi}}\|_{L^1(\R^3)}\bigr).
\]

On the unit scale let $\boldsymbol{V} = \boldsymbol{V}_{\boldsymbol{\xi}}$. The translation bounds for functions with integrable first derivative and for functions of bounded variation give
\begin{align*}
 \|\boldsymbol{V}_\eps - \boldsymbol{V}\|_1
 \lesssim{}& \eps\|\nabla\boldsymbol{V}\|_1,\\
 \|\nabla\boldsymbol{V}_\eps - \nabla\boldsymbol{V}\|_1
 \lesssim{}& \eps\|\nabla^2\boldsymbol{V}\|_{\TV}.
\end{align*}
For the first inequality one can integrate the derivative on line segments even though $\boldsymbol{V}$ itself need not be integrable. For the second one can first mollify the finite derivative measure and pass to the limit. The same two estimates hold for $\boldsymbol{V}\otimes\boldsymbol{V}$. Boundedness of $\boldsymbol{V}$, $\nabla\boldsymbol{V}$, and their mollifications now gives
\[
 N_r\bigl(\boldsymbol{V}_r\otimes\boldsymbol{V}_r - (\boldsymbol{V}\otimes\boldsymbol{V})_\eps(\cdot/r)\bigr)
 \lesssim r^3\eps.
\]
The remaining translates are bounded in $N_r$ by unfolding and using the exterior decay. Their total is at most
\[
 C r^3\int_{D/(2r)}^\infty (t^{-6} + t^{-7})t^2\dd t
 \lesssim r^3(r/D)^3.
\]
This proves \eqref{eq:errorw}. Finally the integral of the trace of $\mathbf{M}_{r,\boldsymbol{\xi}}^D$ is $C_V r^3$, so \eqref{eq:energyw} follows from \eqref{eq:errorw}.
\end{proof}

We now associate a distributional source to each moving pulse by assigning it two paths. An ideal path $\boldsymbol{X}^0$ and an actual path $\boldsymbol{X}$ satisfy
\begin{equation}\label{eq:twoX}
 (\boldsymbol{X}^0)' = A\boldsymbol{\xi},
 \qquad
 \boldsymbol{X}' = A\boldsymbol{\xi} + \boldsymbol{V}_0(t,\boldsymbol{X}).
\end{equation}
The drift $\boldsymbol{V}_0$ will be fixed from old increments. It is only evaluated at the center in this identity. Differentiate \eqref{eq:wave} and use \eqref{eq:periodic-travel} to obtain
\begin{equation}\label{eq:pulse}
\begin{aligned}
 &\partial_t\boldsymbol{w}_* + \PP\Div(\boldsymbol{w}_*\otimes\boldsymbol{w}_*)
  + \boldsymbol{V}_0(t,\boldsymbol{X})\cdot\nabla\boldsymbol{w}_*\\
 ={}& \PP\bigl\{A'\boldsymbol{\psi}_{r,\boldsymbol{\xi}}^D(\cdot - \boldsymbol{X})
      + A^2\Div\mathbf{Q}_{r,\boldsymbol{\xi}}(\cdot - \boldsymbol{X})\bigr\}.
\end{aligned}
\end{equation}
In particular the velocity of translation cancels the quadratic term with coefficient $A^2$ up to the tensor $\mathbf{Q}_{r,\boldsymbol{\xi}}$. The ideal source and the associated time-integrated tensor are
\begin{equation}\label{eq:impulsetensor}
\begin{aligned}
 \boldsymbol{\mu}_*(t)
 ={}& \kappa_V r^3 A'(t)\boldsymbol{\xi}\,\delta_{\boldsymbol{X}^0(t)},\\
 \mathbf{M}_*
 ={}& \kappa_V r^3\int_{\widetilde{I}_j} A^2\boldsymbol{\xi}\otimes\boldsymbol{\xi}\,\delta_{\boldsymbol{X}^0(t)}\dd t.
\end{aligned}
\end{equation}
We choose a measurable representative of $A'$, setting it to zero on the zero set of $A$ and at points of nondifferentiability. This changes it only on a null set and fixes a representative of $\boldsymbol{\mu}_*$. Copies with the same amplitude use the same representative.
For a smooth test field $\boldsymbol{\phi}$, integration by parts on the entire window gives
\begin{align*}
 \int_{\widetilde{I}_j} A'\boldsymbol{\xi}\cdot\boldsymbol{\phi}(\boldsymbol{X}^0)\dd t
 ={}& {-}\int_{\widetilde{I}_j} A\,\boldsymbol{\xi}\cdot\nabla\boldsymbol{\phi}(\boldsymbol{X}^0)(\boldsymbol{X}^0)'\dd t\\
 ={}& {-}\int_{\widetilde{I}_j} A^2(\boldsymbol{\xi}\otimes\boldsymbol{\xi}):\nabla\boldsymbol{\phi}(\boldsymbol{X}^0)\dd t.
\end{align*}
It follows that
\begin{equation}\label{eq:impulse}
 \int_{\widetilde{I}_j}\boldsymbol{\mu}_*(t)\dd t = \Div\mathbf{M}_*.
\end{equation}
The sign and the use of $\boldsymbol{X}^0$ are essential. We will compare the modulation term in \eqref{eq:pulse} with a low pass of $\boldsymbol{\mu}_*$ only after all the paths have been placed.

\subsection{Positive weights and energy in each time cell}\label{sub:ensemble}

Keep the cells $I_j$ meeting a fixed bounded time interval in physical variables that contains $\supp E$ with a buffer of length one at each end. Use two more cells at each end, and relabel the cells consecutively. All other choices are zero. If $M$ denotes the number kept, then
\begin{equation}\label{eq:M}
 \tau t^* = B^{-2}D^{-2} = \delta^2 B^{-4},
 \qquad
 \log(2 + M) \lesssim_E m^4.
\end{equation}
In this subsection a probability law specifies a convex average. Our final choice will be deterministic. Let $\bar{\boldsymbol{F}}$ denote the average of $\boldsymbol{F}$ on the current cell $I_j$. The dependence of the following fields on $j$ is suppressed.

We first build a symmetric stress tensor in each frequency band. For $d \in \mathcal{W}_{\ell_*}$ define
\begin{equation}\label{eq:Hd}
 \mathbf{H}_d
 = -\nabla\Delta^{-1}\mathcal{P}_d\bar{\boldsymbol{F}}
   - (\nabla\Delta^{-1}\mathcal{P}_d\bar{\boldsymbol{F}})^{\mathsf{T}}.
\end{equation}
Since $\bar{\boldsymbol{F}} = \PP\bar{\boldsymbol{F}}$, the second term has zero row divergence. Lemma~\ref{lem:kernel}, with an additional order minus one multiplier on the band, gives
\begin{equation}\label{eq:Hd-bound}
\begin{gathered}
 \Div\mathbf{H}_d = -\mathcal{P}_d\bar{\boldsymbol{F}},\\
 \|\nabla^k\mathbf{H}_d\|_1
 \lesssim_k d^{1-k}\min\bigl([\bar{\boldsymbol{F}}]_0,\, d^{-1}[\bar{\boldsymbol{F}}]_1\bigr)
 \lesssim_k \rho_m d^{-k}\min(d,1).
\end{gathered}
\end{equation}
Both norms of $\bar{\boldsymbol{F}}$ are estimated by testing the average. The two powers of $d$ in the minimum will permit a bounded total probability.

Next we invert the path average generated by short trajectories. Take a fixed nonzero $\varphi \in C^\infty_c((-1/4,1/4))$, with $0 \le \varphi \le 1$, and put
\[
 \Phi(s) = \int_{-\infty}^s \varphi(\sigma)\dd\sigma,
 \qquad
 c_2 = \int_{\R} \varphi(s)^2\dd s.
\]
For a length parameter $\ell > 0$, let
\begin{equation}\label{eq:avg}
 \mathcal{T}_{\ell,\boldsymbol{\xi}} f(\boldsymbol{x})
 = c_2^{-1}\int_{\R} \varphi(s)^2 f\bigl(\boldsymbol{x} - \ell\boldsymbol{\xi}\Phi(s)\bigr)\dd s.
\end{equation}
The nine directions to be used are
\[
 \Xi = \{\boldsymbol{e}_1,\boldsymbol{e}_2,\boldsymbol{e}_3\}
 \cup \{(\boldsymbol{e}_i \pm \boldsymbol{e}_j)/\sqrt{2} : 1 \le i < j \le 3\}.
\]
The following assertion is stated for a frequency ball, including its zero mode, for later use in Section~\ref{sec:local}.

\begin{lemma}\label{lem:positive}
Fix $C_{\mathrm{sp}} > 0$. There is a sufficiently small constant $c_{\mathrm{tr}} > 0$ with the following property. Suppose $0 < d \le D$ and $\mathbf{H}$ is a real symmetric matrix field with spectrum in $\{|\boldsymbol{k}| \le C_{\mathrm{sp}}/d\}$. Let $\ell = c_{\mathrm{tr}}\min(d,1)$. There are nonnegative trigonometric polynomials $m_{\boldsymbol{\xi}}$ and a real scalar-valued trigonometric polynomial $\rho = \rho(\boldsymbol{x})$ such that
\begin{gather}
 \sum_{\boldsymbol{\xi}\in\Xi} (\mathcal{T}_{\ell,\boldsymbol{\xi}} m_{\boldsymbol{\xi}})\,\boldsymbol{\xi}\otimes\boldsymbol{\xi}
 = \mathbf{H} + \rho\mathbf{I}, \label{eq:positive}\\
 \sum_{\boldsymbol{\xi}\in\Xi} \|m_{\boldsymbol{\xi}}\|_1
 \lesssim \|\mathbf{H}\|_1,
 \qquad
 \supp\widehat{m}_{\boldsymbol{\xi}} \subset \{|\boldsymbol{k}| \le C/d\}. \label{eq:positive-mass}
\end{gather}
Moreover the $m_{\boldsymbol{\xi}}$ are bounded by $C k_d * |\mathbf{H}|$, where $k_d$ is the periodization of $d^{-3}k_*(\cdot/d)$ for a nonnegative band-limited kernel satisfying
\begin{equation}\label{eq:ktail}
 k_*(\boldsymbol{y}) \asymp \prod_{i=1}^3 (1 + y_i^2)^{-6}.
\end{equation}
\end{lemma}

\begin{proof}
Define linear functionals on symmetric matrices by
\[
 L_{\boldsymbol{e}_i}(\mathbf{H}) = H_{ii},
 \qquad
 L_{(\boldsymbol{e}_i \pm \boldsymbol{e}_j)/\sqrt{2}}(\mathbf{H}) = \pm H_{ij}.
\]
Adding and subtracting the matrices in each pair gives
\[
 \sum_{\boldsymbol{\xi}\in\Xi} L_{\boldsymbol{\xi}}(\mathbf{H})\,\boldsymbol{\xi}\otimes\boldsymbol{\xi}
 = \mathbf{H},
 \qquad
 \sum_{\boldsymbol{\xi}\in\Xi} \boldsymbol{\xi}\otimes\boldsymbol{\xi} = 3\mathbf{I}.
\]
With $\mathrm{sinc}(s) = \sin(s)/s$, interpreted continuously at zero, choose
\[
 k_*(\boldsymbol{y})
 = \prod_{i=1}^3
   \bigl(\mathrm{sinc}^2(y_i) + \mathrm{sinc}^2(y_i - \pi/2)\bigr)^6.
\]
The two summands in each parenthesis have no common zero. At infinity the squared sine and cosine give a uniform lower bound after multiplication by $1 + y_i^2$. This proves \eqref{eq:ktail}. The compact Fourier support follows from the interval Fourier transform of the sinc function and convolution.

In this proof let $A_0(\boldsymbol{x}) = C (k_d * |\mathbf{H}|)(\boldsymbol{x})$. The kernel of a smooth cutoff equal to one on the spectrum of $\mathbf{H}$ is bounded in absolute value by a constant times $k_d$, using the rapid decay before periodization. Hence, increasing $C$ if needed,
\begin{equation}\label{eq:slow}
\begin{gathered}
 |L_{\boldsymbol{\xi}}(\mathbf{H})| \le A_0/4,
 \qquad
 \|A_0\|_1 \lesssim \|\mathbf{H}\|_1,\\
 A_0(\boldsymbol{x} - \boldsymbol{y})
 \lesssim (1 + |\boldsymbol{y}|/d)^{36} A_0(\boldsymbol{x}).
\end{gathered}
\end{equation}
The last inequality holds first for the Euclidean kernel by \eqref{eq:ktail}, then for its periodization, and finally under convolution with the positive measure $|\mathbf{H}|\dd\boldsymbol{x}$.

Use $\boldsymbol{\zeta} = d\boldsymbol{k}$ on a fixed ball containing the rescaled spectra of $A_0$ and $\mathbf{H}$. The symbol of \eqref{eq:avg} in this variable is
\[
 t_{\boldsymbol{\xi}}(\boldsymbol{\zeta})
 = c_2^{-1}\int_{\R} \varphi(s)^2
   \exp\bigl(-\mathrm{i}(\ell/d)\Phi(s)\boldsymbol{\xi}\cdot\boldsymbol{\zeta}\bigr)\dd s.
\]
On a slightly larger fixed ball, $t_{\boldsymbol{\xi}} - 1$ and each fixed number of its derivatives are $O(c_{\mathrm{tr}})$. Take $c_{\mathrm{tr}}$ small enough to have $|t_{\boldsymbol{\xi}}| \ge 1/2$. Multiply $t_{\boldsymbol{\xi}}^{-1} - 1$ by a smooth real even cutoff supported in the larger ball, equal to one on the smaller ball. Its kernel, rescaled to length $d$ before periodization, is bounded by
\[
 C c_{\mathrm{tr}} d^{-3}(1 + |\boldsymbol{y}|/d)^{-48}.
\]
Denote the resulting periodic operator by $\mathcal{R}_{\boldsymbol{\xi}}$. It preserves real fields by conjugate symmetry. Set
\[
 m_{\boldsymbol{\xi}}
 = (\mathrm{id} + \mathcal{R}_{\boldsymbol{\xi}})\bigl(A_0 + L_{\boldsymbol{\xi}}(\mathbf{H})\bigr).
\]
The correction obeys, with periodic extension in the integral,
\begin{align*}
 &\bigl|\mathcal{R}_{\boldsymbol{\xi}}\bigl(A_0 + L_{\boldsymbol{\xi}}(\mathbf{H})\bigr)(\boldsymbol{x})\bigr|\\
 \le{}& C c_{\mathrm{tr}}\int_{\R^3} d^{-3}(1 + |\boldsymbol{y}|/d)^{-48} A_0(\boldsymbol{x} - \boldsymbol{y})\dd\boldsymbol{y}\\
 \le{}& C' c_{\mathrm{tr}} A_0(\boldsymbol{x}) \le A_0(\boldsymbol{x})/4.
\end{align*}
Thus $A_0/2 \le m_{\boldsymbol{\xi}} \le 3A_0/2$. Its spectrum has the asserted bound and $\mathcal{T}_{\ell,\boldsymbol{\xi}} m_{\boldsymbol{\xi}} = A_0 + L_{\boldsymbol{\xi}}(\mathbf{H})$. Summation gives \eqref{eq:positive} with $\rho(\boldsymbol{x}) = 3A_0(\boldsymbol{x})$. We use
\[
 \PP\Div(\rho\mathbf{I}) = \PP\nabla\rho = \boldsymbol{0},
\]
which allows the isotropic term to depend on position.
\end{proof}

We now define the primary pulse carrying the old stress. Apply Lemma~\ref{lem:positive} to each $\mathbf{H}_d$, with $C_{\mathrm{sp}}$ large enough also for the low pass used in Section~\ref{sec:local}. Write $m_{d,\boldsymbol{\xi}}$ for the outputs. A nonempty primary choice is a triple $(d,\boldsymbol{\xi},\boldsymbol{y})$, where $\boldsymbol{y} \in \Om$. Put
\begin{equation}\label{eq:main-pulse}
\begin{gathered}
 s = (t - s_j)/\tau,
 \qquad
 \ell = c_{\mathrm{tr}}\min(d,1),\\
 A(t) = \ell\tau^{-1}\varphi(s),
 \qquad
 r^3 = \gamma\tau^2/\ell,
 \qquad
 \boldsymbol{X}^0(t) = \boldsymbol{y} + \ell\boldsymbol{\xi}\Phi(s).
\end{gathered}
\end{equation}
Choose $\gamma > 0$ once and for all so small that even $24$ copies have total nominal energy at most $1/16$. Indeed,
\begin{equation}\label{eq:chosen-mass}
\begin{gathered}
 C_V r^3 A^2 = C_V\gamma\ell\varphi(s)^2,\\
 \mathbf{M}_*
 = \kappa_V\gamma\ell\tau\,\boldsymbol{\xi}\otimes\boldsymbol{\xi}
   \int_{\R} \varphi(s)^2\delta_{\boldsymbol{y} + \ell\boldsymbol{\xi}\Phi(s)}\dd s.
\end{gathered}
\end{equation}
Here and below nominal energy means the energy of the unsmoothed Euclidean copy. Give such choices weight
\begin{equation}\label{eq:prob}
 \frac{m_{d,\boldsymbol{\xi}}(\boldsymbol{y})}{\kappa_V\gamma c_2\ell}\dd\boldsymbol{y}.
\end{equation}
For a fixed $d$ the sum of the weights is bounded by
\[
 \frac{C\|\mathbf{H}_d\|_1}{\kappa_V\gamma c_2\ell} \le C'\rho_m.
\]
The total is bounded by $C\bigl(1 + \log(D/\ell_*)\bigr)\rho_m < 1$ for large $N$. The remaining weight is assigned to the empty primary choice.

Let $\boldsymbol{q}_j^{\mathrm{pr}}$ be the time integral of the ideal source of this primary pulse, set equal to zero for the empty choice. By \eqref{eq:chosen-mass} and \eqref{eq:prob}, the expected tensor divided by $\tau$ is the sum in \eqref{eq:positive} over all bands. The isotropic part is removed by the projection. Thus
\begin{equation}\label{eq:meanpr}
 \PP\EE\boldsymbol{q}_j^{\mathrm{pr}}
 = \tau\PP\Div\sum_{d\in\mathcal{W}_{\ell_*}} \mathbf{H}_d
 = -\tau\mathcal{S}_{\ell_*}\bar{\boldsymbol{F}}.
\end{equation}
A nonempty primary type is available only if its cell meets $e > 2$. Indeed $\boldsymbol{F}$ vanishes almost everywhere on $\{e \le 2\}$, so a cell missing $\{e > 2\}$ has $\mathbf{H}_d = 0$ for every $d$. For every cell admitting a nonempty primary type we have throughout $\widetilde{I}_j$
\[
 \|e'\|_\infty \le \|E'\|_\infty\delta B^{-5/2},
 \qquad
 2\tau\|e'\|_\infty \lesssim_E \delta B^{-4},
 \qquad
 e \ge 3/2.
\]
In particular the normalized energy gap there is at least one.

To compensate the remaining kinetic energy, we first estimate the derivative of the old energy. For each earlier step $i < n$, define
\[
 \lambda_i = L_i/L_n,
 \qquad
 \alpha_i = \sqrt{B_i/B}\,\lambda_i^{-1}.
\]
In the present coordinates, lengths from that step are multiplied by $\lambda_i \ge 1$ and velocities by $\alpha_i \le 1$. By \eqref{eq:keepz}, \eqref{eq:keepw}, and \eqref{eq:tail}, each old increment has supremum at most $C\alpha_i(1 + B_i^{3/2})$. Consequently
\begin{equation}\label{eq:oldsize}
\begin{gathered}
 \|\boldsymbol{v}\|_\infty
 \lesssim \sum_{i<n} \alpha_i(1 + B_i^{3/2})
 \sless B^{3/2},\\
 \|\nabla\boldsymbol{v}\|_2^2
 = -\int_{\Om} \boldsymbol{v}\cdot\Delta\boldsymbol{v}
 \le \|\boldsymbol{v}\|_\infty\|\Delta\boldsymbol{v}\|_1
 \sless B^2.
\end{gathered}
\end{equation}
The approximations are smooth in space. Testing \eqref{eq:DefF} by $\boldsymbol{v}$ and using \eqref{eq:norms} gives
\begin{equation}\label{eq:gaprate}
\begin{gathered}
 \frac{1}{2}\partial_t\|\boldsymbol{v}\|_2^2
 = -\nu\|\nabla\boldsymbol{v}\|_2^2 + \ip{\boldsymbol{F}}{\boldsymbol{v}},\\
 |e_0'|
 \le |e'| + 2\nu\|\nabla\boldsymbol{v}\|_2^2 + 2[\boldsymbol{F}]_0\|\boldsymbol{v}\|_\infty
 \sless B^{3/2} = \tau^{-1}.
\end{gathered}
\end{equation}

Choose a smooth $0 \le \chi_0 \le 1$ which vanishes on $(-\infty, 6]$ and equals one on $[8,\infty)$. Set
\begin{equation}\label{eq:H01}
\begin{aligned}
 M_0(t) ={}& \chi_0(e(t)/\eta)\sqrt{(e_0(t) - 2\eta)_+},\\
 M_1(t) ={}& \biggl(M_0(t)^2 - \sum_{\mathrm{primary}} C_V r^3 A(t)^2\biggr)^{1/2}.
\end{aligned}
\end{equation}
The sum has at most one nonzero term in this section. On its support $e_0 \ge 1$. There the radicand of $M_1$ is bounded below by $1 - 2\eta - 1/16$. In the range $e \le 2$ we have $e_0 = e$. Wherever the cutoff or its derivative is nonzero in this range, the derivative of $M_0$ satisfies
\[
 |M_0'| \le C\frac{|e'|}{\sqrt{\eta}} \lesssim_E \delta B^{-5/2 + \gamma_1/2}.
\]
Indeed the derivative of the cutoff is supported where $6\eta \le e \le 8\eta$, and elsewhere the square root is either suppressed or bounded below by $2\sqrt{\eta}$. For $e > 2$, the bound $e_0 \ge 1$ gives $|M_0'| \lesssim |e_0'|$. The cutoff thus makes $M_0$ locally Lipschitz. By continuity, the radicand of $M_1$ exceeds $1/2$ on an open neighborhood of the support of the primary energy for large $N$. Off that support $M_1=M_0$. Hence $M_1$ is locally Lipschitz as well. On this neighborhood we differentiate $M_1^2$, including the derivative of the primary energy in \eqref{eq:chosen-mass}, of size $O(\tau^{-1})$. Together with \eqref{eq:gaprate} these estimates imply
\begin{equation}\label{eq:Hbound}
 0 \le M_1 \le M_0 \le \sqrt{10},
 \qquad
 |M_1'| \sless \tau^{-1}.
\end{equation}
The same conclusions hold for a group of primary pulses with total nominal energy bounded as above.

Choose a smooth nonnegative function $\psi$ supported in $(-2/3, 2/3)$ with
\[
 \sum_{k\in\Z} \psi(s - k)^2 = 1,
 \qquad
 \psi(s) = 1 \qquad (|s| \le 1/3).
\]
For example normalize a cutoff positive on $[-1/2, 1/2]$ by the square root of the sum of the squares of its integer translates. A compensating pulse based at cell $j$ has fixed direction, initial position $\boldsymbol{y}'$, and parameters
\begin{equation}\label{eq:fill}
\begin{gathered}
 r = B^{-1},
 \qquad
 A_j(t) = C_V^{-1/2}\tau^{-1}\psi\bigl((t - s_j)/\tau\bigr) M_1(t),\\
 \boldsymbol{X}^0(t) = \boldsymbol{y}' + \boldsymbol{\xi}\int_{s_j - 2\tau/3}^t A_j(r')\dd r'.
\end{gathered}
\end{equation}
On $\widetilde{I}_j$ no primary from any other cell is active, since $2/3 + 1/4 < 1$. Thus the restriction of $M_1$ needed in \eqref{eq:fill} is determined by the primary choice in this cell alone. A primary choice and its compensating pulse form a single option for the selection argument.

Conditionally on the primary choice take $\boldsymbol{y}'$ uniform on $\Om$. The translated point measure then has constant expectation $D^{-3}\dd\boldsymbol{x}$, and the integral of $A_j'$ on the window is zero. Hence the full impulse of the compensating pulse has zero expectation. The square partition of unity and $r^3 = \tau^2$ show that for every set of options
\begin{equation}\label{eq:nominal}
 \sum_{\mathrm{all\ pulses}} C_V r^3 A(t)^2
 = \sum_{\mathrm{primary}} C_V r^3 A(t)^2 + M_1(t)^2
 = M_0(t)^2.
\end{equation}
At the ends of the finite grid the omitted terms have zero amplitude by the buffer in \eqref{eq:M}.

We now record the data passed to the selection argument. Denote the sum of the ideal sources assigned to $j$ by $\boldsymbol{\mu}_j$, and let
\[
 \boldsymbol{q}_j = \int_{\widetilde{I}_j} \boldsymbol{\mu}_j(t)\dd t,
 \qquad
 \boldsymbol{G}_j = \boldsymbol{q}_j - \EE\boldsymbol{q}_j.
\]
Integrals here include the portions of the compensating pulse outside $I_j$. Set $\boldsymbol{F}_*(t) = \mathcal{S}_{\ell_*}\boldsymbol{F}(t)$ for the present construction. We record the more general conditions needed in Section~\ref{sec:correction},
\begin{gather}
 \PP\EE\boldsymbol{q}_j = -\int_{I_j} \boldsymbol{F}_*(t)\dd t,
 \qquad
 \boldsymbol{F}_* = \PP\boldsymbol{F}_*, \label{eq:mean}\\
 [\boldsymbol{F}_*]_0 \sless 1,
 \qquad
 [\boldsymbol{F} - \boldsymbol{F}_*]_0 \sless 1,
 \qquad
 [\boldsymbol{F} - \boldsymbol{F}_*]_1 \sless \ell_*, \label{eq:fdata}\\
 \supp_t\boldsymbol{\mu}_j \subset \widetilde{I}_j,
 \qquad
 \|\boldsymbol{\mu}_j(t)\|_{\TV} \sless 1, \label{eq:mudata}\\
 \|\boldsymbol{G}_j\|_{\TV} \sless \tau,
 \qquad
 \boldsymbol{G}_j = \Div\mathbf{M}_j,
 \qquad
 \|\mathbf{M}_j\|_{\TV} \lesssim \tau. \label{eq:Gdata}
\end{gather}
Equations \eqref{eq:meanpr} and \eqref{eq:high} give the first two lines. For the last two use \eqref{eq:impulse} and take $\mathbf{M}_j$ to be the sum of the impulse tensors of the option minus the expectation of this sum. In fact, for both types of pulses,
\begin{equation}\label{eq:options}
\begin{gathered}
 B^{-1} \lesssim r \lesssim B^{-1+\gamma_2/3},
 \qquad
 A \lesssim \tau^{-1},\\
 A r^3 \lesssim \tau,
 \qquad
 A^2 r^3 \lesssim 1,
 \qquad
 |A'|r^3 \sless 1.
\end{gathered}
\end{equation}
For the primary pulse the last three products are bounded, respectively, by $\gamma\tau$, $\gamma\ell$, and $\gamma\|\varphi'\|_\infty$. For the compensating pulse they follow from \eqref{eq:Hbound}. These are the radius and amplitude bounds of \eqref{eq:keepw}, with absolute constants chosen after the fixed profiles.

Finally, we reduce each cell's distribution to a finite option set. Discard discrete types of zero total probability and take the closed support of the joint conditional distribution within each remaining type. This gives a compact option set. The fields $\mathcal{P}_d\boldsymbol{q}_j$, taken jointly over the finitely many $d$, are finite-dimensional real trigonometric polynomials depending continuously on the position parameters. One can also use \eqref{eq:impulse} to see continuity when the direction varies. Their joint expectation lies in the convex hull of the compact image. Indeed in real dimension $k$, affine dependence reduces any finite convex combination to at most $k + 1$ terms. These combinations form a compact set and contain the limit of approximating finite averages.

We can therefore replace the law in each cell by a finite law preserving all these expectations exactly. The $\boldsymbol{G}_j$ are still centered using the original $\EE\boldsymbol{q}_j$. Every linear expression in $\mathcal{P}_d\boldsymbol{G}_j$ has zero average under the finite law. In a cell with identically vanishing amplitudes use the single zero option. Denote expectation under the finite law by $\EE_{\mathrm{fin}}$. More explicitly,
\[
 \EE_{\mathrm{fin}}\mathcal{P}_d\boldsymbol{G}_j
 = \EE_{\mathrm{fin}}\mathcal{P}_d\boldsymbol{q}_j
   - \mathcal{P}_d\EE\boldsymbol{q}_j
 = \boldsymbol{0}
 \qquad (d \in \mathcal{W}_{\ell_*}).
\]
We need no equality between the two unfiltered expectations of $\boldsymbol{q}_j$.

\section{Simultaneous control of the impulses}\label{sec:correction}

We use the old fields of Section~\ref{sub:step} and the finite option setup of Section~\ref{sub:ensemble}. In particular $\boldsymbol{v}$ has the stated regularity, \eqref{eq:oldF} holds, and the centered columns have zero mean after every $\mathcal{P}_d$. We require \eqref{eq:mean} to \eqref{eq:Gdata}, with time-measurable Fourier coefficients of $\boldsymbol{F}_*$ and of each possible $\boldsymbol{\mu}_j$. We allow $\boldsymbol{F}_*$ to differ from $\mathcal{S}_{\ell_*}\boldsymbol{F}$ and impose the following condition for almost every time,
\begin{equation}\label{eq:grid-support}
 t\notin\bigcup_{j=1}^M I_j\quad\Longrightarrow\quad \boldsymbol{F}_*(t)=\boldsymbol{0}.
\end{equation}
For $\boldsymbol{F}_*=\mathcal{S}_{\ell_*}\boldsymbol{F}$ this follows from \eqref{eq:oldzero} and the choice of the grid. The purpose of the selection is to keep a time primitive small after both transport and diffusion. The velocity correction will be the curl of this primitive together with a term supported on the short windows.

\subsection{Damped transport of potentials}\label{sub:flow}

For each $d\in\mathcal{W}_{\ell_*}$ put
\begin{equation}\label{eq:R01}
 R_0=B^{9/20}d,\qquad R_1=B^{11/20}d.
\end{equation}
Use the two lengths to split the old velocity. Write $\boldsymbol{v}_\lambda=\mathcal{P}_\lambda\boldsymbol{v}$ for $\lambda=2^{-i}D$, $i=0,1,\ldots$. On each band we invert the Laplacian on $\Delta\boldsymbol{v}$. The kernel proof of Lemma~\ref{lem:kernel} gives
\begin{equation}\label{eq:oldbands}
 \|\nabla^j\boldsymbol{v}_\lambda\|_1\lesssim_j\sqrt{B}\,\lambda^{2-j},
 \qquad
 \|\nabla^j\boldsymbol{v}_\lambda\|_\infty\lesssim_j\sqrt{B}\,\lambda^{-1-j}.
\end{equation}
Define the drift $\boldsymbol{u}_d$ and the remainder $\boldsymbol{v}_d^{\rm f}$ by
\[
 \boldsymbol{u}_d=\sum_{\lambda\ge R_0}\boldsymbol{v}_\lambda,\qquad
 \boldsymbol{v}_d^{\rm f}=\boldsymbol{v}-\boldsymbol{u}_d.
\]
The remainder contains the complementary wavelengths $\lambda<R_0$. An empty sum is zero. The geometric series in \eqref{eq:oldbands} yield
\begin{align}
 \|\boldsymbol{u}_d\|_\infty+R_0\|\nabla\boldsymbol{u}_d\|_\infty
   \lesssim{}& \sqrt{B}\,R_0^{-1},\nonumber\\
 \|\boldsymbol{v}_d^{\rm f}\|_1+R_0\|\nabla\boldsymbol{v}_d^{\rm f}\|_1
   \lesssim{}& \sqrt{B}\,R_0^2.\label{eq:fine}
\end{align}

To majorize the deformation produced by $\boldsymbol{u}_d$, let $K_\lambda^+$ be the periodization of $\lambda^{-3}(1+|\boldsymbol{x}/\lambda|^2)^{-6}$. For the current band define
\[
 \mathcal{M}_\lambda=\lambda^{-1}K_\lambda^+*|\boldsymbol{v}_\lambda|,\qquad
 \mathcal{M}=\sum_{\lambda\ge R_0}\mathcal{M}_\lambda
    =\mathcal{M}_{\rm mid}+\mathcal{M}_{\rm far}.
\]
The middle part uses $R_0\le\lambda<R_1$, the far part $\lambda\ge R_1$. All these coefficients depend on $d$, an index we sometimes omit. A reproducing kernel for the annulus has $j$-th derivative bounded by $C_j\lambda^{-j}K_\lambda^+$. The derivatives of $K_\lambda^+$ satisfy the same estimates. It follows that
\begin{equation}\label{eq:maj}
 |\nabla^j\boldsymbol{u}_d|\le C_jd^{1-j}\mathcal{M}\quad(j\ge 1),
 \qquad
 |\nabla^j\mathcal{M}|\le C_jd^{-j}\mathcal{M}\quad(j\ge 0).
\end{equation}
Indeed each summand on the left in the drift estimate is bounded by $C_j\lambda^{1-j}\mathcal{M}_\lambda$, and $\lambda\ge d$. By \eqref{eq:oldbands},
\begin{align}
 \|\mathcal{M}_\lambda\|_1\lesssim{}& \sqrt{B}\,\lambda,
 &
 \|\mathcal{M}_\lambda\|_\infty\lesssim{}& \sqrt{B}\,\lambda^{-2},\nonumber\\
 \|\mathcal{M}_{\rm mid}\|_1\lesssim{}& \sqrt{B}\,R_1,
 &
 \|\mathcal{M}_{\rm far}\|_\infty\lesssim{}& \sqrt{B}\,R_1^{-2}.
 \label{eq:maj-norms}
\end{align}
The same geometric summation from $R_0$ gives
\[
 \|\mathcal{M}\|_\infty\lesssim\sqrt{B}\,R_0^{-2}.
\]
The envelopes are smooth in space and continuous in time.

We use the forward solution operator $\mathcal{U}_d(t,s)$, acting componentwise, for
\begin{equation}\label{eq:transport}
 (\partial_t+\mathcal{B}_d)\boldsymbol{Y}=\boldsymbol{0},\qquad
 \mathcal{B}_d=\boldsymbol{u}_d\cdot\nabla+\kappa_d,\qquad
 \kappa_d=C_\star\mathcal{M}.
\end{equation}
The operator $\mathcal{B}_d$ is used only in this section. Along a trajectory of $\boldsymbol{u}_d$ the solution is multiplied by the exponential of minus the integral of $\kappa_d$. For subsequent estimates put
\[
 \sn{\boldsymbol{Y}}{k}{p}=\sum_{i=0}^k d^i\|\nabla^i\boldsymbol{Y}\|_p.
\]

\begin{lemma}\label{lem:damped}
One can fix $C_\star$ independently of the step, the band and the time interval so that, for $0\le k\le 6$, $p\in\{1,\infty\}$ and $\boldsymbol{Y}\in W^{k,p}(\Om)$,
\begin{equation}\label{eq:damped}
 \sn{\mathcal{U}_d(t,s)\boldsymbol{Y}}{k}{p}\lesssim_k\sn{\boldsymbol{Y}}{k}{p}
 \qquad(t\ge s).
\end{equation}
\end{lemma}
\begin{proof}
For smooth initial data write $\boldsymbol{Y}(t)=\mathcal{U}_d(t,s)\boldsymbol{Y}(s)$. Along a trajectory let $Y_i$ be the sum of the absolute values of all partial derivatives of order $i$ of all components, multiplied by $d^i$. Denote the upper right derivative along the trajectory by $D^+$. In commuting an order $i$ derivative with $\boldsymbol{u}_d\cdot\nabla$, a term with $j\ge 1$ derivatives on $\boldsymbol{u}_d$ is bounded after weighting by
\[
 C d^i d^{1-j}\mathcal{M}\,d^{-(i+1-j)}Y_{i+1-j}
 =C\mathcal{M}Y_{i+1-j}.
\]
A term with $j\ge 1$ derivatives on $\kappa_d$ is bounded by
\[
 C C_\star d^i d^{-j}\mathcal{M}\,d^{-(i-j)}Y_{i-j}
 =C C_\star\mathcal{M}Y_{i-j}.
\]
The undifferentiated damping contributes $-C_\star\mathcal{M}Y_i$, including at zeros in the upper derivative inequality. A constant $C_6$ independent of $C_\star$ therefore suffices in
\[
 D^+Y_i\le -(C_\star-C_6)\mathcal{M}Y_i
           + C_6(1+C_\star)\mathcal{M}\sum_{j<i}Y_j.
\]
Take $C_\star\ge 2C_6+1$, then choose $0<\vartheta<1$ so that
\[
 C_6(1+C_\star)\frac{\vartheta}{1-\vartheta}\le\frac{C_\star}{4}.
\]
Multiplying by $\vartheta^i$ and summing gives
\[
 D^+\sum_{i=0}^k\vartheta^i Y_i
 \le -\frac{C_\star}{4}\,\mathcal{M}\sum_{i=0}^k\vartheta^i Y_i.
\]
The weights are fixed. The trajectory map preserves volume by $\Div\boldsymbol{u}_d=0$. Taking suprema or integrating gives \eqref{eq:damped}. For general data, mollify in space at time $s$. The characteristic formula gives distributional convergence of the transported fields. For $p=1$ the estimate on differences gives convergence in $W^{k,1}$. For $p=\infty$ the bounds on all derivatives through order $k$ pass to the limit by weak-$*$ lower semicontinuity of the $L^\infty$ norm.
\end{proof}

To quantify the cost of the damping factor, consider any scalar or vector field $\boldsymbol{Y}$ satisfying
\begin{equation}\label{eq:pair-hyp}
 \|\boldsymbol{Y}\|_\infty\sless\tau d^{-2},\qquad
 \|\boldsymbol{Y}\|_1\sless\sqrt{B}\,d^3\sigma_d.
\end{equation}
By \eqref{eq:maj-norms} we obtain
\begin{align}
 \|\mathcal{M}\boldsymbol{Y}\|_1
 \le{}& \|\mathcal{M}_{\rm mid}\|_1\|\boldsymbol{Y}\|_\infty
       + \|\mathcal{M}_{\rm far}\|_\infty\|\boldsymbol{Y}\|_1\nonumber\\
 \sless{}& \sqrt{B}\,R_1\tau d^{-2}+B R_1^{-2}d^3\sigma_d\nonumber\\
 ={}& B^{-9/20}d^{-1}+B^{-1/10}d\sigma_d=:b_{\rm cost}(d).\label{eq:pair}
\end{align}
For $d\ge\ell_*$ the two bounds we need are
\begin{align*}
 b_{\rm cost}(d)\le{}& B^{-9/20+\gamma_2}+B^{-1/10},\\
 d^{-1}b_{\rm cost}(d)\le{}& B^{-9/20+2\gamma_2}+B^{-1/10}.
\end{align*}
These are uniform even at the longest wavelengths because $d\sigma_d\le 1$. In applications $\boldsymbol{Y}$ can also be an individual weighted derivative of the potential. This estimate explains why both norms in \eqref{eq:pair-hyp} must be obtained for the same choice.

\subsection{One choice for all intervals and both evolution times}\label{sub:select}

We first recall the elementary finite-dimensional fact used in the selection. We include the proof to specify the constant in the presence of the group constraints. See Beck and Fiala \cite{BF} and Doerr \cite{Doerr}.

\begin{lemma}[Grouped rounding]\label{lem:round}
Let each of finitely many groups $j$ carry a finite list of real columns $c_{j,l}\in\R^k$ and probabilities $p_{j,l}$. Suppose $\|c_{j,l}\|_{\ell^1}\le\Lambda$ for all $j,l$. There is an index $l(j)$ in each group such that
\begin{equation}\label{eq:round}
 \biggl\|\sum_j\Bigl(c_{j,l(j)}-\sum_l p_{j,l}c_{j,l}\Bigr)
       \biggr\|_{\ell^\infty}\le 2\Lambda.
\end{equation}
\end{lemma}
\begin{proof}
The assertion holds directly when $\Lambda=0$. Start with the prescribed weights and freeze coordinates once they belong to $\{0,1\}$. If there are $s>0$ unfrozen weights, at most $s/2$ groups have such weights, since group sums are one. Impose the equations preserving these group sums. Also preserve the current weighted sum in every row for which the sum of the absolute entries over the unfrozen columns exceeds $2\Lambda$. If there are $r$ such rows, then
\[
 2\Lambda r<\sum_{\rm unfrozen}\|c_{j,l}\|_{\ell^1}\le\Lambda s
\]
when $r>0$, and $r<s/2$ in either case. Thus fewer than $s$ equations constrain the motion. Move along a nonzero null vector up to the first new face of the unit cube. Repeat until all weights are frozen.

The unfrozen absolute row mass is nonincreasing. At the first time a row is released, or initially if it was never constrained, this mass is at most $2\Lambda$. Each remaining weight can change by at most one between release and the end. The total error of the row is therefore at most $2\Lambda$. Each group ends with exactly one selected column.
\end{proof}

For the current step choose a single bound $A_0$ for all cells, options and bands in \eqref{eq:Gdata}. This parameter may grow polynomially in $m$ and is distinct from the function $A_0(\boldsymbol{x})$ in the proof of Lemma~\ref{lem:positive}. We require
\[
 1\le A_0\sless 1,\qquad \|\boldsymbol{G}_j\|_{\TV}+\|\mathbf{M}_j\|_{\TV}\le A_0\tau.
\]
In the next lemma put
\[
 P:=10+M+B+D+\ell_*^{-1}.
\]

\begin{lemma}[Simultaneous selection]\label{lem:choose}
Assume the finite option and drift hypotheses of this section. Each option satisfies $\boldsymbol{G}_j=\Div\mathbf{M}_j$ and the preceding bounds on $\boldsymbol{G}_j,\mathbf{M}_j$. In each group we require $\EE_{\mathrm{fin}}\mathcal{P}_d\boldsymbol{G}_j=\boldsymbol{0}$ for every $d$. A single selection of the options in all $M$ groups satisfies the following estimate for every $d\in\mathcal{W}_{\ell_*}$, every nonempty interval $I$ of consecutive indices and every $t\ge\sigma\ge\max_{j\in I}s_j$,
\begin{align}
 &\Bigl|\sum_{j\in I}\mathcal{U}_d(\sigma,s_j)
            \e^{\nu(t-s_j)\Delta}\mathcal{K}_d\boldsymbol{G}_j\Bigr|_{3,\infty;d}
 \nonumber\\
 \le{}& C A_0(\log P)^{11}
       \tau d^{-2}\sigma_d\exp\bigl[-c'(t-\sigma)/T_d^0\bigr].
 \label{eq:chosen}
\end{align}
The constants $C,c'>0$ are independent of $A_0$ and of the step. For real numbers $\omega_j$ with $j\in I$, multiplying each summand by $\omega_j$ multiplies the bound by at most
\[
 \max_{j\in I}|\omega_j|
 + \sum_{j:\, j,j+1\in I}|\omega_{j+1}-\omega_j|.
\]
The operators $\mathcal{U}_d$ are determined before this selection. The same selection works for all the weights, which may be chosen after the options have been fixed.
\end{lemma}

\begin{proof}
Index the cells in increasing order of $s_j$. Complete their number to a power of two by appending deterministic zero options at the successive grid times. The proof proceeds in four stages.

First, we introduce scalar functions of space and one extra time variable. Fix a dyadic interval $I'$ of the completed index set, and let $j_*$ be its last index, so that $s_{j_*}$ is its last midpoint. Fix a band $d$, a component $a\in\{1,2,3\}$ and a multi-index $\alpha$ of length at most three. For $j\in I'$ write $\boldsymbol{G}_{j,l}=\Div\mathbf{M}_{j,l}$ for the centered impulse of option $l$ in cell $j$. For $w\ge 0$ define the scalar function
\begin{equation}\label{eq:columns}
 f_{j,l}^{a,\alpha}(\boldsymbol{x},w)
 =\frac{d^{2+|\alpha|}}{\tau\sigma_d}
   \e^{c'w/T_d^0}\Bigl[\partial^\alpha
   \bigl(\mathcal{U}_d(s_{j_*},s_j)
       \e^{\nu(s_{j_*}-s_j+w)\Delta}\mathcal{K}_d\boldsymbol{G}_{j,l}\bigr)(\boldsymbol{x})\Bigr]_a.
\end{equation}
Choose $0<c'<c_0/2$ with $c_0$ from \eqref{eq:heat}. Multiply the periodic extension by a smooth cutoff equal to one on $\mathcal{Q}_D$, supported in the interior of $3\mathcal{Q}_D$, whose derivatives of order $k$ cost $C_kD^{-k}$. Denote the result by $F_{j,l}^{a,\alpha}$ and set it to zero for $j\notin I'$. We suppress $a,\alpha$ in $f_{j,l}$ and $F_{j,l}$ below.

Set $T_0=T_d^0$ for the next estimates. On a band the available size of $\boldsymbol{G}_{j,l}$ in \eqref{eq:heat} is at most
\[
 \min\bigl(\|\boldsymbol{G}_{j,l}\|_{\TV},d^{-1}\|\mathbf{M}_{j,l}\|_{\TV}\bigr)
 \le A_0\tau\sigma_d.
\]
Let $p\in\{1,\infty\}$. For $0\le k\le 3$, each normalized spatial derivative of order $k$ in the column is bounded in $L^p$ by using \eqref{eq:damped} up to order $|\alpha|+k\le 6$. The heat estimate \eqref{eq:heat} applies to the input of this transport. For $i=0,1$ the resulting bound for $\partial_w^i\nabla^k f_{j,l}$ is
\begin{align*}
 &C\frac{d^{2+|\alpha|}}{\tau\sigma_d}
   d^{1-|\alpha|-k-3(1-1/p)}
   A_0\tau\sigma_d T_0^{-i}
   \e^{-c_0(s_{j_*}-s_j)/T_0-(c_0-c')w/T_0}\\
 \le{}& C A_0 d^{3/p-k}T_0^{-i}\e^{-(c_0-c')w/T_0}.
\end{align*}
A derivative in $w$ acts on the exponential weight or on the heat operator before transport. Thus the heat derivative costs $T_0^{-1}$ without increasing the order needed in \eqref{eq:damped}. The spatial cutoff meets at most $27$ copies of the period cube up to null sets, and $D^{-1}\le d^{-1}$. We obtain
\begin{align}
 \|\partial_w^i\nabla^k F_{j,l}(\cdot,w)\|_1
 \le{}& C A_0 d^{3-k} T_0^{-i}\e^{-c_2' w/T_0},\nonumber\\
 \|\partial_w^i\nabla^k F_{j,l}(\cdot,w)\|_\infty
 \le{}& C A_0 d^{-k} T_0^{-i}\e^{-c_2' w/T_0}
 \label{eq:column-norms}
\end{align}
for some $c_2'>0$. In particular, with $\mathcal{D}_{\rm mix}=\partial_1\partial_2\partial_3\partial_w$,
\begin{equation}\label{eq:mixed}
 \int_0^\infty\int_{\R^3}|\mathcal{D}_{\rm mix} F_{j,l}(\boldsymbol{x},w)|\dd\boldsymbol{x}\dd w
 \le C A_0.
\end{equation}
The factor $d^3$ in the first line of \eqref{eq:column-norms} cancels against the three derivatives. The time derivative similarly pays for the length of the heat interval.

Next, we discretize these functions into a finite set of rows. For each $d$, restrict $w$ to $[0,W_d]$, where
\[
 W_d=C_0 T_0\log P,\qquad \e^{-c_2'C_0\log P}\le P^{-5}.
\]
On each spatial axis of $3\mathcal{Q}_D$ and on this time axis use equally spaced subdivisions. Choose the least powers of two for the numbers of subintervals for which the mesh widths satisfy
\[
 \Delta x_i\le d P^{-4},\qquad
 \Delta w\le T_0 P^{-4}.
\]
The numbers of dyadic levels are at most $C\log P$. Indeed the required subdivision counts before rounding up are at most $3(D/\ell_*)P^4$ and $C_0 P^4\log P$.

Set one row for each $I',d,\alpha$, component $a$ and product rectangle $R$ of four dyadic grid intervals. The entry of the column for the given option is
\[
 c_{j,l}(I',d,\alpha,a,R)=\int_R\mathcal{D}_{\rm mix} F_{j,l}.
\]
For each fixed row all operators in \eqref{eq:columns}, including the transport to $s_{j_*}$, are independent of the option. As $\mathcal{K}_d\boldsymbol{G}_{j,l}=\curl(-\Delta)^{-1}\mathcal{P}_d\boldsymbol{G}_{j,l}$, the row is a linear functional of $\mathcal{P}_d\boldsymbol{G}_{j,l}$. Its mean in every group is zero by the joint finite reduction. At fixed levels in the four axes the rectangles have disjoint interiors. For one column the sum of absolute entries at those levels is bounded by \eqref{eq:mixed}. The numbers of dyadic index intervals containing the given cell and of bands are at most $C\log P$ each. Including the fixed derivative orders and components, this gives
\begin{equation}\label{eq:columncount}
 \|c_{j,l}\|_{\ell^1}\le C A_0(\log P)^{1+1+4}
       =C A_0(\log P)^6.
\end{equation}
Apply Lemma~\ref{lem:round} once to this entire matrix. For the selected options $l(j)$ write $f_j=f_{j,l(j)}$, $F_j=F_{j,l(j)}$ and $\boldsymbol{G}_j=\boldsymbol{G}_{j,l(j)}$.

We now reconstruct the values at every point from the rounded sums. Write $x_i^-$ for the left endpoints of the three spatial axes. At any grid point $(\boldsymbol{x},w)$, integration on the product of $[x_i^-,x_i]$ and $[w,W_d]$ gives
\[
 \int_{[x_1^-,x_1]\times[x_2^-,x_2]\times[x_3^-,x_3]\times[w,W_d]}
                \mathcal{D}_{\rm mix} F_j
 =F_j(\boldsymbol{x},W_d)-F_j(\boldsymbol{x},w).
\]
All other faces disappear because of the spatial cutoff. Each of the four intervals can be decomposed into at most $C\log P$ dyadic grid intervals, by the binary expansion of its length. For each rectangle, \eqref{eq:round} and \eqref{eq:columncount} bound the selected sum by $C A_0(\log P)^6$. There are at most $C(\log P)^4$ rectangles in the product. The remaining face at $W_d$ contributes at most $C A_0 M P^{-5}$ by \eqref{eq:column-norms}. The selected sum of $F_j(\boldsymbol{x},w)$ over $I'$ is therefore bounded at grid points by
\[
 C A_0\bigl((\log P)^{10}+M P^{-5}\bigr).
\]
For $0\le w\le W_d$, the cost for the entire sum of passing to a nearest grid point is bounded by
\[
 C A_0 M\biggl(d^{-1}\sum_{i=1}^3\Delta x_i+T_0^{-1}\Delta w\biggr)
 \le C' A_0 M P^{-4}
\]
by \eqref{eq:column-norms}. For $w\ge W_d$ use the exponential bound directly. On the central cube this proves
\[
 \sup_{w\ge 0}\,\Bigl\|\sum_{j\in I'} f_j(\cdot,w)\Bigr\|_\infty
 \le C A_0(\log P)^{10}.
\]
This step sums the signed entries before taking absolute values.

Finally, we pass to the second evolution time. For a dyadic block $I'$ contained in $I$ with last index $j_*$, take $w=t-s_{j_*}$. With $\boldsymbol{Y}_j=\mathcal{K}_d\boldsymbol{G}_j$, the evolution property gives
\begin{align*}
 &\sum_{j\in I'}\mathcal{U}_d(\sigma,s_j)\e^{\nu(t-s_j)\Delta}\boldsymbol{Y}_j\\
 ={}& \mathcal{U}_d(\sigma,s_{j_*})
      \sum_{j\in I'}\mathcal{U}_d(s_{j_*},s_j)
                     \e^{\nu(s_{j_*}-s_j+w)\Delta}\boldsymbol{Y}_j.
\end{align*}
Here $s_{j_*}\le\sigma\le t$. The common left factor on the right acts on the entire signed block. The heat operator has stayed to the right of both transport operators. The estimates for all $\alpha$ give its scaled norm of order three before this last transport. Use \eqref{eq:damped} and
\[
 \e^{-c'w/T_0}\le\e^{-c'(t-\sigma)/T_0}.
\]
An arbitrary interval of true indices is the disjoint union of at most $C\log P$ dyadic blocks contained in it. This gives the power eleven in \eqref{eq:chosen}. For the weighted assertion apply summation by parts to initial subintervals of $I$. Explicitly, for $I=\{p,\ldots,r\}$ and summands $\boldsymbol{Z}_j$,
\[
 \sum_{j=p}^r \omega_j\boldsymbol{Z}_j
 =\omega_r\sum_{j=p}^r \boldsymbol{Z}_j
  + \sum_{i=p}^{r-1}(\omega_i-\omega_{i+1})\sum_{j=p}^i \boldsymbol{Z}_j.\qedhere
\]
\end{proof}

\subsection{The equation for the correction}\label{sub:equation}

Keep the selected options and set
\[
 \boldsymbol{\mu}=\sum_j\boldsymbol{\mu}_j.
\]
For the first construction put
\begin{equation}\label{eq:timecap}
 \beta=c_E\min\bigl(1,\sqrt{\delta_{n+1}}\bigr),\qquad
 T_d=\min\bigl(C_{\rm cut}T_d^0\log B,\ \beta\sqrt{B}\,D^2\bigr).
\end{equation}
The constant $c_E>0$ will be small and $C_{\rm cut}$ large. In original time units the second bound is precisely $\beta$. Both bounds are much larger than $\tau$, since $d\ge\ell_*$ and $D\delta_{n+1}=B^{1-\gamma_1}$. Fix a smooth function $0\le\omega\le 1$ on $[0,\infty)$, equal to one on $[0,1/2]$ and zero on $[1,\infty)$. For the argument of Section~\ref{sec:local} we allow the alternative $\omega\equiv 1$, with no time cutoff and no $T_d$ in any weight.

To replace each cell's distributed source by an atom at its midpoint, define the short primitive by
\begin{align}
 \boldsymbol{\Sigma}(t)
 ={}& \sum_j\biggl[\int_{-\infty}^t
        \bigl(\ind_{I_j}(r)\boldsymbol{F}_*(r)+\boldsymbol{\mu}_j(r)\bigr)\dd r
 \nonumber\\
      &\phantom{\sum_j\biggl[}{}
        - \ind_{\{t\ge s_j\}}
          \biggl(\int_{I_j}\boldsymbol{F}_*(r)\dd r+\boldsymbol{q}_j\biggr)\biggr],
 \nonumber\\
 \boldsymbol{Z}_d^0(t)
 ={}& {-}\mathcal{K}_d\boldsymbol{\Sigma}(t).\label{eq:short}
\end{align}
When $\boldsymbol{F}_*$ is a distribution, the expression for $\boldsymbol{Z}_d^0$ means integration after applying $\mathcal{K}_d$. It involves only finitely many Fourier coefficients. In particular $\boldsymbol{\Sigma}$ can be read throughout as a list of these time primitives of Fourier coefficients. The $j$-th summand of $\boldsymbol{\Sigma}$ is supported in $\widetilde{I}_j$, so at most two terms occur at each time. By \eqref{eq:heat}, \eqref{eq:fdata}, \eqref{eq:mudata} and $\mathcal{K}_d=\mathcal{K}_d\PP$,
\begin{equation}\label{eq:Zbounds}
 \sn{\boldsymbol{Z}_d^0}{3}{1}\sless\tau d,\qquad
 \sn{\boldsymbol{Z}_d^0}{3}{\infty}\sless\tau d^{-2}.
\end{equation}
In particular we have used no small factor $\sigma_d$ in the second bound.

We now evolve the centered atoms under damped transport and heat diffusion. For $\sigma\le t$, put
\begin{align}
 \omega_{d,j}(t)
 ={}& \omega\bigl((t-s_j)/T_d\bigr)\qquad(s_j\le t),\nonumber\\
 \boldsymbol{\Psi}_d(\sigma;t)
 ={}& {-}\sum_{s_j\le\sigma} \omega_{d,j}(t)
        \mathcal{U}_d(\sigma,s_j)\e^{\nu(t-s_j)\Delta}\mathcal{K}_d\boldsymbol{G}_j,\nonumber\\
 \boldsymbol{\Psi}_d(t)
 ={}& \boldsymbol{\Psi}_d(t;t),\qquad
      \boldsymbol{Y}_d(t)=\boldsymbol{\Psi}_d(t)+\boldsymbol{Z}_d^0(t),\nonumber\\
 \boldsymbol{z}_d
 ={}& \curl\boldsymbol{Y}_d,\qquad
      \boldsymbol{z}=\sum_{d\in\mathcal{W}_{\ell_*}}\boldsymbol{z}_d.
 \label{eq:pot}
\end{align}
In the alternative construction all $\omega_{d,j}$ are one. These definitions give solenoidal mean-zero velocities. We take the primitives to be right continuous. The jump $\boldsymbol{Y}_d(s_j+)-\boldsymbol{Y}_d(s_j-)$, including the jump of $\boldsymbol{Z}_d^0$, is
\begin{equation}\label{eq:jump}
 \mathcal{K}_d\biggl(\int_{I_j}\boldsymbol{F}_*(r)\dd r+\boldsymbol{q}_j-\boldsymbol{G}_j\biggr)
 =\mathcal{K}_d\biggl(\int_{I_j}\boldsymbol{F}_*(r)\dd r+\PP\EE\boldsymbol{q}_j\biggr)=0.
\end{equation}
The second equality uses \eqref{eq:mean} with the original expectation, which is also the centering used to define $\boldsymbol{G}_j$.
Thus even the potential is continuous there. On the finitely many pieces between midpoints, the fields are locally Lipschitz into every $C^k_x$, by the finite band inputs, \eqref{eq:fdata}, \eqref{eq:mudata} and smooth spatial coefficients of the transport. The cancellation glues the pieces in the same class.

The weights in \eqref{eq:pot}, restricted to $s_j\le\sigma$, have supremum plus total variation bounded by the fixed constant
\[
 1+\int_0^\infty|\omega'(r)|\dd r.
\]
By Lemma~\ref{lem:choose} the first of the following bounds holds. The second follows by summation of absolute values,
\begin{align}
 \sn{\boldsymbol{\Psi}_d(\sigma;t)}{3}{\infty}
 \sless{}& \tau d^{-2}\sigma_d\,\e^{-c'(t-\sigma)/T_d^0},
 \label{eq:Ainf}\\
 \sn{\boldsymbol{\Psi}_d(\sigma;t)}{3}{1}
 \sless{}& \sqrt{B}\,d^3\sigma_d\,\e^{-c'(t-\sigma)/T_d^0}.
 \label{eq:Aone}
\end{align}
In detail, \eqref{eq:heat} and \eqref{eq:damped} bound the $j$-th summand in the second norm by
\[
 C A_0 \tau d\sigma_d\,\e^{-c_0(t-s_j)/T_d^0}.
\]
The spacing gives
\[
 \sum_{s_j\le\sigma}\tau\e^{-c_0(t-s_j)/T_d^0}
 \le\frac{\tau\e^{-c_0(t-\sigma)/T_d^0}}{1-\e^{-c_0\tau/T_d^0}}
 \lesssim T_d^0 \e^{-c_0(t-\sigma)/T_d^0}.
\]
We used $T_d^0\ge \sqrt{B}\,\ell_*^2\gg\tau$. Both estimates apply to the weights obtained by replacing $\omega$ by $\omega'$, since $\omega'$ has bounded variation. The short part in \eqref{eq:Zbounds} fits the integral estimate since
\[
 \frac{\tau d}{\sqrt{B}\,d^3\sigma_d}
 =B^{-2}\max(d^{-2},d^{-1})\le B^{-2+2\gamma_2}.
\]
At $\sigma=t$ we conclude
\begin{align}
 \sn{\boldsymbol{Y}_d}{3}{\infty}\sless{}& \tau d^{-2},
 &
 \sn{\boldsymbol{Y}_d}{3}{1}\sless{}& \sqrt{B}\,d^3\sigma_d,\label{eq:Yall}\\
 \sn{\boldsymbol{z}_d}{2}{\infty}\sless{}& \tau d^{-3},
 &
 \sn{\boldsymbol{z}_d}{2}{1}\sless{}& \sqrt{B}\,d^2\sigma_d.\label{eq:zall}
\end{align}
The derivative bounds for the transported fields follow from the transport estimate without preserving frequency localization.

Next, we compute the commutator between diffusion and damped transport. With the convention $[\mathcal{L}_1,\mathcal{L}_2]=\mathcal{L}_1\mathcal{L}_2-\mathcal{L}_2\mathcal{L}_1$, differentiation of the flow in its two time variables on each smooth spatial input gives
\[
 \partial_t\mathcal{U}_d(t,s)=-\mathcal{B}_d(t)\mathcal{U}_d(t,s),\qquad
 \partial_s\mathcal{U}_d(t,s)=\mathcal{U}_d(t,s)\mathcal{B}_d(s).
\]
These equalities hold in each fixed spatial $C^k$ norm on such inputs, by the characteristic formula and the evolution property. In particular
\begin{align*}
 \partial_\sigma\bigl(\mathcal{U}_d(t,\sigma)\Delta\mathcal{U}_d(\sigma,s)\bigr)
 ={}& \mathcal{U}_d(t,\sigma)
      \bigl(\mathcal{B}_d(\sigma)\Delta-\Delta\mathcal{B}_d(\sigma)\bigr)
      \mathcal{U}_d(\sigma,s),\\
 [\Delta,\mathcal{U}_d(t,s)]
 ={}& {-}\int_s^t \mathcal{U}_d(t,\sigma)
      [\Delta,\mathcal{B}_d(\sigma)]\mathcal{U}_d(\sigma,s)\dd\sigma.
\end{align*}
For $\boldsymbol{Y}_{\rm h}(t)=\e^{\nu(t-s)\Delta}\boldsymbol{Y}_s$ the residual on $-\mathcal{U}_d(t,s)\boldsymbol{Y}_{\rm h}(t)$ is
\[
 (\partial_t+\mathcal{B}_d-\nu\Delta)\bigl(-\mathcal{U}_d(t,s)\boldsymbol{Y}_{\rm h}(t)\bigr)
   =\nu[\Delta,\mathcal{U}_d(t,s)]\boldsymbol{Y}_{\rm h}(t).
\]
Consequently, in time distributions,
\begin{equation}\label{eq:Aeq}
 (\partial_t+\mathcal{B}_d-\nu\Delta)\boldsymbol{\Psi}_d
 =-\sum_j\delta_{s_j}\mathcal{K}_d\boldsymbol{G}_j
   + \boldsymbol{E}_d^{\rm cut}+\boldsymbol{E}_d^{\rm com},
\end{equation}
where
\begin{align}
 \boldsymbol{E}_d^{\rm cut}
 ={}& {-}\sum_{s_j\le t}\omega_{d,j}'(t)
       \mathcal{U}_d(t,s_j)\e^{\nu(t-s_j)\Delta}\mathcal{K}_d\boldsymbol{G}_j,\label{eq:cutdef}\\
 \boldsymbol{E}_d^{\rm com}
 ={}& \nu\int_{-\infty}^t\mathcal{U}_d(t,\sigma)
       [\Delta,\mathcal{B}_d(\sigma)]\boldsymbol{\Psi}_d(\sigma;t)\dd\sigma.
 \label{eq:comm}
\end{align}
The derivative $\omega_{d,j}'$ in \eqref{eq:cutdef} is the ordinary derivative for $t>s_j$, with value zero at $t=s_j$ by constancy near the origin. Differentiating the lower time restriction gives the atoms in \eqref{eq:Aeq}, since $\omega_{d,j}(s_j)=1$. To see the order and sign in \eqref{eq:comm}, set
\[
 \boldsymbol{Y}_{{\rm h},j}(t)=\e^{\nu(t-s_j)\Delta}\mathcal{K}_d\boldsymbol{G}_j .
\]
At a fixed terminal time $t$, the commutator contribution is
\begin{align*}
 &\nu\sum_{s_j\le t}\omega_{d,j}(t)
       [\Delta,\mathcal{U}_d(t,s_j)]\boldsymbol{Y}_{{\rm h},j}(t)\\
 ={}& {-}\nu\int_{-\infty}^t\mathcal{U}_d(t,\sigma)
       [\Delta,\mathcal{B}_d(\sigma)]
       \biggl(\sum_{s_j\le\sigma}\omega_{d,j}(t)
           \mathcal{U}_d(\sigma,s_j)\boldsymbol{Y}_{{\rm h},j}(t)\biggr)\dd\sigma .
\end{align*}
The change of order uses a finite sum with $s_j\le\sigma\le t$. The expression in parentheses equals $-\boldsymbol{\Psi}_d(\sigma;t)$. Both the heat time in $\boldsymbol{Y}_{{\rm h},j}(t)$ and the weight $\omega_{d,j}(t)$ retain their terminal variable. No time derivative of $\mathcal{B}_d$ is used.

At a fixed intermediate time $\sigma$, suppressing the argument $\sigma$ in $\boldsymbol{u}_d$ and $\kappa_d$, the commutator acts componentwise on a vector field $\boldsymbol{Y}_{\rm h}$ by
\begin{align*}
 [\Delta,\mathcal{B}_d]\boldsymbol{Y}_{\rm h}
 ={}& (\Delta\boldsymbol{u}_d)\cdot\nabla\boldsymbol{Y}_{\rm h}
      + 2\sum_i(\partial_i\boldsymbol{u}_d)\cdot\nabla\partial_i\boldsymbol{Y}_{\rm h}\\
    & + (\Delta\kappa_d)\boldsymbol{Y}_{\rm h}
      + 2\sum_i(\partial_i\kappa_d)\partial_i\boldsymbol{Y}_{\rm h}.
\end{align*}
Using \eqref{eq:maj} before and after one more derivative gives the pointwise estimate
\[
 \bigl|[\Delta,\mathcal{B}_d]\boldsymbol{Y}_{\rm h}\bigr|
 + d\bigl|\nabla[\Delta,\mathcal{B}_d]\boldsymbol{Y}_{\rm h}\bigr|
 \lesssim d^{-2}\mathcal{M}\sum_{i=0}^3 d^i|\nabla^i\boldsymbol{Y}_{\rm h}|.
\]
Apply this to the signed sum $\boldsymbol{Y}_{\rm h}=\boldsymbol{\Psi}_d(\sigma;t)$. By \eqref{eq:Ainf} and \eqref{eq:Aone}, each weighted derivative after division by $\exp[-c'(t-\sigma)/T_d^0]$ satisfies \eqref{eq:pair-hyp}. Thus \eqref{eq:damped} and \eqref{eq:pair} imply
\begin{equation}\label{eq:comestimate}
 \sn{\boldsymbol{E}_d^{\rm com}}{1}{1}
 \sless\frac{\nu}{d^2}
     \int_{-\infty}^t b_{\rm cost}(d)\,\e^{-c'(t-\sigma)/T_d^0}\dd\sigma
 =\frac{b_{\rm cost}(d)}{c'}.
\end{equation}
Here $\nu T_d^0=d^2$. The variation of the weights in the initial segment $s_j\le\sigma$ is uniformly bounded for each fixed $t$. This is where the selection for two times enters the integral. Taking absolute values of the individual impulses in the supremum estimate before multiplying by $\mathcal{M}$ would lose the number of contributing cells.

We turn to the time-cutoff error $\boldsymbol{E}_d^{\rm cut}$. In the alternative construction $\boldsymbol{E}_d^{\rm cut}=0$; otherwise
\[
 \omega_{d,j}'(t)=T_d^{-1}\omega'\bigl((t-s_j)/T_d\bigr),
 \qquad T_d/2\le t-s_j\le T_d
\]
on the support of the derivative. If $T_d=C_{\rm cut}T_d^0\log B$, summing the exponentially small tail of the heat estimates gives
\begin{align*}
 \sn{\boldsymbol{E}_d^{\rm cut}}{1}{1}
 \sless{}& d\sigma_d\,\frac{T_d^0}{T_d}
       \exp\bigl[-c_0 T_d/(2T_d^0)\bigr]\\
 \sless{}& B^{-10}d\sigma_d.
\end{align*}
We take $C_{\rm cut}$ sufficiently large. If $T_d=\beta\sqrt{B}\,D^2$, the minimum in \eqref{eq:timecap} implies
\[
 d^2\ge\frac{\beta D^2}{C_{\rm cut}\log B}.
\]
Use the estimate \eqref{eq:Ainf} with $\omega'$ in place of $\omega$, and bound the integral by the volume times the supremum. We find
\begin{equation}\label{eq:cutestimate}
 \sn{\boldsymbol{E}_d^{\rm cut}}{1}{1}
 \sless\frac{D^3\tau d^{-2}}{\beta\sqrt{B}\,D^2}
 \sless\frac{B^{-2}}{D\beta^2}
 \lesssim_E B^{-2}.
\end{equation}
The last inequality follows from
\[
 D\beta^2=c_E^2\min(D,D\delta_{n+1})
         =c_E^2\min(D,B^{1-\gamma_1}).
\]
The extra cost of passing from the undifferentiated bound to a first derivative is at most $\ell_*^{-1}$.

We now pass from the potential equation to the velocity equation. Summing over the retained cells gives, almost everywhere by \eqref{eq:grid-support},
\[
 \sum_j\ind_{I_j}\boldsymbol{F}_*=\boldsymbol{F}_*.
\]
The distributional derivative of the short part is
\[
 \partial_t\boldsymbol{Z}_d^0=-\mathcal{K}_d(\boldsymbol{F}_*+\boldsymbol{\mu})
 +\sum_j\delta_{s_j}\mathcal{K}_d\biggl(\int_{I_j}\boldsymbol{F}_*(r)\dd r+\boldsymbol{q}_j\biggr).
\]
In view of \eqref{eq:jump} the atoms cancel those in \eqref{eq:Aeq}. Define the remaining potential error by
\begin{equation}\label{eq:poterr}
 \boldsymbol{P}_d^{\rm err}=\boldsymbol{E}_d^{\rm cut}+\boldsymbol{E}_d^{\rm com}
            -\kappa_d\boldsymbol{\Psi}_d
            +(\boldsymbol{u}_d\cdot\nabla-\nu\Delta)\boldsymbol{Z}_d^0.
\end{equation}
Then
\begin{equation}\label{eq:Yeq}
 (\partial_t+\boldsymbol{u}_d\cdot\nabla-\nu\Delta)\boldsymbol{Y}_d
 =-\mathcal{K}_d(\boldsymbol{F}_*+\boldsymbol{\mu})+\boldsymbol{P}_d^{\rm err}.
\end{equation}
By the product rule, \eqref{eq:maj}, \eqref{eq:pair}, and \eqref{eq:Ainf} to \eqref{eq:Aone},
\[
 \sn{\kappa_d\boldsymbol{\Psi}_d}{1}{1}
 \lesssim\bigl\|\mathcal{M}\bigl(|\boldsymbol{\Psi}_d|+d|\nabla\boldsymbol{\Psi}_d|\bigr)\bigr\|_1
 \sless b_{\rm cost}(d).
\]
For the short part use \eqref{eq:fine} and \eqref{eq:Zbounds} to get
\begin{align}
 &\sn{(\boldsymbol{u}_d\cdot\nabla-\nu\Delta)\boldsymbol{Z}_d^0}{1}{1}\nonumber\\
 \lesssim{}& \bigl(\|\boldsymbol{u}_d\|_\infty+d\|\nabla\boldsymbol{u}_d\|_\infty+\nu/d\bigr)
             d^{-1}\sn{\boldsymbol{Z}_d^0}{3}{1}\nonumber\\
 \sless{}& (\sqrt{B}/R_0+\nu/d)\tau
           \lesssim B^{-29/20}d^{-1}.\label{eq:shortbound}
\end{align}
Combining \eqref{eq:comestimate}, the two cutoff bounds and \eqref{eq:shortbound} yields
\begin{equation}\label{eq:poterrsum}
 \|\boldsymbol{P}_d^{\rm err}\|_1+\|\nabla\boldsymbol{P}_d^{\rm err}\|_1
 \sless (1+d^{-1})\bigl(b_{\rm cost}(d)+B^{-2}+B^{-29/20}d^{-1}\bigr)
 \lesssim B^{-1/10}.
\end{equation}
Here $d\sigma_d\le 1$, $d\ge B^{-\gamma_2}$.

The curl of a transported potential produces one additional term in the velocity equation. We give both its pointwise and its divergence form. Put
\[
 \boldsymbol{E}_d=(\boldsymbol{u}_d\cdot\nabla)\boldsymbol{z}_d
                + (\boldsymbol{z}_d\cdot\nabla)\boldsymbol{u}_d
                - \curl\bigl((\boldsymbol{u}_d\cdot\nabla)\boldsymbol{Y}_d\bigr).
\]
With the alternating tensor $\epsilon_{ijk}$ and summation over repeated indices,
\begin{align}
 (\boldsymbol{E}_d)_i
 ={}& \epsilon_{jkl}\partial_k(\boldsymbol{Y}_d)_l\,\partial_j(\boldsymbol{u}_d)_i
      - \epsilon_{ikl}\partial_k(\boldsymbol{u}_d)_j\,\partial_j(\boldsymbol{Y}_d)_l,
 \label{eq:curlexp}\\
 (\mathbf{S}_d)_{im}
 ={}& \epsilon_{jml}(\boldsymbol{Y}_d)_l\,\partial_j(\boldsymbol{u}_d)_i
      - \epsilon_{ikl}\partial_k(\boldsymbol{u}_d)_m\,(\boldsymbol{Y}_d)_l,\qquad
 \boldsymbol{E}_d=\Div\mathbf{S}_d.
 \label{eq:curlstress}
\end{align}
Indeed, moving the derivatives in \eqref{eq:curlexp} onto the products introduces precisely the two terms
\[
 \epsilon_{jkl}(\boldsymbol{Y}_d)_l\partial_k\partial_j(\boldsymbol{u}_d)_i=0,\qquad
 \epsilon_{ikl}\partial_k\partial_j(\boldsymbol{u}_d)_j(\boldsymbol{Y}_d)_l=0.
\]
The first vanishes by antisymmetry, the second by solenoidality. We therefore have, using \eqref{eq:Yall},
\begin{gather}
 \|\mathbf{S}_d\|_1+d\|\boldsymbol{E}_d\|_1
 \lesssim\bigl\|\mathcal{M}\bigl(|\boldsymbol{Y}_d|+d|\nabla\boldsymbol{Y}_d|\bigr)\bigr\|_1
 \sless b_{\rm cost}(d),
 \label{eq:curlest}\\
 \biggl|\int_{\Om}\boldsymbol{u}_d\cdot\boldsymbol{z}_d\biggr|
 =\biggl|\int_{\Om}\curl\boldsymbol{u}_d\cdot\boldsymbol{Y}_d\biggr|
 \lesssim\|\mathcal{M}\boldsymbol{Y}_d\|_1
 \sless b_{\rm cost}(d).\label{eq:curlpair}
\end{gather}
The last line controls an energy pairing without using the total rescaled kinetic energy of $\boldsymbol{v}$, which can be large.

We next estimate the interaction with the complementary wavelengths and the quadratic term. Let
\[
 \mathbf{R}_d^{\rm f}=\boldsymbol{v}_d^{\rm f}\otimes\boldsymbol{z}_d
                      + \boldsymbol{z}_d\otimes\boldsymbol{v}_d^{\rm f}.
\]
Using \eqref{eq:fine} and \eqref{eq:zall}, including their first derivative bounds, gives
\begin{align}
 &\|\mathbf{R}_d^{\rm f}\|_1+d\|\Div\mathbf{R}_d^{\rm f}\|_1\nonumber\\
 \lesssim{}& \bigl(\|\boldsymbol{v}_d^{\rm f}\|_1+d\|\nabla\boldsymbol{v}_d^{\rm f}\|_1\bigr)
             \sn{\boldsymbol{z}_d}{1}{\infty}\nonumber\\
 \sless{}& \sqrt{B}\,(R_0^2+dR_0)\tau d^{-3}
           \lesssim B^{-1/10}d^{-1}.\label{eq:fineprod}
\end{align}
The same undifferentiated bound holds for the scalar product integral,
\[
 \int_{\Om}|\boldsymbol{v}_d^{\rm f}|\,|\boldsymbol{z}_d|
 \le\|\boldsymbol{v}_d^{\rm f}\|_1\|\boldsymbol{z}_d\|_\infty
 \sless B^{-1/10}d^{-1}.
\]
In particular the worst power for the divergence is
\[
 -1/10+2\gamma_2=-2/25.
\]
Interpolating the two bounds of \eqref{eq:zall} gives
\begin{gather}
 \|\boldsymbol{z}_d\|_2^2+d^2\|\nabla\boldsymbol{z}_d\|_2^2
 \sless (\tau d^{-3})(\sqrt{B}\,d^2\sigma_d)
 =B^{-1}d^{-1}\sigma_d,\nonumber\\
 \|\boldsymbol{z}\|_2\sless B^{-1/2}\ell_*^{-1/2},\qquad
 \|\nabla\boldsymbol{z}\|_2\sless B^{-1/2}\ell_*^{-3/2},\nonumber\\
 \|\boldsymbol{z}\otimes\boldsymbol{z}\|_1+\|\Div(\boldsymbol{z}\otimes\boldsymbol{z})\|_1
 \lesssim\|\boldsymbol{z}\|_2^2+2\|\boldsymbol{z}\|_2\|\nabla\boldsymbol{z}\|_2
 \sless B^{-1}\ell_*^{-2}.\label{eq:zz}
\end{gather}
The sum in $d$ has at most $C(1+\log(D/\ell_*))$ terms. No frequency orthogonality among the evolved fields $\boldsymbol{z}_d$ is used.

\begin{proposition}[Time correction]\label{prop:time}
Under the assumptions at the start of this section, including \eqref{eq:grid-support}, one selection and the associated $\boldsymbol{z}$ satisfy
\begin{gather}
 \begin{split}
  &(\partial_t-\nu\Delta)\boldsymbol{z}
   +\PP\Div(\boldsymbol{v}\otimes\boldsymbol{z}+\boldsymbol{z}\otimes\boldsymbol{v}
            +\boldsymbol{z}\otimes\boldsymbol{z})\\
  ={}& {-}\mathcal{S}_{\ell_*}\boldsymbol{F}_*-\PP\mathcal{S}_{\ell_*}\boldsymbol{\mu}
       +\boldsymbol{F}_{\boldsymbol{z}},
 \end{split}
 \label{eq:zeq}\\
 [\boldsymbol{F}_{\boldsymbol{z}}]_0+[\boldsymbol{F}_{\boldsymbol{z}}]_1
 +\biggl|\int_{\Om}\boldsymbol{v}\cdot\boldsymbol{z}\biggr|+\|\boldsymbol{z}\|_2^2
 \sless B^{-7/100},\label{eq:zerr}\\
 \|\boldsymbol{z}\|_\infty+\|\nabla\boldsymbol{z}\|_\infty
 \sless\tau\ell_*^{-4},\qquad
 \|\nabla\boldsymbol{z}\|_1+\|\Delta\boldsymbol{z}\|_1\sless\sqrt{B}.\label{eq:zder}
\end{gather}
These conclusions and \eqref{eq:zall} hold also with the time cutoff omitted.
\end{proposition}

\begin{proof}
For a vector $\boldsymbol{P}$ write $(\mathcal{A}(\boldsymbol{P}))_{ij}=\epsilon_{ijk}P_k$, so that $\Div\mathcal{A}(\boldsymbol{P})=\curl\boldsymbol{P}$. Taking the curl of \eqref{eq:Yeq}, projecting and summing gives \eqref{eq:zeq} with
\begin{align*}
 \boldsymbol{F}_{\boldsymbol{z}}
 ={}& \PP\Div\mathbf{R}_{\boldsymbol{z}},\\
 \mathbf{R}_{\boldsymbol{z}}
 ={}& \boldsymbol{z}\otimes\boldsymbol{z}
      +\sum_d\bigl(\mathcal{A}(\boldsymbol{P}_d^{\rm err})
                   +\mathbf{S}_d+\mathbf{R}_d^{\rm f}\bigr).
\end{align*}
To estimate $[\boldsymbol{F}_{\boldsymbol{z}}]_0$ use the divergence of each displayed tensor. For $[\boldsymbol{F}_{\boldsymbol{z}}]_1$ use the tensor itself. Equations \eqref{eq:poterrsum}, \eqref{eq:curlest}, \eqref{eq:fineprod} and \eqref{eq:zz} bound both by a fixed polynomial in $m$ times $B^{-2/25}$. The energy pairing follows from \eqref{eq:curlpair} and \eqref{eq:fineprod}. This proves \eqref{eq:zerr} with room in the exponent.

Finally, by \eqref{eq:zall},
\[
 \|\nabla\boldsymbol{z}_d\|_1+\|\Delta\boldsymbol{z}_d\|_1
 \sless\sqrt{B}\,(d\sigma_d+\sigma_d),\qquad
 \|\boldsymbol{z}_d\|_\infty+\|\nabla\boldsymbol{z}_d\|_\infty
 \sless\tau(d^{-3}+d^{-4}).
\]
Summation proves \eqref{eq:zder}. In the absence of the time cutoff there is no $\boldsymbol{E}_d^{\rm cut}$, and \eqref{eq:comestimate} already integrates over the entire past.
\end{proof}

In the first construction the term $\mathcal{S}_{\ell_*}\boldsymbol{F}_*$ is $\mathcal{S}_{\ell_*}^2\boldsymbol{F}$. The second low pass comes from taking the curl of the band potentials. All impulses in this section still refer to ideal paths.

\section{Placement of the cores and convergence}\label{sec:closing}

\subsection{The actual paths and their interactions}\label{sub:actual}

Only the amplitudes, directions, radii and ideal paths have been fixed so far. In particular the construction of $\boldsymbol{z}$ has used no choice of the actual positions of the new cores. We show how to keep a new core away from old small cores while following the drift generated by the rest of the flow.

To express earlier pulses in the present units, recall the length and velocity ratios
\[
 \lambda_i=L_i/L_n,\qquad
 \alpha_i=\sqrt{B_i/B}\,\lambda_i^{-1}\qquad(i<n).
\]
In the current variables an earlier pulse with radius $r_i$ has radius $s=\lambda_i r_i$. Write $\boldsymbol{Y}$ for its center and $\boldsymbol{v}_i^w$ for this single pulse in current units. The old amplitude satisfies
\[
 A_i r_i\lesssim r_i^{-1/2}\lesssim\sqrt{B_i},\qquad
 \alpha_i A_i s\lesssim\sqrt{B_i/B}\sqrt{B_i}\le\sqrt{B}.
\]
By \eqref{eq:tail} to \eqref{eq:gradw}, with $\rho=\dist(\boldsymbol{x},\boldsymbol{Y})$,
\begin{gather}
 |\boldsymbol{v}_i^w(\boldsymbol{x})|
 +(s+\rho)|\nabla\boldsymbol{v}_i^w(\boldsymbol{x})|
 \lesssim\frac{\sqrt{B}}{s}(1+\rho/s)^{-3},\label{eq:older}\\
 \|\boldsymbol{v}_i^w\|_1\sless\sqrt{B}\,s^2,\qquad
 \|\nabla\boldsymbol{v}_i^w\|_1\lesssim\sqrt{B}\,s.\label{eq:oldermass}
\end{gather}
The logarithm in the first integral is bounded using $D/s=D_i/r_i$. If $\boldsymbol{X}_i$ is the center in the units of step $i$, then on compatible lifts
\[
 \boldsymbol{Y}(t)=\lambda_i\boldsymbol{X}_i\!\left(\frac{t_n^*}{t_i^*}t\right),
 \qquad
 \boldsymbol{Y}'(t)=\alpha_i\boldsymbol{X}_i'\!\left(\frac{t_n^*}{t_i^*}t\right),
\]
where the velocity identity holds almost everywhere since $\lambda_i t_n^*/t_i^*=\alpha_i$. The time length of an old cell in the present coordinates is
\begin{equation}\label{eq:oldtime}
 \tau_i'=\tau_i t_i^*/t_n^*
       =\tau_i\lambda_i^2\sqrt{B/B_i}\ge\tau.
\end{equation}
Hence every old path has speed at most $C_1 B^{3/2}$ here. In any time interval of length $2\tau$, each previous step supplies only a bounded number of paths, and the part of each path in that interval has length at most $2C_1$. These assertions use the whole windows in \eqref{eq:tau}, regardless of their sets of active times.

To isolate the drift seen by a new core, let $\boldsymbol{V}_0$ consist of all the old corrections and the earlier pulses with $s\ge B^{-9/20}$, and put $\boldsymbol{V}_1=\boldsymbol{v}-\boldsymbol{V}_0$. Membership is fixed for a whole pulse. Each old correction contributes at most one to the supremum of its velocity and gradient in the present variables. The old pulse estimates give
\begin{equation}\label{eq:V01}
\begin{gathered}
 \|\boldsymbol{V}_0\|_\infty
 \sless 1+\sqrt{B}\,B^{9/20}\lesssim B^{19/20},\\
 \|\nabla\boldsymbol{V}_0\|_\infty
 \sless 1+\sqrt{B}\,B^{18/20}\lesssim B^{7/5},\\
 \|\boldsymbol{V}_1\|_1\sless\sqrt{B}\,B^{-18/20}=B^{-2/5},\qquad
 \|\nabla\boldsymbol{V}_1\|_1\sless\sqrt{B}\,B^{-9/20}=B^{1/20}.
\end{gathered}
\end{equation}
For each selected pulse in $\widetilde{I}_j$, write $t_-=s_j-2\tau/3$. For a displacement $\boldsymbol{y}_*$ with $|\boldsymbol{y}_*|\le\ell_*$, solve
\begin{equation}\label{eq:center}
 \boldsymbol{X}'=A\boldsymbol{\xi}+\boldsymbol{V}_0(t,\boldsymbol{X}),\qquad
 \boldsymbol{X}(t_-)=\boldsymbol{X}^0(t_-)+\boldsymbol{y}_*.
\end{equation}
This ordinary differential equation has a unique solution on the full window. For a common lift of the two paths,
\begin{equation}\label{eq:drift}
\begin{aligned}
 |\boldsymbol{X}-\boldsymbol{X}^0-\boldsymbol{y}_*|
 \le{}& (4\tau/3)\|\boldsymbol{V}_0\|_\infty
        \sless B^{-11/20},\\
 |\boldsymbol{X}'|
 \le{}& A+\|\boldsymbol{V}_0\|_\infty\lesssim B^{3/2}.
\end{aligned}
\end{equation}
For a fixed bound on $A B^{-3/2}$ given by \eqref{eq:options}, choose $C_1$ larger by at least one and also large enough for the other conditions in \eqref{eq:keepw}. After this choice, take $N$ large enough so that the old drift contributes at most $B^{3/2}$ to the speed. Thus the same constant $C_1$ works at every step. The lower radius constant $c_1$ follows directly from \eqref{eq:main-pulse} and \eqref{eq:fill}.

\begin{lemma}\label{lem:placement}
The displacements can be chosen so that on every overlap of windows any two new centers are at least $d_*=B^{-1/10}$ apart, and every new center stays at least $d_*$ away from the centers in $\boldsymbol{V}_1$.
\end{lemma}

\begin{proof}
Order all selected pulses and choose the displacements successively. Consider a previously fixed center $\boldsymbol{Y}$ with overlapping window. The curve $\boldsymbol{Y}-\boldsymbol{X}^0$ on the overlap has length bounded by a constant, by \eqref{eq:oldtime}, \eqref{eq:drift} and the speed of the ideal path. It is covered by $C(1+d_*^{-1})$ balls of radius $d_*$, using subdivision by arc length. Consequently the $3d_*$-neighborhood on the torus has volume at most $C(d_*^3+d_*^2)$. This bounds the volume excluded in the displacement ball by this path. There are at most $C(n+1)$ relevant old and previously chosen new paths. The excluded fraction is bounded by
\[
 C(n+1)d_*^2\ell_*^{-3}\lesssim m B^{-1/5+3\gamma_2}=o(1).
\]
Select $\boldsymbol{y}_*$ outside these sets. The perturbation $\boldsymbol{X}-\boldsymbol{X}^0-\boldsymbol{y}_*$ in \eqref{eq:drift} has size $o(d_*)$ uniformly in that ball. This proves the two separations. The same displacement is used for the entire window, including intervals of zero amplitude.
\end{proof}

With these choices, let $\boldsymbol{w}$ be the sum of the present pulses. In the following norm bounds a factor $1+\log(D/r)$ is allowed in $\sless$. For one pulse the radius and amplitude estimates imply
\[
 Ar^3\lesssim\tau,\qquad
 Ar^2\lesssim\tau B,\qquad
 Ar\lesssim\tau B^2,\qquad
 A/r\lesssim B^{5/2}.
\]
Therefore, writing $s_{\boldsymbol{X}}=\dist(\boldsymbol{x},\boldsymbol{X}(t))$,
\begin{equation}\label{eq:w-norms}
\begin{gathered}
 \|\boldsymbol{w}_*\|_1+\|s_{\boldsymbol{X}}\nabla\boldsymbol{w}_*\|_1\sless\tau,\\
 \|\nabla\boldsymbol{w}_*\|_1\lesssim B^{-1/2},\qquad
 \|\Delta\boldsymbol{w}_*\|_1\lesssim\sqrt{B},\\
 \|\boldsymbol{w}_*\|_\infty\lesssim B^{3/2},\qquad
 \|\nabla\boldsymbol{w}_*\|_\infty\lesssim B^{5/2}.
\end{gathered}
\end{equation}
Except for the centered moment, these bounds also hold for $\boldsymbol{w}$ because the number of simultaneous pulses is bounded by a fixed constant.

We next estimate the interaction terms with the broad drift $\boldsymbol{V}_0$. The center equation has already included $\boldsymbol{V}_0(t,\boldsymbol{X})\cdot\nabla\boldsymbol{w}_*$ in \eqref{eq:pulse}. The remaining two products with $\boldsymbol{V}_0$ are the divergence of
\[
 \mathbf{R}_*^0
 =\boldsymbol{w}_*\otimes\big(\boldsymbol{V}_0-\boldsymbol{V}_0(t,\boldsymbol{X})\big)
  +\boldsymbol{V}_0\otimes\boldsymbol{w}_*.
\]
Use the solenoidality of all three vector fields and the mean value inequality to obtain
\begin{equation}\label{eq:prod0}
\begin{aligned}
 \|\mathbf{R}_*^0\|_1
 \le{}& 3\|\boldsymbol{V}_0\|_\infty\|\boldsymbol{w}_*\|_1
        \sless B^{19/20}\tau=B^{-11/20},\\
 \|\Div\mathbf{R}_*^0\|_1
 \le{}& \|\nabla\boldsymbol{V}_0\|_\infty
        \big(\|s_{\boldsymbol{X}}\nabla\boldsymbol{w}_*\|_1+\|\boldsymbol{w}_*\|_1\big)
        \sless B^{7/5}\tau=B^{-1/10}.
\end{aligned}
\end{equation}
The constant vector $\boldsymbol{V}_0(t,\boldsymbol{X})$ is differentiated only in space in this computation.

We turn to the interaction terms involving separated cores. On $s_{\boldsymbol{X}}\le d_*/2$, Lemma~\ref{lem:placement} and \eqref{eq:older} yield
\begin{equation}\label{eq:V1near}
 |\boldsymbol{V}_1|\sless\sqrt{B}\,B^{-18/20}d_*^{-3}=B^{-1/10},\qquad
 |\nabla\boldsymbol{V}_1|\sless\sqrt{B}\,B^{-18/20}d_*^{-4}=1.
\end{equation}
On $s_{\boldsymbol{X}}\ge d_*/2$, the tail of the new pulse gives
\begin{equation}\label{eq:wfar}
 |\boldsymbol{w}_*|\lesssim\tau d_*^{-3},\qquad
 |\nabla\boldsymbol{w}_*|\lesssim\tau d_*^{-4}.
\end{equation}
To record each derivative explicitly, the following table gives the exponents of $B$ in the integral bounds, allowing the losses in $\sless$.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Integrand & $s_{\boldsymbol{X}}\le d_*/2$ & $s_{\boldsymbol{X}}\ge d_*/2$\\
\midrule
$|\boldsymbol{V}_1|\,|\boldsymbol{w}_*|$ & $-1/10-3/2$ & $-2/5-3/2+3/10$\\
$|\boldsymbol{V}_1|\,|\nabla\boldsymbol{w}_*|$ & $-1/10-1/2$ & $-2/5-3/2+4/10$\\
$|\nabla\boldsymbol{V}_1|\,|\boldsymbol{w}_*|$ & $-3/2$ & $1/20-3/2+3/10$\\
\bottomrule
\end{tabular}
\end{center}
The first column pairs \eqref{eq:V1near} with \eqref{eq:w-norms} and the second pairs \eqref{eq:wfar} with \eqref{eq:V01}. The split is made after differentiating the products, so there is no cutoff derivative. In particular, for either order of the factors,
\begin{equation}\label{eq:prod1}
 \|\boldsymbol{V}_1\otimes\boldsymbol{w}_*\|_1
 +\|\Div(\boldsymbol{V}_1\otimes\boldsymbol{w}_*)\|_1
 \sless B^{-3/5}.
\end{equation}

For two different new pulses $\boldsymbol{w}_*,\boldsymbol{w}_\#$, the triangle inequality and the separation $d_*$ put each point in the far region of at least one pulse. Use \eqref{eq:wfar} for that one and the integral estimates for the other. The sum of the integrals of the product and its first derivatives is bounded by
\[
 C m^C\big(\tau^2 d_*^{-3}+\tau^2 d_*^{-4}
           +\tau d_*^{-3} B^{-1/2}\big)
 \sless B^{-1/2}.
\]
Products of $\boldsymbol{w}_*$ with the correction, including their divergences, have the same bound by \eqref{eq:keepz} and \eqref{eq:w-norms}. The correction satisfies \eqref{eq:keepz} by \eqref{eq:zder} since $\tau\ell_*^{-4}\le B^{-3/2+4\gamma_2}$.

For the energy we also need the unmodified product with $\boldsymbol{V}_0$. The same mass estimate gives
\[
 \int_{\Om}|\boldsymbol{V}_0|\,|\boldsymbol{w}_*|
 \le\|\boldsymbol{V}_0\|_\infty\|\boldsymbol{w}_*\|_1
 \sless B^{-11/20}.
\]
By the preceding bounds, \eqref{eq:energyw} and \eqref{eq:nominal},
\begin{equation}\label{eq:energycross}
 \left|\int_{\Om}(\boldsymbol{v}+\boldsymbol{z})\cdot\boldsymbol{w}\right|
 +\big|\|\boldsymbol{w}\|_2^2-M_0^2\big|
 \sless B^{-1/2}.
\end{equation}
The error in the nominal energy of a single pulse is bounded by
\[
 C A^2r^3\big(\eps+(r/D)^3\mathcal{L}_r\big)
 \sless B^{-4}.
\]
For the second term, \eqref{eq:delta} and \eqref{eq:options} give
\[
 (r/D)^3\mathcal{L}_r
 \lesssim_E B^{-6+\gamma_2}\big(1+\log(D/r)\big)
 \sless B^{-6+\gamma_2}.
\]
This error is independent of the motion of the actual centers.

\subsection{The new residual and the zero set of the energy}\label{sub:assembly}

We now assemble the equation for $\boldsymbol{v}^+$. The time correction is fixed before applying Lemma~\ref{lem:placement}. Enumerate the pulses by $k$ in a fixed order. Here and in Section~\ref{sec:local}, each pulse term involving a path is extended by zero outside its own window. The amplitude vanishes at both endpoints, so differentiating the extended pulse creates no time atom. Define
\[
 \mathcal{S}(\boldsymbol{u},\boldsymbol{v})
 =\boldsymbol{u}\otimes\boldsymbol{v}+\boldsymbol{v}\otimes\boldsymbol{u},\qquad
 \boldsymbol{\psi}_k'(t,\boldsymbol{x})
 =A_k'(t)\boldsymbol{\psi}_{r_k,\boldsymbol{\xi}_k}^D(\boldsymbol{x}-\boldsymbol{X}_k(t)).
\]
Here the prime in $\boldsymbol{\psi}_k'$ denotes only differentiation of the scalar amplitude. With $\mathbf{R}_k^0$ as in \eqref{eq:prod0}, set
\begin{equation}\label{eq:mixdef}
\begin{aligned}
 \mathbf{R}^{\rm mix}
 ={}& \sum_k\big(\mathbf{R}_k^0
        +\mathcal{S}(\boldsymbol{V}_1,\boldsymbol{w}_k)
        +\mathcal{S}(\boldsymbol{z},\boldsymbol{w}_k)\big)\\
 &+ \sum_{k<l}\mathcal{S}(\boldsymbol{w}_k,\boldsymbol{w}_l).
\end{aligned}
\end{equation}
By \eqref{eq:pulse}, \eqref{eq:zeq} and the decomposition $\boldsymbol{v}=\boldsymbol{V}_0+\boldsymbol{V}_1$, there is an exact identity
\begin{equation}\label{eq:assemble}
\begin{aligned}
 \boldsymbol{F}^+
 ={}& \boldsymbol{F}-\mathcal{S}_{\ell_*}\boldsymbol{F}_*
      +\boldsymbol{F}_{\boldsymbol{z}}+\PP\Div\mathbf{R}^{\rm mix}\\
 &+ \sum_k\PP\big(\boldsymbol{\psi}_k'
      -\mathcal{S}_{\ell_*}\boldsymbol{\mu}_k^{\rm pulse}\big)
      -\nu\Delta\boldsymbol{w}\\
 &+ \PP\Div\sum_k A_k^2\mathbf{Q}_{r_k,\boldsymbol{\xi}_k}(\cdot-\boldsymbol{X}_k).
\end{aligned}
\end{equation}
In this formula $\boldsymbol{\mu}_k^{\rm pulse}$ is the single-pulse source in \eqref{eq:impulsetensor}, satisfying
\[
 \sum_k\boldsymbol{\mu}_k^{\rm pulse}=\boldsymbol{\mu}=\sum_j\boldsymbol{\mu}_j.
\]
To check the part containing $\boldsymbol{V}_0$, expand
\begin{align*}
 &\Div\mathcal{S}(\boldsymbol{V}_0,\boldsymbol{w}_k)
  -\boldsymbol{V}_0(t,\boldsymbol{X}_k)\cdot\nabla\boldsymbol{w}_k\\
 ={}& \big(\boldsymbol{V}_0-\boldsymbol{V}_0(t,\boldsymbol{X}_k)\big)\cdot\nabla\boldsymbol{w}_k
      +(\boldsymbol{w}_k\cdot\nabla)\boldsymbol{V}_0\\
 ={}& \Div\mathbf{R}_k^0.
\end{align*}
Thus \eqref{eq:assemble} accounts for both orders of every cross term.

We next bound the remaining part of the old source and the single-pulse errors. In this construction $\boldsymbol{F}-\mathcal{S}_{\ell_*}\boldsymbol{F}_*=(\mathrm{id}-\mathcal{S}_{\ell_*}^2)\boldsymbol{F}$. More generally the following splitting and \eqref{eq:fdata}, \eqref{eq:high} suffice:
\begin{equation}\label{eq:remainingF}
\begin{gathered}
 \boldsymbol{F}-\mathcal{S}_{\ell_*}\boldsymbol{F}_*
 =(\boldsymbol{F}-\boldsymbol{F}_*)+(\mathrm{id}-\mathcal{S}_{\ell_*})\boldsymbol{F}_*,\\
 [\boldsymbol{F}-\mathcal{S}_{\ell_*}\boldsymbol{F}_*]_0\sless 1,\qquad
 [\boldsymbol{F}-\mathcal{S}_{\ell_*}\boldsymbol{F}_*]_1\sless\ell_*.
\end{gathered}
\end{equation}
For the viscosity use \eqref{eq:w-norms}, and for the profile defect use \eqref{eq:errorw} and \eqref{eq:options}. For a single pulse this gives
\begin{equation}\label{eq:viscprofile}
\begin{gathered}
 \nu\|\Delta\boldsymbol{w}_*\|_1\lesssim 1,\qquad
 \nu\|\nabla\boldsymbol{w}_*\|_1\lesssim B^{-1},\\
 A^2\|\mathbf{Q}_{r,\boldsymbol{\xi}}\|_1\sless B^{-4},\qquad
 A^2\|\Div\mathbf{Q}_{r,\boldsymbol{\xi}}\|_1\sless B^{-4}r^{-1}\lesssim B^{-3}.
\end{gathered}
\end{equation}

It remains to pay for switching the pulse and displacing its path. Suppress the index $k$ and write $\boldsymbol{\psi}_*'=A'\boldsymbol{\psi}_{r,\boldsymbol{\xi}}^D(\cdot-\boldsymbol{X})$. The exact splitting is
\begin{equation}\label{eq:mod}
 \boldsymbol{\psi}_*'-\mathcal{S}_{\ell_*}\boldsymbol{\mu}_*
 =(\mathrm{id}-\mathcal{S}_{\ell_*})\boldsymbol{\psi}_*'
  +\mathcal{S}_{\ell_*}(\boldsymbol{\psi}_*'-\boldsymbol{\mu}_*).
\end{equation}
The profile $\boldsymbol{\psi}_{\boldsymbol{\xi}}$ and its mollification are nonnegative scalar multiples of $\boldsymbol{\xi}$. Taking the absolute value of the amplitude derivative in both measures gives, by \eqref{eq:options},
\[
 \|\boldsymbol{\psi}_*'\|_1=\|\boldsymbol{\mu}_*\|_{\TV}=\kappa_V r^3|A'|\sless 1.
\]
The individual measure $\boldsymbol{\psi}_*'\dd\boldsymbol{x}$ may have nonzero mean. Apply the projection in \eqref{eq:assemble} to \eqref{eq:mod} before using the filter estimates. Since $\PP$ and $\mathcal{S}_{\ell_*}$ commute, the expression to estimate is
\[
 \PP(\boldsymbol{\psi}_*'-\mathcal{S}_{\ell_*}\boldsymbol{\mu}_*)
 =(\mathrm{id}-\mathcal{S}_{\ell_*})\PP\boldsymbol{\psi}_*'
   +\mathcal{S}_{\ell_*}\PP(\boldsymbol{\psi}_*'-\boldsymbol{\mu}_*).
\]
For the first term use \eqref{eq:high} on $\PP\boldsymbol{\psi}_*'$ together with \eqref{eq:dualraw}. The second has a polynomial force bound by \eqref{eq:low}. To obtain its stress bound, use equality of the vector masses. For every smooth test field $\boldsymbol{\phi}$,
\begin{align*}
 &\ip{\boldsymbol{\psi}_*'-\boldsymbol{\mu}_*}{\boldsymbol{\phi}}\\
 ={}& A'r^3\int_{\R^3}(\boldsymbol{\psi}_{\boldsymbol{\xi}})_\eps(\boldsymbol{y})\cdot
      \big(\boldsymbol{\phi}(\boldsymbol{X}+r\boldsymbol{y})
           -\boldsymbol{\phi}(\boldsymbol{X}^0)\big)\dd\boldsymbol{y},
\end{align*}
and therefore
\[
 \big|\ip{\boldsymbol{\psi}_*'-\boldsymbol{\mu}_*}{\boldsymbol{\phi}}\big|
 \le C|A'|r^3\big(r+\dist(\boldsymbol{X},\boldsymbol{X}^0)\big)
     \|\nabla\boldsymbol{\phi}\|_\infty.
\]
Since the unit input is supported in a ball of radius $1+\eps$, \eqref{eq:drift} implies
\[
 r+\dist(\boldsymbol{X},\boldsymbol{X}^0)\lesssim\ell_*.
\]
Using \eqref{eq:low} and commutation with $\PP$ now proves
\begin{equation}\label{eq:mod-bound}
 [\PP(\boldsymbol{\psi}_*'-\mathcal{S}_{\ell_*}\boldsymbol{\mu}_*)]_0\sless 1,\qquad
 [\PP(\boldsymbol{\psi}_*'-\mathcal{S}_{\ell_*}\boldsymbol{\mu}_*)]_1\sless\ell_*.
\end{equation}
In particular all uses of the actual positions occur after the impulse selection.

For clarity, the powers for the different terms in \eqref{eq:assemble} are collected below. Each entry is an upper bound allowing the convention $\sless$.
\begin{center}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Term & Force & Stress\\
\midrule
Old source after the two filters & $1$ & $\ell_*$\\
Time correction, including its self-interaction & $B^{-7/100}$ & $B^{-7/100}$\\
Motion in $\boldsymbol{V}_0$ after translation & $B^{-1/10}$ & $B^{-11/20}$\\
Remaining cross terms with pulses & $B^{-1/2}$ & $B^{-1/2}$\\
Modulation and displacement & $1$ & $\ell_*$\\
Viscous term of the pulses & $1$ & $B^{-1}$\\
Mollification and periodization & $B^{-3}$ & $B^{-4}$\\
\bottomrule
\end{tabular}
\end{center}
There are only a bounded number of active pulses. Together with \eqref{eq:zerr} this proves the first two bounds of \eqref{eq:newres}. The last follows from
\[
 \|\Delta\boldsymbol{v}^+\|_1
 \le\|\Delta\boldsymbol{v}\|_1+\|\Delta\boldsymbol{w}\|_1+\|\Delta\boldsymbol{z}\|_1
 \sless\sqrt{B}.
\]
The bounds \eqref{eq:newinc} and \eqref{eq:newgrad} follow from \eqref{eq:w-norms}, \eqref{eq:zder}, \eqref{eq:zz}, \eqref{eq:energycross} and $M_0^2\le 10$. All increments have the asserted regularity by \eqref{eq:jump} and the full-window construction. We have also verified \eqref{eq:keepz} and \eqref{eq:keepw} in the current units.

We now verify the energy gap and exact vanishing on the small-energy set. Using both signed energy pairings in \eqref{eq:zerr} and \eqref{eq:energycross}, we get
\begin{equation}\label{eq:energy-final}
\begin{aligned}
 &\big|\|\boldsymbol{v}^+\|_2^2-\|\boldsymbol{v}\|_2^2-M_0^2\big|\\
 \le{}& 2\left|\int\boldsymbol{v}\cdot\boldsymbol{z}\right|+\|\boldsymbol{z}\|_2^2
        +2\left|\int(\boldsymbol{v}+\boldsymbol{z})\cdot\boldsymbol{w}\right|
        +\big|\|\boldsymbol{w}\|_2^2-M_0^2\big|\\
 \sless{}& B^{-7/100}\le\eta/10.
\end{aligned}
\end{equation}
The last bound on the actual error holds on increasing $N$, since $\gamma_1<7/100$. For $e\ge 8\eta$, \eqref{eq:oldgap} gives $e_0-M_0^2=2\eta$. For $2\eta<e<8\eta$ the old field is zero and
\[
 2\eta\le e-\chi_0(e/\eta)^2(e-2\eta)\le 8\eta.
\]
This proves the gap assertion away from $e\le 2\eta$.

We now use the smoothness of the energy on the entire line. For a nonzero, smooth, nonnegative compactly supported function, the quadratic Taylor upper bound evaluated in the direction opposite to its derivative gives
\[
 |E'(s)|^2\le 2\|E''\|_\infty E(s).
\]
Hence $\sqrt{E}$ is Lipschitz on every component of its positive set with a common bound. Extending to the zeros gives the same conclusion on the line. For $E=0$ the assertions hold with the zero field.

Fix $c_E$ in \eqref{eq:timecap} sufficiently small. In physical variables we have
\[
 \frac{\tau t^*}{\sqrt{\delta_{n+1}}}
 =\delta^{3/2}B^{-4+\gamma_1/2}\longrightarrow 0
\]
uniformly as $N$ increases. Thus
\begin{equation}\label{eq:clearance}
 E(s)\le 2\delta_{n+1},\quad
 |s-s'|\le\beta+4\tau t^*
 \quad\Longrightarrow\quad E(s')<6\delta_{n+1}.
\end{equation}
Indeed the change of $\sqrt{E}$ is made less than $(\sqrt{6}-\sqrt{2})\sqrt{\delta_{n+1}}$.

Take $s$ as on the left of \eqref{eq:clearance}. The old field vanishes there. A primary pulse in a window containing $s$ would require that its cell meet $E>2\delta_n$, and a nonzero compensating amplitude at $s$ requires $E(s)>6\delta_{n+1}$. Both are excluded. For the correction let $s_j^*=t^*s_j$. The long and short terms have the respective necessary time conditions
\begin{align*}
 0\le s-s_j^*\le\beta
 &\quad\Longrightarrow\quad
   \sup_{r\in t^*\widetilde{I}_j}|r-s|\le\beta+2\tau t^*/3,\\
 |s-s_j^*|\le 2\tau t^*/3
 &\quad\Longrightarrow\quad
   \sup_{r\in t^*\widetilde{I}_j}|r-s|\le 4\tau t^*/3.
\end{align*}
The first condition follows from $t^*T_d\le\beta$ in \eqref{eq:pot}, and the second from the support in \eqref{eq:short}. In either case the full window, including its cell, lies in the margin of \eqref{eq:clearance}. Since $6\eta<2$, the old field and all amplitudes vanish throughout this window. The old residual vanishes almost everywhere there, and the impulse is zero. Hence $\boldsymbol{z}=\boldsymbol{0}$ as well. This proves \eqref{eq:newgap} and finishes the proof of Proposition~\ref{prop:step}.

\subsection{Passage to the limit and the critical exponent}\label{sub:limit}

\begin{proof}[Proof of Theorem~\ref{thm:main}, apart from \eqref{eq:rough}]
Restore physical variables by defining
\[
 \boldsymbol{v}_{n+1}(s,\boldsymbol{y})
 =U_n\boldsymbol{v}^+(s/t_n^*,\boldsymbol{y}/L_n).
\]
Multiplying the energy gap by $\delta_n$ gives \eqref{eq:zero} and \eqref{eq:gap} at the next step. The two residual norms of $\mathcal{D}_1(\boldsymbol{v}_{n+1})$ have conversion factors $B_n,\delta_n$, respectively. The Laplacian factor is $U_nL_n=\sqrt{B_n}$. Therefore
\begin{gather}
 \frac{[\mathcal{D}_1(\boldsymbol{v}_{n+1})]_0}{B_{n+1}}
 +\frac{[\mathcal{D}_1(\boldsymbol{v}_{n+1})]_1}{\delta_{n+1}}
 \sless\frac{B_n}{B_{n+1}}+B_n^{-\gamma_2+\gamma_1},\label{eq:stepclose}\\
 \|\Delta\boldsymbol{v}_{n+1}\|_{L^1(\T^3)}
 =\sqrt{B_n}\,\|\Delta\boldsymbol{v}^+\|_{L^1(\Omega_{D_n})}
 \sless B_n.\label{eq:lapclose}
\end{gather}
By \eqref{eq:basic} and \eqref{eq:ratio}, for any fixed $C$ and sufficiently large $N$,
\begin{gather*}
 C m^C\big(\e^{-3m^2}+\e^{-(\gamma_2-\gamma_1)m^3}\big)\le\e^{-(m+1)},\\
 C m^C B_n\le B_{n+1}.
\end{gather*}
This proves \eqref{eq:budget} for all $n$ with one choice of $N$. The constants used in the step depend on the old fields only through the explicit induction data. In particular the previous polynomial losses do not multiply at each iteration.

For $2\le q\le 3$, $1\le p\le 3/2$, interpolate in the normalized coordinates. For the gradient use the two parts of the increment separately:
\begin{align*}
 \|\boldsymbol{w}+\boldsymbol{z}\|_q
 \le{}& \|\boldsymbol{w}+\boldsymbol{z}\|_2^{2/q}
        \|\boldsymbol{w}+\boldsymbol{z}\|_\infty^{1-2/q}
 \lesssim B^{3/2-3/q},\\
 \|\nabla\boldsymbol{w}\|_p
 \le{}& \|\nabla\boldsymbol{w}\|_1^{1/p}\|\nabla\boldsymbol{w}\|_\infty^{1-1/p}
 \sless B^{5/2-3/p},\\
 \|\nabla\boldsymbol{z}\|_p
 \le{}& \|\nabla\boldsymbol{z}\|_1^{1/p}\|\nabla\boldsymbol{z}\|_\infty^{1-1/p}
 \sless B^{1/(2p)}.
\end{align*}
Both gradient powers are at most $1/2$. On multiplying by $U_nL_n^{3/q}$ and $U_nL_n^{3/p-1}$, respectively, we get
\begin{gather}
 \|\boldsymbol{v}_{n+1}-\boldsymbol{v}_n\|_{C_tL^q(\T^3)}
 \lesssim B_n^{2-3/q}L_n^{3/q-1},\label{eq:qgain}\\
 \|\nabla(\boldsymbol{v}_{n+1}-\boldsymbol{v}_n)\|_{C_tL^p(\T^3)}
 \sless B_n L_n^{3/p-2}.\label{eq:pgain}
\end{gather}
At $q=2$ the first line gives $C\sqrt{\delta_n}$. For $q<3$ and $p<3/2$ the powers of $L_n$ are positive. For each fixed $\gamma>0$, \eqref{eq:logD} gives
\[
 \log(m^C B_n L_n^\gamma)
 =-\frac{\gamma_1\gamma}{4}n^4+O_{N,E,\gamma,C}(n^3).
\]
This proves summability for each of the indicated exponents. The parameters, selection and sequence are the same for all of them. The lower exponents $1\le q<2$ follow on the unit-volume torus.

Let $\boldsymbol{u}$ be the limit. Uniform strong $L^2$ convergence implies
\begin{align*}
 &\|\boldsymbol{v}_n\otimes\boldsymbol{v}_n-\boldsymbol{u}\otimes\boldsymbol{u}\|_{C_tL^1_x}\\
 \le{}& \big(\|\boldsymbol{v}_n\|_{C_t L^2_x}+\|\boldsymbol{u}\|_{C_tL^2_x}\big)
        \|\boldsymbol{v}_n-\boldsymbol{u}\|_{C_tL^2_x}
 \longrightarrow 0.
\end{align*}
For each test field in \eqref{eq:weak} we may subtract its spatial mean, since the velocities have zero mean. Integration by parts and \eqref{eq:budget} yield
\begin{align*}
 &\left|\int_{\R\times\T^3}
  \big[\boldsymbol{v}_n\cdot(\partial_t+\Delta)\boldsymbol{\phi}
       +(\boldsymbol{v}_n\otimes\boldsymbol{v}_n):\nabla\boldsymbol{\phi}\big]
  \dd\boldsymbol{x}\dd t\right|\\
 ={}& \left|\int_{\R}\ip{\mathcal{D}_1(\boldsymbol{v}_n)}{\boldsymbol{\phi}}\dd t\right|
 \le\delta_n\rho_m\int_{\R}\|\nabla\boldsymbol{\phi}(t)\|_\infty\dd t
 \longrightarrow 0.
\end{align*}
This proves \eqref{eq:weak} directly with the dual norm. Recover the pressure by
\begin{equation}\label{eq:pressure}
 \pi=(-\Delta)^{-1}\Div\Div(\boldsymbol{u}\otimes\boldsymbol{u}).
\end{equation}
By \eqref{eq:gap} the limiting energy equals $E$ at every time. The two closed temporal supports coincide by continuity into $L^2$.
\end{proof}

We next show that positive energy excludes weak cubic integrability for these flows. Fix $t$ with $E(t)>0$, in physical units. All normalized quantities below are evaluated at $t/t_n^*$. For all sufficiently large $n$ we have
\[
 e\ge 2,\qquad M_1^2\ge 1-2\eta-1/16.
\]
At most a fixed number of compensating pulses are active. One therefore has radius $r=B^{-1}$ and amplitude $A\ge c_* B^{3/2}$ for a fixed $c_*>0$. In the ball of radius $r/4$ about its center, \eqref{eq:hill}, mollification and \eqref{eq:greencomp} give a lower bound of the same order for its speed. Every other new pulse contributes at most $C\tau d_*^{-3}$ there. The new correction satisfies \eqref{eq:keepz}. For the older fields, \eqref{eq:oldsize} gives
\begin{align*}
 B_n^{-3/2}\|\boldsymbol{v}\|_\infty
 \lesssim{}& \sum_{i<n}\sqrt{B_i/B_n}\,
     \frac{L_n}{L_i}\frac{1+B_i^{3/2}}{B_n^{3/2}}\\
 \lesssim{}& n B_{n-1}^{-\gamma_1}\longrightarrow 0.
\end{align*}
Use $L_n/L_{n-1}=B_{n-1}^{-\gamma_1}B_{n-1}/B_n$. It follows that, in physical variables, there is a ball $B^{(n)}$ on which
\begin{equation}\label{eq:peak}
 |B^{(n)}|\gtrsim (L_n/B_n)^3,\qquad
 |\boldsymbol{v}_{n+1}(t)|\ge c_3 B_n^2/L_n.
\end{equation}
Constants in this calculation are independent of $n$. Subsequent increments satisfy
\begin{gather*}
 \|\boldsymbol{u}(t)-\boldsymbol{v}_{n+1}(t)\|_2^2
 \lesssim\left(\sum_{i\ge n+1}\sqrt{\delta_i}\right)^2
 \lesssim\delta_{n+1}=o(\delta_n),\\
 (B_n^2/L_n)^2(L_n/B_n)^3=\delta_n.
\end{gather*}
To pass the lower bound to the limit define
\[
 \Lambda_n=\frac{c_3 B_n^2}{3L_n},\qquad
 B_{\rm bad}^{(n)}=\{\boldsymbol{x}\in B^{(n)}: |\boldsymbol{u}(t,\boldsymbol{x})|\le\Lambda_n\}.
\]
On this set the magnitude of the sum of subsequent increments is at least $2\Lambda_n$. Chebyshev's inequality gives
\[
 \frac{|B_{\rm bad}^{(n)}|}{|B^{(n)}|}
 \le\frac{\|\boldsymbol{u}(t)-\boldsymbol{v}_{n+1}(t)\|_2^2}{4\Lambda_n^2|B^{(n)}|}
 \lesssim\frac{\delta_{n+1}}{\delta_n}=B_n^{-\gamma_1}\longrightarrow 0.
\]
At least half of the ball remains above the threshold for large $n$. It follows that
\begin{equation}\label{eq:lower-tail}
 \Lambda_n^3\,|\{\boldsymbol{x}:|\boldsymbol{u}(t,\boldsymbol{x})|>\Lambda_n\}|
 \gtrsim B_n^3\longrightarrow\infty.
\end{equation}
This proves \eqref{eq:rough} and completes Theorem~\ref{thm:main}. The same calculation applies to the rotated families of Section~\ref{sec:local}. They have a uniformly bounded number of compensating pulses with the same radius, total nominal energy $M_1^2$ and the same separation of centers.

\begin{proof}[Proof of Proposition~\ref{prop:endpoint}]
The spatial mean is conserved, hence zero. Let $\mathcal{G}=(-\Delta)^{-1}$ on fields of mean zero and $\boldsymbol{u}_K$ be the orthogonal Fourier projection to $|\boldsymbol{k}|\le K$. The weak cubic quasi-norm controls the $L^{12/5}$ norm on this torus. The equation for each Fourier coefficient has an integrable right-hand side. Testing the truncated equation by $\mathcal{G}\boldsymbol{u}_K$ and integrating in time gives
\begin{align*}
 &\tfrac12\|\boldsymbol{u}_K(t)\|_{\dot H^{-1}}^2
  +\int_s^t\|\boldsymbol{u}_K(r)\|_2^2\dd r\\
 ={}& \tfrac12\|\boldsymbol{u}_K(s)\|_{\dot H^{-1}}^2
      +\int_s^t\int_{\T^3}(\boldsymbol{u}\otimes\boldsymbol{u}):
       \nabla\mathcal{G}\boldsymbol{u}_K\dd\boldsymbol{x}\dd r.
\end{align*}
Only the $L^2$ convergence of the Fourier projections is needed. It is uniform on the compact image of $[0,T]$ in $L^2$. By Sobolev embedding and Fourier inversion,
\[
 \|\nabla\mathcal{G}(\boldsymbol{u}_K-\boldsymbol{u})\|_6
 \lesssim\|\boldsymbol{u}_K-\boldsymbol{u}\|_2,\qquad
 \|\boldsymbol{u}\otimes\boldsymbol{u}\|_{6/5}
 \le\|\boldsymbol{u}\|_{12/5}^2.
\]
We may pass to the limit to get
\begin{equation}\label{eq:negative}
\begin{aligned}
 &\tfrac12\|\boldsymbol{u}(t)\|_{\dot H^{-1}}^2
  +\int_s^t\|\boldsymbol{u}(r)\|_2^2\dd r\\
 ={}& \tfrac12\|\boldsymbol{u}(s)\|_{\dot H^{-1}}^2
      +\int_s^t\int_{\T^3}(\boldsymbol{u}\otimes\boldsymbol{u}):
       \nabla\mathcal{G}\boldsymbol{u}\dd\boldsymbol{x}\dd r.
\end{aligned}
\end{equation}

For completeness we prove the endpoint multiplication estimate
\begin{equation}\label{eq:weakprod}
 \|fw\|_2\lesssim \|f\|_{3,\infty}\|w\|_{H^1}.
\end{equation}
For a measurable set $A$, integration of the distribution function gives
\[
 \int_A |f|^2
 \le\int_0^\infty 2s\min\big(|A|,s^{-3}\|f\|_{3,\infty}^3\big)\dd s
 =3\|f\|_{3,\infty}^2 |A|^{1/3}.
\]
Let $A_k=\{|w|>2^k\}$ and $w_k=\min(2^{k-1},(|w|-2^{k-1})_+)$. Then
\begin{align*}
 \int |f|^2|w|^2
 \le{}& 4\sum_{k\in\Z}4^k\int_{A_k}|f|^2\\
 \lesssim{}& \|f\|_{3,\infty}^2\sum_{k\in\Z}4^k|A_k|^{1/3}\\
 \lesssim{}& \|f\|_{3,\infty}^2\sum_{k\in\Z}\|w_k\|_6^2
 \lesssim \|f\|_{3,\infty}^2\|w\|_{H^1}^2.
\end{align*}
Here $w_k$ equals $2^{k-1}$ on $A_k$. The Sobolev inequality can be summed because the derivative ranges are disjoint and the heights form a geometric sequence. More explicitly, almost everywhere,
\[
 \sum_k|\nabla w_k|^2\le|\nabla w|^2,\qquad
 \sum_k |w_k|^2\le\frac43|w|^2.
\]
This proves \eqref{eq:weakprod}. Apply it with $f=|\boldsymbol{u}|$ and $w=|\nabla\mathcal{G}\boldsymbol{u}|$. The chain rule, Parseval's identity and \eqref{eq:weakprod} yield
\begin{gather*}
 \|w\|_{H^1}^2
 \le\|\nabla\mathcal{G}\boldsymbol{u}\|_2^2+\|\nabla^2\mathcal{G}\boldsymbol{u}\|_2^2
 \le\big(1+(2\pi)^{-2}\big)\|\boldsymbol{u}\|_2^2,\\
 \left|\int_{\T^3}(\boldsymbol{u}\otimes\boldsymbol{u}):\nabla\mathcal{G}\boldsymbol{u}\dd\boldsymbol{x}\right|
 \le\|\boldsymbol{u}\|_2\big\||\boldsymbol{u}|w\big\|_2
 \lesssim\|\boldsymbol{u}\|_{3,\infty}\|\boldsymbol{u}\|_2^2.
\end{gather*}
Consequently the time integral on the right of \eqref{eq:negative} is bounded in absolute value by
\[
 C\sup_{r\in[s,t]}\|\boldsymbol{u}(r)\|_{3,\infty}\int_s^t\|\boldsymbol{u}(r)\|_2^2\dd r.
\]
Starting from any $s$ with $\boldsymbol{u}(s)=\boldsymbol{0}$, strong continuity gives a right neighborhood on which the coefficient is less than $1/2$. Absorb this term in \eqref{eq:negative}. Continuity and the maximal interval on which $\boldsymbol{u}$ vanishes give $\boldsymbol{u}=\boldsymbol{0}$ on $[0,T]$.
\end{proof}

We derive the Sobolev and time regularity assertions \eqref{eq:other1} and \eqref{eq:other2} using only \eqref{eq:NS}, \eqref{eq:spaces-u} and \eqref{eq:spaces-grad}, for a velocity compactly supported in time. Fix $2\le q<3$ and choose $1<p<3/2$ close enough to $3/2$ that
\[
 \ell_q=1-3(1/p-1/q)>0.
\]
Let $\mathcal{P}^{(j)}$, $j\ge 0$, be a smooth partition of the nonzero spatial frequencies of the original torus with $|\boldsymbol{k}|\asymp 2^j$. Both $\nabla\boldsymbol{u}$ and $\boldsymbol{u}\otimes\boldsymbol{u}$ lie in $C_tL^p_x$, the latter because $2p<3$. The two identities
\begin{align*}
 \mathcal{P}^{(j)}\boldsymbol{u}
 ={}& {-}\mathcal{P}^{(j)}\Div(-\Delta)^{-1}\nabla\boldsymbol{u},\\
 \partial_t\mathcal{P}^{(j)}\boldsymbol{u}
 ={}& \PP\mathcal{P}^{(j)}\Div(\nabla\boldsymbol{u}-\boldsymbol{u}\otimes\boldsymbol{u})
\end{align*}
give, by the rescaled convolution kernels,
\begin{align*}
 \|\mathcal{P}^{(j)}\boldsymbol{u}\|_{C_tL^q}
 \lesssim_{p,q}{}& 2^{-j}2^{3j(1/p-1/q)}\|\nabla\boldsymbol{u}\|_{C_tL^p},\\
 \|\partial_t\mathcal{P}^{(j)}\boldsymbol{u}\|_{C_tL^q}
 \lesssim_{p,q}{}& 2^j 2^{3j(1/p-1/q)}
                  \|\nabla\boldsymbol{u}-\boldsymbol{u}\otimes\boldsymbol{u}\|_{C_tL^p}.
\end{align*}
In the first identity $(-\Delta)^{-1}$ acts entry by entry on the tensor. At $q=2$ we may take $\ell_2>s$ for any $s<1/2$. Summation of the first estimate with weight $2^{js}$ proves \eqref{eq:other1}. For $0<r\le 1$ we have
\begin{align*}
 \|\boldsymbol{u}(t+r)-\boldsymbol{u}(t)\|_q
 \lesssim_{\boldsymbol{u},p,q}{}&
       r\sum_{2^j\le r^{-1/2}}2^{j(2-\ell_q)}
          +\sum_{2^j>r^{-1/2}}2^{-j\ell_q}\\
 \lesssim_{\boldsymbol{u},p,q}{}& r^{\ell_q/2}.
\end{align*}
Taking $\ell_q>2\alpha$ proves \eqref{eq:other2}.

\begin{proposition}\label{prop:tail}
The velocity in Theorem~\ref{thm:main} can be chosen so that for every sufficiently large $\Lambda$,
\begin{equation}\label{eq:tailupper}
 \sup_t\Lambda^3|\{\boldsymbol{x}:|\boldsymbol{u}(t,\boldsymbol{x})|>\Lambda\}|
 \le\exp\!\big(C\sqrt{\log\Lambda\,\log\log\Lambda}\big).
\end{equation}
For each fixed $t$ with $E(t)>0$, there is a sequence $\Lambda_j\longrightarrow\infty$ for which, with $0<c<C$,
\[
 \Lambda_j^3|\{\boldsymbol{x}:|\boldsymbol{u}(t,\boldsymbol{x})|>\Lambda_j\}|
 \ge\exp\!\big(c\sqrt{\log\Lambda_j\,\log\log\Lambda_j}\big).
\]
\end{proposition}

\begin{proof}
We make two changes in \eqref{eq:basic} and keep \eqref{eq:delta} and all the other scales unchanged:
\[
 B_n=m^{K m},\qquad \rho_m=m^{-20},\qquad m=N+n.
\]
Here $K$ is a fixed positive integer to be chosen. We check the dependence of the bounds on $K$ before choosing it. Require $N\ge K$. Then
\begin{align*}
 \log B_n={}& K m\log m\le m^3,\\
 \log D_n={}& K m\log m-\log\delta_0
              +\gamma_1 K\sum_{i<n}(N+i)\log(N+i)\lesssim_E m^4.
\end{align*}
In particular the number of bands and the logarithm of the number of time cells have the same polynomial bounds as before. The total probability of primary choices and the size of the logarithm in Lemma~\ref{lem:choose} satisfy
\begin{gather*}
 \sum_d\sum_{\boldsymbol{\xi}}
 \int\frac{m_{d,\boldsymbol{\xi}}(\boldsymbol{y})}{\kappa_V\gamma c_2\ell}\dd\boldsymbol{y}
 \le C\big(1+\log(D/\ell_*)\big)\rho_m\lesssim_E m^{-16},\\
 \log P\lesssim_E m^4.
\end{gather*}
No negative power of $\rho_m$ occurs in a step. For earlier steps we used monotonicity, the bound $L_n/L_{n-1}\le B_{n-1}^{-\gamma_1}$ and the fixed induction estimates.

We spell out a sufficient polynomial factor for the transition to the next step. For the old field and amplitudes, \eqref{eq:oldsize}, \eqref{eq:gaprate} and the proof of \eqref{eq:Hbound} give
\[
 \|\boldsymbol{v}\|_\infty\le CmB^{3/2},\qquad
 |e_0'|+|M_1'|\le Cm\tau^{-1},\qquad
 |A'|r^3\le Cm.
\]
We may thus take $A_0=Cm$ in Lemma~\ref{lem:choose}. The $L^1$ bounds in \eqref{eq:Zbounds} and \eqref{eq:Aone} were obtained by summing absolute values and require no discrepancy factor. Consequently
\begin{gather*}
 \sn{\boldsymbol{Y}_d}31
 \le Cm(\tau d+\sqrt{B}\,d^3\sigma_d)
 \lesssim m\sqrt{B}\,d^3\sigma_d,\\
 \|\Delta\boldsymbol{z}_d\|_1\le Cm\sqrt{B}\,\sigma_d,\qquad
 \|\Delta\boldsymbol{v}^+\|_1\le Cm^5\sqrt{B}.
\end{gather*}
The last bound includes the $O_E(m^4)$ bands and the pulses in \eqref{eq:w-norms}. In the supremum estimate the factor $A_0(\log P)^{11}$ is at most $C_E m^{45}$. Every use of this factor in the residual comes with a power $B^\lambda$ for $\lambda<-\gamma_2$, by \eqref{eq:zerr} and the cross term bounds. All fixed polynomial losses on such terms can be absorbed into the difference of exponents, uniformly for $K\ge 1$ since $B\ge m^m$.

For the other terms of \eqref{eq:assemble}, \eqref{eq:high}, \eqref{eq:mod} and \eqref{eq:viscprofile} give the following bounds without suppressing any power of $m$:
\[
 \begin{array}{@{}lcc@{}}
 \toprule
 & [\,\cdot\,]_0 & [\,\cdot\,]_1\\
 \midrule
 (\mathrm{id}-\mathcal{S}_{\ell_*}^2)\boldsymbol{F} & C\rho_m & C\ell_*\rho_m \\
 \sum_k\PP(\boldsymbol{\psi}_k'-\mathcal{S}_{\ell_*}\boldsymbol{\mu}_k^{\rm pulse}) & Cm & Cm\ell_*\\
 -\nu\Delta\boldsymbol{w} & C & CB^{-1}\\
 \bottomrule
 \end{array}
\]
In the second row the displacement is at most $2\ell_*$ for large $N$. Thus $[\boldsymbol{F}^+]_0\le Cm$ and $[\boldsymbol{F}^+]_1\le Cm\ell_*$. A common factor $C m^5$ suffices in \eqref{eq:stepclose} and \eqref{eq:lapclose}. Take $K=28$. Since $B_{n+1}/B_n\ge m^K$, for sufficiently large $N$
\[
 C m^5(m^{-K}+B_n^{\gamma_1-\gamma_2})\le (m+1)^{-20},\qquad
 C m^5 B_n\le B_{n+1}.
\]
Every fixed negative power of $B_n$ still dominates the polynomial losses. For fixed $N,K$, as $n$ tends to infinity,
\begin{equation}\label{eq:slower}
 \log D_n\sim (\gamma_1 K/2)n^2\log n,\qquad
 \log B_n\sim K n\log n.
\end{equation}
The summations in \eqref{eq:qgain} and \eqref{eq:pgain} therefore give all the conclusions of Theorem~\ref{thm:main}.

Set $\Lambda_i^0=B_i^2/L_i$. By \eqref{eq:newinc} there is a uniform constant $C_0$ such that
\[
 \|\boldsymbol{v}_{i+1}-\boldsymbol{v}_i\|_{C_tL^\infty}\le C_0\Lambda_i^0,\qquad
 \|\boldsymbol{v}_{i+1}-\boldsymbol{v}_i\|_{C_tL^2}\le C_0\sqrt{\delta_i}.
\]
Choose $n$ minimal such that
\[
 C_0\sum_{i\le n}\Lambda_i^0>\Lambda/2.
\]
The quantities $\Lambda_i^0$ grow at least geometrically and the $\delta_i$ decrease at least geometrically. Consequently, for large $\Lambda$,
\[
 \Lambda_{n-1}^0\lesssim\Lambda\lesssim\Lambda_n^0,\qquad
 \|\boldsymbol{v}_n\|_\infty\le\Lambda/2,\qquad
 \|\boldsymbol{u}-\boldsymbol{v}_n\|_2^2\lesssim\delta_n.
\]
Chebyshev's inequality gives
\[
 \Lambda^3|\{|\boldsymbol{u}(t)|>\Lambda\}|
 \le 4\Lambda\|\boldsymbol{u}(t)-\boldsymbol{v}_n(t)\|_2^2
 \lesssim\Lambda_n^0\delta_n=B_n^3.
\]
By \eqref{eq:slower}, $\log\Lambda\asymp n^2\log n$ and hence $\log B_n\asymp\sqrt{\log\Lambda\,\log\log\Lambda}$. This proves \eqref{eq:tailupper}. For the lower bound take $\Lambda_n=(c_3/3)\Lambda_n^0$ in \eqref{eq:lower-tail} and use \eqref{eq:slower} again. This comparison describes the distribution function of the chosen solution. We make no claim of optimality among solutions.
\end{proof}

\section{Lipschitz energy and localization of vorticity}\label{sec:local}

The proof of \eqref{eq:clearance} used a bound for the derivative of $\sqrt{E}$. At a simple endpoint zero on a closed interval this bound can fail. We now let the heat flow in Section~\ref{sec:correction} continue without a terminal cutoff. We localize the resulting correction in space and switch it off according to the current energy. The radius of localization is chosen so that the time derivative of the localization has the same cost as its diffusion commutator.

\subsection{A compact input and a cutoff on solenoidal tests}\label{sub:cutoff}

Translate $\boldsymbol{x}_0$ to the origin. Let $\Gamma$ be the group of signed permutation matrices of determinant one in dimension three. Its order is $m_0 = 24$. We call a vector field equivariant if
\[
  \boldsymbol{v}(\mathbf{O}\boldsymbol{x}) = \mathbf{O}\boldsymbol{v}(\boldsymbol{x})
  \qquad (\mathbf{O} \in \Gamma).
\]
The corresponding action on matrices is $\mathbf{H} \mapsto \mathbf{O}\mathbf{H}\mathbf{O}^{\mathsf{T}}$. We use the same terminology for distributions. All rotations in $\Gamma$ preserve the lattice and commute, under these actions, with radial multipliers, the Leray projection, and curl. The group has no nonzero fixed vector.

We retain \eqref{eq:basic} to \eqref{eq:units}, in particular $\rho_m = \exp(-m)$. In addition to the induction hypotheses we require a smooth spatial input $\boldsymbol{v}_n^{\mathrm{c}}$, locally Lipschitz in time into each $C^k$, with the following properties. Both the input and the velocity are equivariant. Put
\begin{gather}
  \beta_n = \frac{3}{4} - \frac{1}{4(n+1)},\qquad
  \zeta = \frac{\beta_{n+1} - \beta_n}{20}
        = \frac{1}{80(n+1)(n+2)},\label{eq:frac}\\[4pt]
  \begin{gathered}
    \boldsymbol{v}_n = \PP\boldsymbol{v}_n^{\mathrm{c}},\qquad
    \supp\boldsymbol{v}_n^{\mathrm{c}}(s)
    \subset \overline{B\big(\boldsymbol{0}, \beta_n c\sqrt{E(s)}\big)},\\
    \boldsymbol{v}_n^{\mathrm{c}}(s) = \boldsymbol{0}
    \qquad (E(s) \le 2\delta_n).
  \end{gathered}\label{eq:ing}
\end{gather}
We use no size bound on $\boldsymbol{v}_n^{\mathrm{c}}$. The initial input is zero. Require also that the old pulses in each increment come in complete $\Gamma$-orbits and that each old correction is equivariant. The first-order bounds in \eqref{eq:keepz} apply to the correction after localization.

In the coordinates of \eqref{eq:rescale}, write
\[
  \boldsymbol{v}^{\mathrm{c}}(t,\boldsymbol{x})
  = U^{-1}\boldsymbol{v}_n^{\mathrm{c}}(t^* t, L\boldsymbol{x}),\qquad
  R(t) = cD\sqrt{E(t^* t)},\qquad
  B_R = B(\boldsymbol{0}, R).
\]
The support of $\boldsymbol{v}^{\mathrm{c}}$ lies within radius $\beta_n R$. We use Euclidean coordinates on $B_R$, and the torus distance to $\boldsymbol{0}$ elsewhere. We have
\begin{gather}
  R \le D/40,\qquad
  \operatorname{Lip}(R^2) \le c^2 D^2 t^* \operatorname{Lip}(E)
  = c^2\nu\operatorname{Lip}(E),\label{eq:SLip}\\
  R^2 \ge 2c^2 D B^{1-\gamma_1} \ge (2c^2/\delta_0) B^{2-\gamma_1}
  \qquad (e \ge 2\eta).\nonumber
\end{gather}
In the indicated range we can thus assume
\begin{equation}\label{eq:Smin}
  B^{19/20} \le R,\qquad |R'|/R \lesssim_{E,c} \nu/R^2.
\end{equation}
All derivative assertions in time hold almost everywhere. On any interval of length at most $4\tau$ meeting $e \ge 6\eta$, the whole interval has $e > 2\eta$ and the relative change of $R$ is less than $\zeta/10$. Indeed, the change of $e$ is at most $4\tau\operatorname{Lip}(E)\delta B^{-5/2}$, and the change of $R^2$ divided by its lower bound is $O_{E,c}(\nu\tau B^{-19/10})$. All fixed powers of $\zeta^{-1}$ are allowed in $\sless$. In particular, $\zeta R$ tends to infinity uniformly on the range in \eqref{eq:Smin} as $N$ increases.

The reason for carrying $\boldsymbol{v}^{\mathrm{c}}$ is the pair of identities
\begin{gather}
  \Delta\boldsymbol{v} = \Delta\boldsymbol{v}^{\mathrm{c}} - \nabla\Div\boldsymbol{v}^{\mathrm{c}},\qquad
  \curl\boldsymbol{v} = \curl\boldsymbol{v}^{\mathrm{c}},\nonumber\\
  \boldsymbol{F} = \PP\big(\partial_t\boldsymbol{v}^{\mathrm{c}} - \nu\Delta\boldsymbol{v}^{\mathrm{c}} + (\curl\boldsymbol{v})\times\boldsymbol{v}\big).
  \label{eq:rawF}
\end{gather}
The second follows from $(\boldsymbol{v}\cdot\nabla)\boldsymbol{v} = (\curl\boldsymbol{v})\times\boldsymbol{v} + \nabla(|\boldsymbol{v}|^2/2)$. Each input on the right is supported within radius $\beta_n R$. For $\partial_t\boldsymbol{v}^{\mathrm{c}}$ this follows by taking a point strictly outside the closed ball; the input vanishes on a space-time neighborhood of that point by continuity of the radius. The input of $\boldsymbol{F}$ vanishes almost everywhere on $e \le 2$ by \eqref{eq:ing}.

We next construct a solenoidal cutoff operator on test fields. Fix $0 < R \le D/40$ and
\[
  1/3 \le \alpha < \alpha' \le 9/10,\qquad \alpha' - \alpha \ge \zeta.
\]
Let $\chi_R$ be a radial cutoff equal to one on $B_{\alpha R}$ and zero outside $B_{\alpha' R}$, defined by dilation of a fixed smooth transition between $\alpha$ and $\alpha'$. Its $k$-th derivatives have bounds $C_k(\zeta R)^{-k}$. We construct every radial cutoff between two specified radii in this section by the same fixed transition, with these derivative bounds. Choose a smooth radial probability density $\varrho$ supported in $B_{1/8}$, and put $\varrho_R(\boldsymbol{x}') = R^{-3}\varrho(\boldsymbol{x}'/R)$. On $B_R$ define
\begin{align}
  \mathcal{T}_R\boldsymbol{\phi}(\boldsymbol{x})
  ={}& \int \varrho_R(\boldsymbol{x}') \int_0^1
       t\,\boldsymbol{\phi}\big(\boldsymbol{x}' + t(\boldsymbol{x} - \boldsymbol{x}')\big)
       \times (\boldsymbol{x} - \boldsymbol{x}')\dd t\dd\boldsymbol{x}',\nonumber\\
  \mathcal{L}_R\boldsymbol{\phi}
  ={}& \chi_R\boldsymbol{\phi} + \nabla\chi_R \times \mathcal{T}_R\boldsymbol{\phi}.
  \label{eq:Lcut}
\end{align}
Extend $\mathcal{L}_R\boldsymbol{\phi}$ by zero. These formulas define the operators for general input fields. For solenoidal $\boldsymbol{\phi}$, set $\boldsymbol{y} = \boldsymbol{x} - \boldsymbol{x}'$. Direct differentiation gives
\begin{align*}
  &\curl_{\boldsymbol{x}}\big(t\,\boldsymbol{\phi}(\boldsymbol{x}' + t\boldsymbol{y})\times\boldsymbol{y}\big)\\
  ={}& 2t\,\boldsymbol{\phi}(\boldsymbol{x}' + t\boldsymbol{y})
       + t^2(\boldsymbol{y}\cdot\nabla)\boldsymbol{\phi}(\boldsymbol{x}' + t\boldsymbol{y})\\
  ={}& \partial_t\big(t^2\boldsymbol{\phi}(\boldsymbol{x}' + t\boldsymbol{y})\big).
\end{align*}
Thus $\curl\mathcal{T}_R\boldsymbol{\phi} = \boldsymbol{\phi}$ and $\mathcal{L}_R\boldsymbol{\phi} = \curl(\chi_R\mathcal{T}_R\boldsymbol{\phi})$. In particular, $\mathcal{L}_R\boldsymbol{\phi}$ is solenoidal, has mean zero, and agrees with $\boldsymbol{\phi}$ on the inner ball.

The transpose of $\mathcal{L}_R$ and its projected version are
\begin{equation}\label{eq:Hcut}
  \mathcal{H}_R\boldsymbol{f}
  = \mathcal{L}_R^*\boldsymbol{f}
  = \chi_R\boldsymbol{f} + \mathcal{T}_R^*(\boldsymbol{f}\times\nabla\chi_R),\qquad
  \mathcal{C}_R = \PP\mathcal{H}_R\PP.
\end{equation}
The two fractions $\alpha, \alpha'$ will be specified separately at each use. For any vector input $\boldsymbol{f}$, testing against $\boldsymbol{\phi} = \PP\boldsymbol{\phi}$ gives
\[
  \ip{\mathcal{C}_R\PP\boldsymbol{f}}{\boldsymbol{\phi}}
  = \ip{\PP\boldsymbol{f}}{\mathcal{L}_R\boldsymbol{\phi}}
  = \ip{\boldsymbol{f}}{\mathcal{L}_R\boldsymbol{\phi}}
  = \ip{\PP\mathcal{H}_R\boldsymbol{f}}{\boldsymbol{\phi}}.
\]
It follows that
\begin{equation}\label{eq:identityC}
  \mathcal{C}_R\PP\boldsymbol{f} = \PP\mathcal{H}_R\boldsymbol{f},\qquad
  \supp\boldsymbol{f} \Subset B_{\alpha R}
  \;\Longrightarrow\;
  \mathcal{C}_R\PP\boldsymbol{f} = \PP\boldsymbol{f}.
\end{equation}
This includes measure inputs. The support of $\mathcal{H}_R\boldsymbol{f}$ lies in $\overline{B}_{\alpha' R}$ by the segment formula in \eqref{eq:Lcut}. The same support condition holds for $\curl(\mathcal{C}_R\boldsymbol{f})$.

For an equivariant $\boldsymbol{G} = \PP\boldsymbol{G}$ we have
\begin{equation}\label{eq:Cdual}
  [\mathcal{C}_R\boldsymbol{G}]_0 \sless [\boldsymbol{G}]_0,\qquad
  [\mathcal{C}_R\boldsymbol{G}]_1 \sless [\boldsymbol{G}]_1.
\end{equation}
In fact all cutoff operators are equivariant. In testing an equivariant distribution one can first replace the test by
\[
  \boldsymbol{\phi}_\Gamma(\boldsymbol{x})
  = m_0^{-1}\sum_{\mathbf{O}\in\Gamma} \mathbf{O}^{\mathsf{T}}\boldsymbol{\phi}(\mathbf{O}\boldsymbol{x}).
\]
Both test norms in \eqref{eq:norms} are nonincreasing and $\boldsymbol{\phi}_\Gamma(\boldsymbol{0}) = \boldsymbol{0}$. By differentiation in \eqref{eq:Lcut},
\begin{align*}
  \|\mathcal{L}_R\boldsymbol{\phi}\|_\infty
  \sless{}& \|\boldsymbol{\phi}\|_{L^\infty(B_R)},\\
  \|\nabla\mathcal{L}_R\boldsymbol{\phi}\|_\infty
  \sless{}& \|\nabla\boldsymbol{\phi}\|_{L^\infty(B_R)}
            + R^{-1}\|\boldsymbol{\phi}\|_{L^\infty(B_R)},\\
  \|\boldsymbol{\phi}_\Gamma\|_{L^\infty(B_R)}
  \le{}& R\|\nabla\boldsymbol{\phi}_\Gamma\|_\infty.
\end{align*}
These inequalities prove \eqref{eq:Cdual}. Whenever we use vanishing at the origin, the test is averaged against the full equivariant distribution before expanding it into components.

We now record the endpoint estimates for $\mathcal{T}_R^*$ together with a companion divergence solver based on segment kernels. For a smooth scalar function $f$ supported in $B_R$ set
\begin{equation}\label{eq:Bseg}
  \mathcal{B}_R f
  = \int f(\boldsymbol{y})\varrho_R(\boldsymbol{x}')(\boldsymbol{x}' - \boldsymbol{y})
    \int_0^1 \delta_{\boldsymbol{x}' + t(\boldsymbol{y} - \boldsymbol{x}')}\dd t\dd\boldsymbol{x}'\dd\boldsymbol{y}.
\end{equation}
Its support is contained in the convex hull of the two supports. Testing the divergence and integrating along the segment gives
\begin{equation}\label{eq:Bdiv}
  \Div\mathcal{B}_R f = f - \varrho_R\int f.
\end{equation}
Each component of $\mathcal{T}_R^*$ has the same form up to a sign, coordinate choices, and the extra factor $t$.

\begin{lemma}\label{lem:segment}
For $\mathcal{V} = \mathcal{B}_R$ or $\mathcal{T}_R^*$, $p = 1,\infty$, each integer $k \ge 0$, and $0 < s \le R$,
\begin{gather}
  \|\nabla^k\mathcal{V} f\|_p
  \lesssim_k R\sum_{i=0}^k R^{i-k}\|\nabla^i f\|_p,\label{eq:seg1}\\
  \|\mathcal{V}\partial_j f\|_1 + \|\partial_j\mathcal{V} f\|_1
  \lesssim \big(1 + \log(R/s)\big)\|f\|_1 + s\|\nabla f\|_1.\label{eq:seg2}
\end{gather}
The input is smooth and supported in $B_R$. These estimates hold also with $\varrho_R$ replaced by any fixed scaled derivative $R^{|\mu|}\partial^\mu\varrho_R$.
\end{lemma}

\begin{proof}
Eliminate $\boldsymbol{x}'$ in \eqref{eq:Bseg} at fixed $t$. With $w(t) = 1$ or $t$, up to component choices the kernel is
\[
  \boldsymbol{K}(\boldsymbol{x},\boldsymbol{y})
  = (\boldsymbol{x} - \boldsymbol{y})\int_0^1 (1 - t)^{-4}
    \varrho_R\!\left(\frac{\boldsymbol{x} - t\boldsymbol{y}}{1 - t}\right) w(t)\dd t.
\]
For $\boldsymbol{y} \in B_R$ only $1 - t \ge |\boldsymbol{x} - \boldsymbol{y}|/(2R)$ contributes. Each derivative on the density costs $C/(R(1 - t))$. For $0 < |\boldsymbol{x} - \boldsymbol{y}| \le 2R$ we get
\begin{align}
  |\boldsymbol{K}(\boldsymbol{x},\boldsymbol{y})|
  \lesssim{}& |\boldsymbol{x} - \boldsymbol{y}| R^{-3}
              \int_{|\boldsymbol{x} - \boldsymbol{y}|/(2R)}^1 r^{-4}\dd r
  \lesssim |\boldsymbol{x} - \boldsymbol{y}|^{-2},\nonumber\\
  |\nabla_{\boldsymbol{x},\boldsymbol{y}}^k\boldsymbol{K}(\boldsymbol{x},\boldsymbol{y})|
  \lesssim_k{}& |\boldsymbol{x} - \boldsymbol{y}|^{-2-k}.
  \label{eq:segkernel}
\end{align}
For $\boldsymbol{y}\in B_R$ the kernel vanishes when $|\boldsymbol{x}-\boldsymbol{y}|>2R$. Its absolute integral in either variable on $B_R$ is at most $CR$. The derivative bounds in \eqref{eq:segkernel} hold off the diagonal. Across the diagonal we take distributional derivatives using the segment formula. In particular, for $w(t)=1$ the kernel in \eqref{eq:Bseg} satisfies
\[
  \Div_{\boldsymbol{x}}\boldsymbol{K}(\boldsymbol{x},\boldsymbol{y})
  = \delta_{\boldsymbol{y}}-\varrho_R(\boldsymbol{x}).
\]
Joint translation differentiates only the density. In operator notation, with $\mathcal{V}^{(j)}$ denoting the replacement of the density by $R\partial_j\varrho_R$, this reads
\[
  \partial_j\mathcal{V} f = \mathcal{V}\partial_j f + R^{-1}\mathcal{V}^{(j)} f.
\]
One can verify the identity on the segment integral before differentiating any singular kernel. Iteration and the two integral bounds give \eqref{eq:seg1}.

For $\mathcal{V}\partial_j f$ insert a smooth cutoff equal to one on $|\boldsymbol{x} - \boldsymbol{y}| \le s/2$ and zero on $|\boldsymbol{x} - \boldsymbol{y}| \ge s$. The near integral is bounded in $L^1$ by $Cs\|\nabla f\|_1$. In the remaining integral move the derivative onto the kernel and the cutoff. Their combined absolute integral in $\boldsymbol{x}$ is at most
\[
  C\int_{s/2}^{2R} r^{-3} r^2\dd r
  + Cs^{-1}\int_{s/2}^s r^{-2} r^2\dd r
  \lesssim 1 + \log(R/s).
\]
The translation identity gives the other term in \eqref{eq:seg2}. The same proof applies to the indicated scaled derivatives.
\end{proof}

We next record how $\mathcal{H}_R$ and $\mathcal{C}_R$ behave under spatial and scale differentiation. For $p = 1,\infty$ and $0 \le k \le 2$, \eqref{eq:Hcut} and \eqref{eq:seg1} give
\begin{align}
  \|\nabla^k\mathcal{H}_R\boldsymbol{f}\|_p
  \sless{}& \sum_{i=0}^k R^{i-k}\|\nabla^i\boldsymbol{f}\|_{L^p(B_R)},\label{eq:Hnorm}\\
  \|(\partial_R\mathcal{H}_R)\boldsymbol{f}\|_1
  \sless{}& R^{-1}\|\boldsymbol{f}\|_{L^1(B_R)}.\label{eq:HSder}
\end{align}
For the second line take the derivative of the operator at fixed $\boldsymbol{f}, \alpha, \alpha'$. In the segment formula the scale occurs only in $\varrho_R$ and $\chi_R$. In particular,
\[
  R\partial_R\varrho_R(\boldsymbol{x}')
  = -3\varrho_R(\boldsymbol{x}') - \boldsymbol{x}'\cdot\nabla\varrho_R(\boldsymbol{x}'),
  \qquad
  R\partial_R\chi_R(\boldsymbol{x})
  = -\boldsymbol{x}\cdot\nabla\chi_R(\boldsymbol{x}).
\]
The differentiated density satisfies the same scaled kernel bounds as in Lemma~\ref{lem:segment}, and derivatives of the transition cost only fixed powers of $\zeta^{-1}$.

Set $\mathcal{H}_R^{[j]} = [\partial_j, \mathcal{H}_R]$ and $\mathcal{H}_R^{[jj]} = [\partial_j, \mathcal{H}_R^{[j]}]$. The same translation identity and product differentiation show
\[
  \|\mathcal{H}_R^{[j]}\boldsymbol{f}\|_1 \sless R^{-1}\|\boldsymbol{f}\|_{L^1(B_R)},\qquad
  \|\mathcal{H}_R^{[jj]}\boldsymbol{f}\|_1 \sless R^{-2}\|\boldsymbol{f}\|_{L^1(B_R)}.
\]
Indeed, each commutation differentiates either a cutoff or a center density, and both outputs are supported in $\overline{B}_{\alpha' R}$. Use the two forms
\begin{align*}
  [\Delta, \mathcal{H}_R]\boldsymbol{z}
  ={}& \sum_j \big(2\mathcal{H}_R^{[j]}\partial_j\boldsymbol{z} + \mathcal{H}_R^{[jj]}\boldsymbol{z}\big)\\
  ={}& \sum_j \big(2\partial_j(\mathcal{H}_R^{[j]}\boldsymbol{z}) - \mathcal{H}_R^{[jj]}\boldsymbol{z}\big).
\end{align*}
For $\boldsymbol{z} = \PP\boldsymbol{z}$ equivariant, $\Delta$ commutes with $\PP$ and we obtain
\begin{align}
  \big[[\Delta, \mathcal{C}_R]\boldsymbol{z}\big]_0
  \sless{}& R^{-2}\|\boldsymbol{z}\|_{L^1(B_R)}
            + R^{-1}\|\nabla\boldsymbol{z}\|_{L^1(B_R)},\nonumber\\
  \big[[\Delta, \mathcal{C}_R]\boldsymbol{z}\big]_1
  \sless{}& R^{-1}\|\boldsymbol{z}\|_{L^1(B_R)}.
  \label{eq:DeltaC}
\end{align}
For the second line, average the test against the full commutator, move the exterior derivative onto the test, and use its local supremum bound $R\|\nabla\boldsymbol{\phi}\|_\infty$ on the double commutator.

\subsection{Compact symmetric tensors and rotated trajectories}\label{sub:localoptions}

In a cell $I_j$ meeting $e > 2$, use $R = R(s_j)$ and construct $\mathcal{C}_R$ with fractions
\[
  \alpha = \beta_n + 2\zeta,\qquad \alpha' = \beta_n + 4\zeta.
\]
By \eqref{eq:SLip} to \eqref{eq:Smin}, the inputs in \eqref{eq:rawF} stay within radius $(\beta_n + \zeta)R$ throughout the cell. Thus \eqref{eq:identityC} gives
\begin{equation}\label{eq:Cbar}
  \mathcal{C}_R\bar{\boldsymbol{F}} = \bar{\boldsymbol{F}}.
\end{equation}
On a cell missing $e > 2$ take $\bar{\boldsymbol{F}} = \boldsymbol{0}$ and all primary choices empty. The following construction of primary choices is needed only in the first case.

\begin{lemma}\label{lem:compact}
There exists a smooth equivariant symmetric tensor $\mathbf{H}$, supported in $\overline{B}_{(\beta_n + 4\zeta)R}$, satisfying
\begin{equation}\label{eq:compact}
  \PP\Div\mathbf{H} = -\mathcal{C}_R\mathcal{S}_{\ell_*}\bar{\boldsymbol{F}},\qquad
  \|\mathbf{H}\|_1 + \|\nabla\mathbf{H}\|_1 \sless \rho_m.
\end{equation}
\end{lemma}

\begin{proof}
Use the tensors $\mathbf{H}_d$ of \eqref{eq:Hd}. Their multipliers respect equivariance. Fix $d$, put $s = \min(d, R)$ and $A_d^* = \rho_m\min(d, 1)$. Equation \eqref{eq:Hd-bound} gives
\begin{equation}\label{eq:compactHd}
  \|\nabla^k\mathbf{H}_d\|_1 \lesssim_k A_d^* s^{-k},\qquad k \ge 0.
\end{equation}
Expand
\begin{align}
  \mathcal{H}_R\Div\mathbf{H}_d
  ={}& \Div(\chi_R\mathbf{H}_d) + \boldsymbol{r}_d,\nonumber\\
  \boldsymbol{r}_d
  ={}& {-}\mathbf{H}_d\nabla\chi_R
       + \mathcal{T}_R^*\big((\Div\mathbf{H}_d)\times\nabla\chi_R\big).
  \label{eq:Jcompact}
\end{align}
We claim that
\begin{equation}\label{eq:Jnorm}
  \|\nabla^k\boldsymbol{r}_d\|_1 \sless A_d^* R^{-1} s^{-k},\qquad 0 \le k \le 2.
\end{equation}
The product outside $\mathcal{T}_R^*$ satisfies the asserted bound directly. In each component of its input use
\[
  (\partial_i H_{d,ji})\partial_l\chi_R
  = \partial_i(H_{d,ji}\partial_l\chi_R) - H_{d,ji}\partial_i\partial_l\chi_R.
\]
For $f = H_{d,ji}\partial_l\chi_R$ and $f' = H_{d,ji}\partial_i\partial_l\chi_R$, \eqref{eq:compactHd} gives
\[
  \|\nabla^k f\|_1 + R\|\nabla^k f'\|_1
  \sless A_d^* R^{-1} s^{-k}
  \qquad (0 \le k \le 3).
\]
For $f'$ apply \eqref{eq:seg1}. For $\partial_i f$, move the $k$ derivatives past the operator by the translation identity, leaving $\partial_i$ on the input. Equation \eqref{eq:seg2} bounds the resulting sum by
\begin{align*}
  &C\sum_{l=0}^k R^{l-k}\Bigl(\big(1 + \log(R/s)\big)\|\nabla^l f\|_1
                              + s\|\nabla^{l+1} f\|_1\Bigr)\\
  \sless{}& A_d^* R^{-1} s^{-k}.
\end{align*}
Here $s \le R$ and $\log(R/s) \le \log(D/\ell_*)$. This proves \eqref{eq:Jnorm}. Using a separate derivative of $\mathbf{H}_d$ without \eqref{eq:seg2} would lose a factor $R/s$.

The support of $\boldsymbol{r}_d$ lies inside $\overline{B}_{\alpha' R}$. Both vectors
\[
  \int \boldsymbol{r}_d\dd\boldsymbol{x},\qquad
  \int \boldsymbol{x}\times\boldsymbol{r}_d\dd\boldsymbol{x}
\]
are fixed by $\Gamma$, hence vanish; the second assertion uses $\det\mathbf{O} = 1$. Apply $\mathcal{B}_R$ to the three scalar components and define a matrix $\mathbf{M}$ by
\[
  M_{ij} = \big[\mathcal{B}_R\big((\boldsymbol{r}_d)_i\big)\big]_j.
\]
Equation \eqref{eq:Bdiv} yields $\Div\mathbf{M} = \boldsymbol{r}_d$. The torque condition gives
\[
  0 = \int \big(x_i(\boldsymbol{r}_d)_j - x_j(\boldsymbol{r}_d)_i\big)\dd\boldsymbol{x}
    = \int (M_{ij} - M_{ji})\dd\boldsymbol{x}.
\]
All integrations by parts take place within the Euclidean ball. With summation over $k$ in the last formula, set
\begin{gather}
  C_{ijk} = \big(\mathcal{B}_R(M_{ij} - M_{ji})\big)_k,\nonumber\\
  B_{ijk} = \tfrac{1}{2}(C_{ijk} - C_{jki} + C_{kij}),\qquad
  Q_{ij} = M_{ij} - \partial_k B_{ijk}.
  \label{eq:sym}
\end{gather}
Since $C_{ijk} = -C_{jik}$, one has
\[
  B_{ijk} = -B_{ikj},\qquad
  B_{ijk} - B_{jik} = C_{ijk},\qquad
  \partial_k C_{ijk} = M_{ij} - M_{ji}.
\]
Thus the matrix $\mathbf{Q}$ with entries $Q_{ij}$ is symmetric, and $\partial_j\partial_k B_{ijk} = 0$ gives $\Div\mathbf{Q} = \boldsymbol{r}_d$. Convexity preserves the outer support at both applications of $\mathcal{B}_R$.

For $0 \le k \le 2$, \eqref{eq:seg1} and \eqref{eq:Jnorm} give
\[
  \|\nabla^k\mathbf{M}\|_1
  \sless R\sum_{l=0}^k R^{l-k} A_d^* R^{-1} s^{-l}
  \lesssim_k A_d^* s^{-k}.
\]
Apply \eqref{eq:seg2} to the derivative of the second divergence solver in \eqref{eq:sym}, and commute one further derivative by translation. Letting $\mathbf{C}$ denote the tensor with entries $C_{ijk}$, we obtain
\begin{align*}
  \|\nabla\mathbf{C}\|_1
  \lesssim{}& \big(1 + \log(R/s)\big)\|\mathbf{M}\|_1 + s\|\nabla\mathbf{M}\|_1,\\
  \|\nabla^2\mathbf{C}\|_1
  \lesssim{}& \big(1 + \log(R/s)\big)\big(\|\nabla\mathbf{M}\|_1 + R^{-1}\|\mathbf{M}\|_1\big)\\
  &+ s\big(\|\nabla^2\mathbf{M}\|_1 + R^{-1}\|\nabla\mathbf{M}\|_1\big).
\end{align*}
Therefore
\[
  \|\mathbf{Q}\|_1 + s\|\nabla\mathbf{Q}\|_1 \sless A_d^*.
\]
Write $\mathbf{Q}_d^{\rm sym}$ for this matrix. As $R \ge 1$, we have $A_d^*(1 + s^{-1}) \le 2\rho_m$. Sum over $d \in \mathcal{W}_{\ell_*}$ and use \eqref{eq:Jcompact} to set
\begin{align*}
  \mathbf{H}
  ={}& \sum_d (\chi_R\mathbf{H}_d + \mathbf{Q}_d^{\rm sym}),\\
  \PP\Div\mathbf{H}
  ={}& \PP\mathcal{H}_R\sum_d \Div\mathbf{H}_d
  = -\mathcal{C}_R\mathcal{S}_{\ell_*}\bar{\boldsymbol{F}}.
\end{align*}
The product rule and the bound on the number of bands yield \eqref{eq:compact}. One may average $\mathbf{H}$ under the matrix action of $\Gamma$, since the right-hand side is equivariant. This proves the lemma.
\end{proof}

Although the tensor $\mathbf{H}$ in \eqref{eq:compact} is compactly supported, inverting the path average need not preserve compact support. We therefore estimate the spatial tails of the initial-position densities before selecting any paths.

Let $\mathcal{L}_d^0$ be the multiplier with symbol $\chi(d\boldsymbol{k})$, including its value one at $\boldsymbol{k} = \boldsymbol{0}$, where $\chi$ is the frequency cutoff used in Section~\ref{sub:hill}. Let $d_0$ be the unique member of $\mathcal{W}_{\ell_*}$ in $[1, 2)$. For the initial positions use the band set
\[
  \mathcal{W}^{\rm pos}=\mathcal{W}_{\ell_*}\cap[\ell_*,d_0].
\]
Decompose $\mathbf{H}$ at these wavelengths by
\[
  \mathbf{H}_d' = \mathcal{P}_d\mathbf{H}
  \quad (d\in\mathcal{W}^{\rm pos},\ d<d_0),\qquad
  \mathbf{H}_{d_0}' = \mathcal{L}_{d_0}^0\mathbf{H},\qquad
  \widetilde{\mathbf{H}} = \sum_{d\in\mathcal{W}^{\rm pos}} \mathbf{H}_d'
  = \mathcal{L}_{\ell_*}^0\mathbf{H}.
\]
The first absolute moment of the low-pass kernel has order $\ell_*$. For $d < d_0$ the band kernel has zero mean and first absolute moment $O(d)$. Testing the differences under convolution by the fundamental theorem of calculus gives
\begin{gather}
  \|\widetilde{\mathbf{H}} - \mathbf{H}\|_1 \lesssim \ell_*\|\nabla\mathbf{H}\|_1,\qquad
  \|\nabla(\widetilde{\mathbf{H}} - \mathbf{H})\|_1 \lesssim \|\nabla\mathbf{H}\|_1,\nonumber\\
  \|\mathbf{H}_d'\|_1 \sless \rho_m\min(d, 1)
  \qquad (d\in\mathcal{W}^{\rm pos}).
  \label{eq:newbands}
\end{gather}
The last estimate for $d = d_0$ uses the $L^1$ bound for the low-pass multiplier.

For each $\mathbf{H}_d'$ obtain $m_{d,\boldsymbol{\xi}}$ by Lemma~\ref{lem:positive}, using the same lengths $\ell = c_{\rm tr}\min(d, 1)$. Before using \eqref{eq:prob}, replace the densities by
\[
  m'_{d,\boldsymbol{\xi}} = \chi_R^{\rm pos} m_{d,\boldsymbol{\xi}}.
\]
Here $0 \le \chi_R^{\rm pos} \le 1$ is a smooth radial cutoff equal to one up to $(\beta_n + 6\zeta)R$ and zero from $(\beta_n + 7\zeta)R$ onward. This truncation acts on the initial positions, before the translation in \eqref{eq:avg}.

To bound the mass removed, note that a point outside $B_{(\beta_n + 6\zeta)R}$ and a point in $\supp\mathbf{H}$ are separated by at least $2\zeta R$. In the convolution majorant $k_d * |\mathbf{H}_d'|$, either the band kernel producing $\mathbf{H}_d'$ or $k_d$ is evaluated at distance at least $\zeta R$. If $K_d'$ denotes the former kernel, periodizing and using $d \le 2$ gives, for $\rho \ge 1$,
\begin{align*}
  \int_{\dist(\boldsymbol{x},\boldsymbol{0}) \ge \rho} |K_d'(\boldsymbol{x})|\dd\boldsymbol{x}
  \lesssim{}& (1 + \rho)^{-12},\\
  \int_{\dist(\boldsymbol{x},\boldsymbol{0}) \ge \rho} k_d(\boldsymbol{x})\dd\boldsymbol{x}
  \lesssim{}& \int_{|\boldsymbol{y}| \ge \rho/2} \prod_{i=1}^3 (1 + y_i^2)^{-6}\dd\boldsymbol{y}
  \lesssim (1 + \rho)^{-11}.
\end{align*}
For the last inequality at least one coordinate has absolute value at least $\rho/(2\sqrt{3})$. Combining these tails with the full integral bounds, \eqref{eq:compact}, and \eqref{eq:positive-mass}, we obtain
\begin{gather}
  \sum_{d\in\mathcal{W}^{\rm pos}}\sum_{\boldsymbol{\xi}} \|m_{d,\boldsymbol{\xi}} - m'_{d,\boldsymbol{\xi}}\|_1
  \sless R^{-8},\nonumber\\
  \begin{aligned}
    &\sum_{d\in\mathcal{W}^{\rm pos}}\sum_{\boldsymbol{\xi}} \|\nabla(m_{d,\boldsymbol{\xi}} - m'_{d,\boldsymbol{\xi}})\|_1\\
    \sless{}& \sum_{d\in\mathcal{W}^{\rm pos}}\sum_{\boldsymbol{\xi}} (d^{-1} + R^{-1})\|m_{d,\boldsymbol{\xi}}\|_1
    \sless 1.
  \end{aligned}\label{eq:truncated}
\end{gather}
The derivative of the untruncated trigonometric polynomial is estimated by convolution with a reproducing kernel at scale $d$. The polynomial losses absorb $\zeta^{-1}$ and the number of bands. The sum of the primary probabilities over $d\in\mathcal{W}^{\rm pos}$ and $\boldsymbol{\xi}\in\Xi$ is at most $Cm^C\rho_m < 1$ by \eqref{eq:newbands} and \eqref{eq:prob}.

Let $\mathbf{T}_j^{\rm rem}$ denote the removed part of the expected impulse tensor divided by $\tau$,
\[
  \mathbf{T}_j^{\rm rem}
  = \sum_{d\in\mathcal{W}^{\rm pos}}\sum_{\boldsymbol{\xi}}
    \mathcal{T}_{\ell,\boldsymbol{\xi}}(m_{d,\boldsymbol{\xi}} - m'_{d,\boldsymbol{\xi}})\,
    \boldsymbol{\xi}\otimes\boldsymbol{\xi}.
\]
The factors $\ell$ in \eqref{eq:prob} and \eqref{eq:chosen-mass} have canceled. In particular, both estimates of \eqref{eq:truncated} transfer to this tensor by the translation average. There is also a direct check of the divergence estimate. Differentiating in the direction of translation and integrating by parts in \eqref{eq:avg} yields
\begin{align*}
  \partial_{\boldsymbol{\xi}} \mathcal{T}_{\ell,\boldsymbol{\xi}} f(\boldsymbol{x})
  ={}& {-}\frac{1}{c_2\ell}\int \varphi(s)\,
       \frac{\mathrm{d}}{\mathrm{d}s} f\big(\boldsymbol{x} - \ell\boldsymbol{\xi}\Phi(s)\big)\dd s\\
  ={}& \frac{1}{c_2\ell}\int \varphi'(s)\,
       f\big(\boldsymbol{x} - \ell\boldsymbol{\xi}\Phi(s)\big)\dd s.
\end{align*}
This uses only $\Phi' = \varphi$ and remains valid where $\varphi$ vanishes. Since $\ell \ge c_{\rm tr}\ell_*$, the mass bound alone implies
\[
  \|\Div\mathbf{T}_j^{\rm rem}\|_1
  \lesssim \ell_*^{-1}\sum_{d\in\mathcal{W}^{\rm pos}}\sum_{\boldsymbol{\xi}}
           \|m_{d,\boldsymbol{\xi}} - m'_{d,\boldsymbol{\xi}}\|_1
  \sless \ell_*^{-1} R^{-8}.
\]
For the single primary law with truncated densities, the expected projected error is
\begin{align}
  &\bar{\boldsymbol{F}} + \tau^{-1}\PP\EE\boldsymbol{q}_j^{\rm pr}\nonumber\\
  ={}& \mathcal{C}_R(\mathrm{id} - \mathcal{S}_{\ell_*})\bar{\boldsymbol{F}}
       + \PP\Div(\widetilde{\mathbf{H}} - \mathbf{H})
       - \PP\Div\mathbf{T}_j^{\rm rem}.
  \label{eq:beforegroup}
\end{align}
Indeed, \eqref{eq:positive} produces $\widetilde{\mathbf{H}}$ up to an isotropic tensor, while \eqref{eq:Cbar} and \eqref{eq:compact} give the first term. Call the three terms $\mathcal{R}_1, \mathcal{R}_2, \mathcal{R}_3$ in the displayed order. Equations \eqref{eq:high}, \eqref{eq:Cdual}, \eqref{eq:newbands}, and \eqref{eq:truncated} give
\[
  \sum_{i=1}^3 [\mathcal{R}_i]_0 \sless 1,\qquad
  [\mathcal{R}_1]_1 + [\mathcal{R}_2]_1 \sless \ell_*,\qquad
  [\mathcal{R}_3]_1 \sless R^{-8}.
\]
The first term uses equivariance of $(\mathrm{id} - \mathcal{S}_{\ell_*})\bar{\boldsymbol{F}}$. The other two can be estimated before grouping by their tensors and divergences.

To preserve equivariance at the level of individual options, we assemble complete $\Gamma$-orbits. For a nonempty primary choice, use all $m_0$ paths obtained by applying $\mathbf{O} \in \Gamma$ to its initial position and direction. Divide the probability of this choice by $m_0$, and assign the remaining probability to the empty primary choice. The impulse is the sum of all the rotated impulses, so its expectation is the group average of the previous expectation. Since $\bar{\boldsymbol{F}}$ is equivariant and the two norms are rotation invariant, the bounds in \eqref{eq:beforegroup} are preserved. The resulting options are equivariant individually. We count all $m_0$ rotations with multiplicity, even when some ideal trajectories coincide. The actual centers will be separated later.

In \eqref{eq:H01} subtract the nominal energy of the whole primary orbit. The choice of $\gamma$ in \eqref{eq:main-pulse} ensures that this sum is at most $1/16$. The proof of \eqref{eq:Hbound} uses only $\operatorname{Lip}(E)$. For the compensating paths use $m_0$ copies with radius $B^{-1}$, each with amplitude
\[
  A_j^{\rm rot}(t)
  = m_0^{-1/2} C_V^{-1/2}\tau^{-1}\psi\big((t - s_j)/\tau\big) M_1(t).
\]
Their nominal energies sum to that of the single compensating pulse in \eqref{eq:fill}, so \eqref{eq:nominal} is exact. Conditionally on the primary choice, draw one unit direction $\boldsymbol{\xi}$ with uniform spherical probability $\mathrm{d}\sigma$ and take the ideal paths
\[
  \ell_j^{\rm rot}(t) = \int_{s_j - 2\tau/3}^t A_j^{\rm rot}(s)\dd s,\qquad
  \boldsymbol{X}_{\mathbf{O}}^0(t) = \ell_j^{\rm rot}(t)\,\mathbf{O}\boldsymbol{\xi},\qquad
  \mathbf{O} \in \Gamma.
\]
The distance $\ell_j^{\rm rot}(t)$ is independent of the direction in this conditional law. For every nonzero Fourier frequency $\boldsymbol{k}$ and $\rho \in \R$,
\[
  \int_{\mathbb{S}^2} \boldsymbol{\xi}\exp(-\mathrm{i}\rho\,\boldsymbol{k}\cdot\boldsymbol{\xi})\dd\sigma(\boldsymbol{\xi})
  \in \mathbb{C}\boldsymbol{k}.
\]
This follows by invariance under every rotation fixing $\boldsymbol{k}$, and each rotated copy has the same property. It follows that the projected expectation of the compensating source vanishes, including the zero mode by the convention for $\PP$. One can integrate in time by \eqref{eq:options}.

With $\boldsymbol{q}_j$ the complete ideal impulse, put
\begin{equation}\label{eq:misfit}
  \boldsymbol{D}_j = \bar{\boldsymbol{F}} + \tau^{-1}\PP\EE\boldsymbol{q}_j.
\end{equation}
On a cell missing $e > 2$ this vanishes, even if a compensating pulse is possible. In every cell it is equivariant and satisfies
\begin{equation}\label{eq:Dj}
  [\boldsymbol{D}_j]_0 \sless 1,\qquad [\boldsymbol{D}_j]_1 \sless \ell_*.
\end{equation}
Here we used $R^{-8} \le \ell_*$ in the case of a nonempty primary law. Each option consists of at most $2m_0$ paths, with all the uniform estimates of \eqref{eq:options}. Within each option omit the orbits whose amplitudes vanish identically on the window. Use the pushforward of the original law, assigning the full mass of options with no remaining orbit to the zero option. This preserves all impulses and nominal energies. Every cell keeps its index, even if its only option is zero.

Keep the closed support of each retained type as in Section~\ref{sub:ensemble}. Equivariance is preserved by selecting whole options. Only the construction of the initial position densities is restricted to $\mathcal{W}^{\rm pos}$. The finite reduction, selection and time correction use all $d\in\mathcal{W}_{\ell_*}$, including $d>d_0$. For each such $d$, $\mathcal{P}_d\boldsymbol{q}_j$ depends continuously on the directions and initial positions. Use the original expectation in \eqref{eq:misfit} and in centering the columns. The spherical average is taken under this original law. The finite law need only preserve the joint band means.

We next form the time correction before applying the spatial cutoff. Take
\begin{equation}\label{eq:floc}
  \boldsymbol{F}_*(t) =
  \begin{cases}
    \boldsymbol{F}(t) - \boldsymbol{D}_j, & t \in I_j,\ 1 \le j \le M,\\
    \boldsymbol{0}, & t \notin \bigcup_{j=1}^M I_j.
  \end{cases}
\end{equation}
Cell endpoints can be assigned to either neighboring cell. This gives \eqref{eq:grid-support}, and $\boldsymbol{F} = \boldsymbol{0}$ almost everywhere off the grid. By \eqref{eq:misfit},
\[
  \int_{I_j} \boldsymbol{F}_*(t)\dd t
  = \tau(\bar{\boldsymbol{F}} - \boldsymbol{D}_j)
  = -\PP\EE\boldsymbol{q}_j.
\]
Equations \eqref{eq:Dj} and \eqref{eq:oldF} give \eqref{eq:fdata}, and \eqref{eq:mudata} and \eqref{eq:Gdata} follow by summing \eqref{eq:impulsetensor}, \eqref{eq:impulse}, and \eqref{eq:options} over the primary and compensating orbits. Thus all hypotheses of Proposition~\ref{prop:time} hold. In particular, the Fourier coefficients of the cell source are measurable by \eqref{eq:rawF} and \eqref{eq:floc}.

Apply Proposition~\ref{prop:time} without the time cutoff, so that $\omega_{d,j} = 1$ and $\boldsymbol{E}_d^{\rm cut} = \boldsymbol{0}$. The decay in \eqref{eq:Ainf} and \eqref{eq:Aone} still gives
\[
  \nu\int_{-\infty}^t \exp\bigl(-c'(t - \sigma)/T_d^0\bigr)\dd\sigma = d^2/c'.
\]
All the bounds in \eqref{eq:zall} and \eqref{eq:zeq} to \eqref{eq:zder} apply. The drift $\boldsymbol{u}_d$ is equivariant, the majorant $\mathcal{M}$ is invariant, and the transport acts componentwise. Radial multipliers and the curl preserve equivariance. As a result $\boldsymbol{z}_d, \boldsymbol{z}, \boldsymbol{\mu}$, and $\boldsymbol{F}_{\boldsymbol{z}}$ are equivariant; for $\boldsymbol{F}_{\boldsymbol{z}}$ this follows directly from \eqref{eq:zeq}.

It remains to verify separation among rotated copies within the same orbit. At each earlier step all members of a given orbit have the same radius, so $\boldsymbol{V}_0$ in \eqref{eq:V01} includes a whole orbit or none of it and is equivariant. Solve \eqref{eq:center} for one representative with displacement $\boldsymbol{y}_*$, and rotate its solution for the other members; this gives their required center equations. The lengths of the ideal paths are bounded by a fixed constant by \eqref{eq:options}. When an orbit is retained, its window meets $e \ge 6\eta$, since either the cell meets $e > 2$ or a compensating amplitude is positive somewhere in the window. By \eqref{eq:Smin}, throughout its window the initial point bound $(\beta_n + 7\zeta)R(s_j)$, the length bound, and \eqref{eq:drift} imply
\begin{equation}\label{eq:inputpos}
  \supp\boldsymbol{\mu}_k^{\rm pulse}(t)
  \cup \supp\boldsymbol{\psi}_{r_k,\boldsymbol{\xi}_k}^D\big(\cdot - \boldsymbol{X}_k(t)\big)
  \subset B_{(\beta_n + 10\zeta)R(t)}.
\end{equation}
Here the two supports are considered for a retained path on its window. The input of a pulse has radius at most $2r_k$, and $\zeta R$ dominates every fixed extra length. For a compensating orbit the initial point is $\boldsymbol{0}$. In particular, these centers lie in $B_{D/20}$ for all displacements under consideration.

The exclusions from earlier paths and previously placed orbits in Lemma~\ref{lem:placement} are multiplied by at most a fixed factor. For two different members of the current orbit it suffices to avoid
\[
  \big|(\mathbf{I} - \mathbf{O})(\boldsymbol{X}^0(t) + \boldsymbol{y}_*)\big| < 3d_*
  \qquad (\mathbf{O} \in \Gamma,\ \mathbf{O} \ne \mathbf{I}).
\]
Only the zero lattice translate matters by the preceding radius bound. For each such $\mathbf{O}$, the map $\mathbf{I} - \mathbf{O}$ has rank two and is invertible on the plane orthogonal to its axis, with inverse norm bounded uniformly over the finite group. The projection of the excluded displacements onto that plane lies in the $Cd_*$-neighborhood of a curve of bounded length, whose area is at most $C(d_* + d_*^2)$ by the covering argument of Lemma~\ref{lem:placement}. The length in the axis direction is at most $2\ell_*$. The total excluded fraction is bounded by
\[
  C m d_*^2 \ell_*^{-3} + C d_* \ell_*^{-2}
  \lesssim m B^{-1/5 + 3\gamma_2} + B^{-1/10 + 2\gamma_2} = o(1).
\]
Finally, the two errors from \eqref{eq:drift} are $o(d_*)$. The actual centers satisfy both separation conditions with $d_*$, and \eqref{eq:inputpos} holds for the chosen displacements. This proves the placement assertion for complete orbits.

\subsection{Localization of the correction and the new residual}\label{sub:localclose}

The cutoff used in \eqref{eq:Cbar} was fixed at the midpoint of each cell and entered the estimate for $\boldsymbol{D}_j$. From that construction we retain \eqref{eq:Dj} and \eqref{eq:floc}. The cutoff acting on the evolving correction below uses the current radius and a larger pair of fractions. We will not identify the two operators.

For the rest of the section use the cutoff of \eqref{eq:Hcut} with
\[
  \alpha = \beta_n + 13\zeta,\qquad \alpha' = \beta_n + 17\zeta.
\]
Fix a smooth function $0 \le \chi_1 \le 1$ equal to zero on $(-\infty, 2]$ and one on $[5, \infty)$. Define
\begin{gather}
  \chi_*(t) = \chi_1\big(e(t)/\eta\big),\qquad
  \widetilde{R}(t) = cD\sqrt{\max(E(t^* t), \delta_{n+1})},\nonumber\\
  \mathcal{C}(t) = \chi_*(t)\mathcal{C}_{\widetilde{R}(t)},\qquad
  \widetilde{\boldsymbol{z}}_d = \mathcal{C}(t)\boldsymbol{z}_d,\qquad
  \widetilde{\boldsymbol{z}} = \sum_d \widetilde{\boldsymbol{z}}_d.
  \label{eq:Ctime}
\end{gather}
For each fixed step the extended radius is Lipschitz and satisfies
\[
  0 < cD\sqrt{\delta_{n+1}} \le \widetilde{R}(t)
    \le cD\sqrt{\delta_0} < D/40.
\]
It equals $R$ wherever $\chi_*$ can be nonzero. Thus $\mathcal{C}(t)$ is well-defined on the whole time axis, including the zeros of $E$. The bound \eqref{eq:Cdual} holds for $\mathcal{C}(t)$. Throughout $e > 2\eta$ we have
\begin{equation}\label{eq:theta-der}
  |\chi_*'| + |R'|/R \lesssim_{E,c} \nu/R^2.
\end{equation}
For the first term, where $\chi_*'$ is nonzero we have $2\delta_{n+1} \le E(t^* t) \le 5\delta_{n+1}$. Consequently,
\[
  |\chi_*'|
  \lesssim \frac{t^*\operatorname{Lip}(E)}{\delta_{n+1}}
  \lesssim_E \frac{\nu}{D^2 E(t^* t)}.
\]
For $e \le 2\eta$ the cutoff and its derivative vanish almost everywhere.

The inner and outer radii of each spatial cutoff are $\beta_n+a\zeta$ and $\beta_n+b\zeta$ times the scale shown below, respectively.
\begin{center}
\small
\begin{tabular}{@{}llc@{}}
\toprule
Spatial cutoff & Radius scale & $(a,b)$\\
\midrule
Cell average in \eqref{eq:Cbar} & $R(s_j)$ & $(2,4)$\\
Initial positions $\chi_R^{\rm pos}$ & $R(s_j)$ & $(6,7)$\\
Evolving correction in \eqref{eq:Ctime} & $\widetilde{R}(t)$ & $(13,17)$\\
Near part $\chi_R^{\rm near}$ in the proof of \eqref{eq:innerdiff} & $R(t)$ & $(9,11)$\\
Inner interaction $\chi_R^{\rm in}$ after \eqref{eq:advC} & $R(t)$ & $(3,7)$\\
\bottomrule
\end{tabular}
\end{center}

We first establish spatial bounds for the localized correction $\widetilde{\boldsymbol{z}}$. At a time with $e > 2\eta$, put
\begin{equation}\label{eq:localnumbers}
  h_d = \min(d, R),\quad
  P_d^* = \tau d^{-3},\quad
  N_d^* = \sqrt{B}\,d^2\sigma_d,\quad
  M_d^* = \min(N_d^*, R^3 P_d^*).
\end{equation}
These starred quantities are scalars. By \eqref{eq:zall}, for $0 \le i \le 2$,
\[
  \|\nabla^i\boldsymbol{z}_d\|_{L^1(B_R)} \sless d^{-i} M_d^*,\qquad
  \|\nabla^i\boldsymbol{z}_d\|_\infty \sless d^{-i} P_d^*.
\]
By \eqref{eq:Hnorm} the field $\boldsymbol{f}_d = \mathcal{H}_R\boldsymbol{z}_d$ satisfies
\begin{equation}\label{eq:rawcut}
  \|\nabla^i\boldsymbol{f}_d\|_1 \sless h_d^{-i} M_d^*,\qquad
  \|\nabla^i\boldsymbol{f}_d\|_\infty \sless h_d^{-i} P_d^*
  \qquad (0 \le i \le 2).
\end{equation}
For the projection we use a scale $0 < r \le D$ and the bound
\begin{equation}\label{eq:Pcost}
  \|\PP\boldsymbol{f}\|_p
  \lesssim \big(1 + \log(D/r)\big)\|\boldsymbol{f}\|_p + r\|\nabla\boldsymbol{f}\|_p
  \qquad (p = 1, \infty).
\end{equation}
Indeed, for the wavelengths $\lambda = 2^{-l} D \ge r$, apply the $L^1$ kernel estimate separately to $\PP\mathcal{P}_\lambda$. At $\lambda < r$ use the order minus one band kernel on $\nabla\boldsymbol{f}$, whose $L^1$ norm is $O(\lambda)$; these lengths sum to at most $2r$. This avoids assuming boundedness of $\PP$ at either endpoint.

Applying \eqref{eq:Pcost} with $r = h_d$ to the field and its first derivatives, and using $\Delta\PP = \Delta - \nabla\Div$, gives
\begin{gather}
  \|\nabla^i\widetilde{\boldsymbol{z}}_d\|_1 \sless h_d^{-i} M_d^*,\qquad
  \|\nabla^i\widetilde{\boldsymbol{z}}_d\|_\infty \sless h_d^{-i} P_d^*
  \qquad (0 \le i \le 1),\nonumber\\
  \|\Delta\widetilde{\boldsymbol{z}}_d\|_1 \sless h_d^{-2} M_d^*.
  \label{eq:loczd}
\end{gather}
For $d \le R$, use $M_d^* \le N_d^*$ to find
\begin{align*}
  (d^{-1} + d^{-2})N_d^*
  ={}& \sqrt{B}\,(d + 1)\sigma_d \le 2\sqrt{B},\\
  (1 + d^{-2})P_d^* N_d^*
  ={}& B^{-1}(d^{-1} + d^{-3})\sigma_d \lesssim B^{-1}\ell_*^{-3}.
\end{align*}
For $d > R$ we have $h_d = R \ge 1$, $M_d^* \le \tau(R/d)^3 \le \tau$, and $P_d^* \le \tau$. Sum \eqref{eq:loczd} over the bands, interpolating on each band index before summing in $L^2$. The resulting estimates also hold on the zero set of the cutoff:
\begin{align}
  \|\widetilde{\boldsymbol{z}}\|_\infty + \|\nabla\widetilde{\boldsymbol{z}}\|_\infty
  \sless{}& \tau\ell_*^{-4} \le 1,\nonumber\\
  \|\nabla\widetilde{\boldsymbol{z}}\|_1 + \|\Delta\widetilde{\boldsymbol{z}}\|_1
  \sless{}& \sqrt{B},\nonumber\\
  \|\widetilde{\boldsymbol{z}}\|_2^2 + \|\nabla\widetilde{\boldsymbol{z}}\|_2^2
  \sless{}& B^{-1}\ell_*^{-3}.
  \label{eq:locz}
\end{align}
In the first line the full left-hand side is at most one for sufficiently large $N$. These estimates suffice for \eqref{eq:keepz} and for every product with a new pulse.

Next we estimate the commutator of $\mathcal{C}(t)$ with time differentiation and diffusion. At a fixed step, \eqref{eq:jump} gives local Lipschitz continuity in time into each $C^k$ for $\boldsymbol{z}_d$. Since $\widetilde{R}$ is Lipschitz and bounded away from zero, joint translation in Lemma~\ref{lem:segment} and one scale derivative as in \eqref{eq:HSder} give the same for $\chi_*\mathcal{H}_{\widetilde{R}}\boldsymbol{z}_d$. Apply \eqref{eq:Pcost} through order $k$ at fixed $0<r\le D$ to obtain
\[
  \|\PP\boldsymbol{f}\|_{C^k}\le C_{D,r,k}\|\boldsymbol{f}\|_{C^{k+1}}.
\]
Thus $\widetilde{\boldsymbol{z}}_d$ retains this regularity and the time product rule introduces no atoms. For each $d$ set
\[
  \boldsymbol{r}_d^* = [\partial_t - \nu\Delta, \mathcal{C}(t)]\boldsymbol{z}_d.
\]
At $e > 2\eta$, \eqref{eq:identityC} gives
\[
  [\partial_t, \mathcal{C}(t)]\boldsymbol{z}_d
  = \PP\big(\chi_*'\mathcal{H}_R\boldsymbol{z}_d
            + \chi_* R'(\partial_R\mathcal{H}_R)\boldsymbol{z}_d\big).
\]
Denote the input of $\PP$ here by $\boldsymbol{f}_d^t$; it is supported in $B_R$. By \eqref{eq:HSder}, \eqref{eq:theta-der}, and \eqref{eq:rawcut}, averaging the test as in \eqref{eq:Cdual}, we have
\begin{align*}
  \|\boldsymbol{f}_d^t\|_1
  \sless{}& \big(|\chi_*'| + |R'|/R\big)M_d^*
  \lesssim_{E,c} \nu M_d^*/R^2,\\
  [\PP\boldsymbol{f}_d^t]_1
  \le{}& R\|\boldsymbol{f}_d^t\|_1
  \sless \nu M_d^*/R.
\end{align*}
The diffusion part is bounded by \eqref{eq:DeltaC}. Combining the two contributions gives
\begin{align}
  [\boldsymbol{r}_d^*]_1
  \sless{}& \nu M_d^*/R,\nonumber\\
  [\boldsymbol{r}_d^*]_0
  \sless{}& \nu M_d^*(R^{-2} + R^{-1}d^{-1}).
  \label{eq:linearC}
\end{align}
For $e \le 2\eta$ the commutator vanishes almost everywhere. To evaluate the first bound on the remaining set, split at $R^{4/5}$:
\[
  \frac{\nu M_d^*}{R} \le
  \begin{cases}
    R^{-1} d^2\sigma_d \le R^{-1/5}, & d \le R^{4/5},\\
    \nu\tau R^2 d^{-3} \le B^{-2} R^{-2/5}, & d > R^{4/5}.
  \end{cases}
\]
For the second bound, multiply these estimates by $R^{-1} + d^{-1} \le 2B^{\gamma_2}$. By \eqref{eq:Smin}, $-19/100 + \gamma_2 < -1/10$, so
\begin{equation}\label{eq:smallC}
  [\boldsymbol{r}_d^*]_0 + [\boldsymbol{r}_d^*]_1 \sless B^{-1/10}.
\end{equation}

To handle the nonlinear interaction commutator, we collect spatial estimates for the old velocity $\boldsymbol{v}$. The interactions with $\boldsymbol{v}$ vanish when $\boldsymbol{v}(t) = \boldsymbol{0}$. For all estimates involving these interactions, fix a time with $\boldsymbol{v}(t) \ne \boldsymbol{0}$; we then have $e > 2$ and $\chi_* = 1$. First,
\begin{equation}\label{eq:vlocalone}
  \|\boldsymbol{v}\|_1 \sless \sqrt{B}\,R^2,\qquad
  \|\nabla\boldsymbol{v}\|_1 \sless \sqrt{B}\,R.
\end{equation}
Indeed, $\boldsymbol{f} = \Delta\boldsymbol{v} = \Delta\boldsymbol{v}^{\mathrm{c}} - \nabla\Div\boldsymbol{v}^{\mathrm{c}}$ has $L^1$ norm at most $\sqrt{B}$ and support in $\overline{B}_{\beta_n R}$. In local coordinates $\boldsymbol{f}$ is a sum of second derivatives of compactly supported fields, so integration by parts against affine functions gives
\[
  \int \boldsymbol{f}(\boldsymbol{x})\dd\boldsymbol{x} = \boldsymbol{0},\qquad
  \int x_j\boldsymbol{f}(\boldsymbol{x})\dd\boldsymbol{x} = \boldsymbol{0}
  \qquad (1 \le j \le 3).
\]
Write $\boldsymbol{v} = \Delta^{-1}\boldsymbol{f}$. For $i = 0, 1$, the $i$-th derivative of the periodic Green kernel is bounded by $C_i\dist(\boldsymbol{x}, \boldsymbol{0})^{-1-i}$. On $|\boldsymbol{x}| \le 2R$, integrating this kernel in $\boldsymbol{x}$ about a source point shows
\[
  \int_{|\boldsymbol{x}| \le 2R} |\nabla^i\boldsymbol{v}(\boldsymbol{x})|\dd\boldsymbol{x}
  \lesssim R^{2-i}\|\boldsymbol{f}\|_1.
\]
On $|\boldsymbol{x}| > 2R$, subtract the constant and linear Taylor terms in the source variable. The bound becomes $C R^2 |\boldsymbol{x}|^{-3-i}\|\boldsymbol{f}\|_1$, by the Green kernel derivative of order $i + 2$. The corresponding integrals are bounded by
\[
  C R^2\|\boldsymbol{f}\|_1\int_{2R}^{D} r^{-1-i}\dd r
  \lesssim R^{2-i}\big(1 + \log(D/R)\big)\|\boldsymbol{f}\|_1.
\]
The kernel estimates follow by dilation of the unit torus Green function with its Coulomb singularity removed locally. This proves \eqref{eq:vlocalone}.

We also need a smaller integral on the inner ball and a pointwise estimate outside. The energy gap and the definition of $R$ yield
\begin{align}
  \|\boldsymbol{v}\|_2^2
  \le{}& E(t^* t)D/B
  = \sqrt{E(t^* t)}\,R/(cB)
  \lesssim_{E,c} R/B,\nonumber\\
  \|\boldsymbol{v}\|_{L^1(B_R)}
  \lesssim{}& R^{3/2}\|\boldsymbol{v}\|_2
  \lesssim_{E,c} B^{-1/2} R^2.
  \label{eq:vradius}
\end{align}
At $|\boldsymbol{x}| \ge (\beta_n + 2\zeta)R$ the field $\boldsymbol{v}$ is harmonic on $B(\boldsymbol{x}, \zeta R)$ by \eqref{eq:rawF}. The mean-value formula with a smooth radial probability density on this ball, differentiated on the kernel for the gradient, gives
\begin{equation}\label{eq:vouter}
  |\boldsymbol{v}(\boldsymbol{x})| + R|\nabla\boldsymbol{v}(\boldsymbol{x})|
  \lesssim (\zeta R)^{-3/2}(1 + \zeta^{-1})\|\boldsymbol{v}\|_2
  \sless B^{-1/2} R^{-1}.
\end{equation}

Write $\boldsymbol{z}_d^{\rm diff} = \widetilde{\boldsymbol{z}}_d - \boldsymbol{z}_d$. In this calculation assume $\chi_* = 1$. For $|\boldsymbol{x}| \le (\beta_n + 8\zeta)R$ we claim
\begin{equation}\label{eq:innerdiff}
  |\boldsymbol{z}_d^{\rm diff}(\boldsymbol{x})| + R|\nabla\boldsymbol{z}_d^{\rm diff}(\boldsymbol{x})|
  \sless R^{-3} N_d^*.
\end{equation}
Since $\PP\boldsymbol{z}_d = \boldsymbol{z}_d$, the exact expression is
\[
  \boldsymbol{z}_d^{\rm diff}
  = \PP\big((\chi_R - 1)\boldsymbol{z}_d + \mathcal{T}_R^*(\boldsymbol{z}_d\times\nabla\chi_R)\big).
\]
The first input lies at distance at least $5\zeta R$ from the indicated ball. Away from $\boldsymbol{0}$ the projection kernel and its derivative are bounded by $C|\boldsymbol{x}|^{-3}$ and $C|\boldsymbol{x}|^{-4}$ respectively, by differentiating the Green function twice and three times, while the constant kernel from removal of the mean is bounded by $D^{-3}$. Integrating these bounds against the first input and using \eqref{eq:zall} proves \eqref{eq:innerdiff} for its contribution.

Put $\boldsymbol{f}_d^* = \mathcal{T}_R^*(\boldsymbol{z}_d\times\nabla\chi_R)$. Its support can meet the inner ball. By \eqref{eq:seg1} and \eqref{eq:segkernel},
\begin{gather*}
  \|\boldsymbol{f}_d^*\|_1 \sless N_d^*,\\
  \|\nabla^k\boldsymbol{f}_d^*\|_{L^\infty(B_{(\beta_n + 11\zeta)R})}
  \sless R^{-2-k} R^{-1} N_d^*
  \qquad (0 \le k \le 2).
\end{gather*}
Indeed, the input $\boldsymbol{z}_d\times\nabla\chi_R$ is supported at distance at least $2\zeta R$ from the latter ball. Choose a radial cutoff $\chi_R^{\rm near}$ equal to one up to $(\beta_n + 9\zeta)R$ and zero from $(\beta_n + 11\zeta)R$. Put $\boldsymbol{f}_d^{\rm near} = \chi_R^{\rm near}\boldsymbol{f}_d^*$. For $(1 - \chi_R^{\rm near})\boldsymbol{f}_d^*$ use its $L^1$ bound and separation $\zeta R$ as for the first input above. For $\boldsymbol{f}_d^{\rm near}$ the product rule yields
\[
  \|\nabla^k\boldsymbol{f}_d^{\rm near}\|_\infty \sless R^{-3-k}N_d^*
  \qquad (0 \le k \le 2).
\]
Thus \eqref{eq:Pcost} at $r = R$, applied to $\boldsymbol{f}_d^{\rm near}$ and its first derivatives, suffices. One can also see the local estimate directly. Write $G_D$ for the kernel of $\Delta^{-1}$. For $|\boldsymbol{x}| \le (\beta_n + 8\zeta)R$ and $j=0,1$, move $j$ derivatives and the divergence onto $\boldsymbol{f}_d^{\rm near}$. Then
\begin{align*}
  |\nabla^j\PP\boldsymbol{f}_d^{\rm near}(\boldsymbol{x})|
  \lesssim{}& \|\nabla^j\boldsymbol{f}_d^{\rm near}\|_\infty
    + \ind_{\{j=0\}} D^{-3}\|\boldsymbol{f}_d^{\rm near}\|_1\\
  &+ \|\nabla^{j+1}\boldsymbol{f}_d^{\rm near}\|_\infty
       \int_{B_{2R}}|\nabla G_D(\boldsymbol{y})|\dd\boldsymbol{y}\\
  \sless{}& R^{-3-j}N_d^* .
\end{align*}
Here the kernel integral is $O(R)$, since $|\nabla G_D(\boldsymbol{y})| \lesssim |\boldsymbol{y}|^{-2}$ on this ball. This proves \eqref{eq:innerdiff}. The separation argument applies to the input of $\mathcal{T}_R^*$ and to the far part of its output. Its full output may extend to the origin.

We now estimate the interaction commutator. Let $\mathcal{N}(\boldsymbol{v}, \boldsymbol{z}) = \PP\Div\mathcal{S}(\boldsymbol{v}, \boldsymbol{z})$, with $\mathcal{S}$ as in \eqref{eq:mixdef}, and write
\begin{align}
  \mathcal{A}_d
  ={}& \mathcal{N}(\boldsymbol{v}, \widetilde{\boldsymbol{z}}_d)
       - \mathcal{C}(t)\mathcal{N}(\boldsymbol{v}, \boldsymbol{z}_d)\nonumber\\
  ={}& \mathcal{N}(\boldsymbol{v}, \boldsymbol{z}_d^{\rm diff})
       + \big(\mathrm{id} - \mathcal{C}(t)\big)\mathcal{N}(\boldsymbol{v}, \boldsymbol{z}_d).
  \label{eq:advC}
\end{align}
We continue to assume $\boldsymbol{v} \ne \boldsymbol{0}$. Use a radial cutoff $\chi_R^{\rm in}$ equal to one up to $(\beta_n + 3\zeta)R$ and zero from $(\beta_n + 7\zeta)R$. Then
\[
  \big(\mathrm{id} - \mathcal{C}(t)\big)
  \PP\Div\big(\chi_R^{\rm in}\mathcal{S}(\boldsymbol{v}, \boldsymbol{z}_d)\big)
  = \boldsymbol{0}
\]
by \eqref{eq:identityC} and $\chi_* = 1$. Write
\[
  \mathbf{R}_d^{\rm out}
  = (1 - \chi_R^{\rm in})\mathcal{S}(\boldsymbol{v}, \boldsymbol{z}_d).
\]
Since $\mathbf{R}_d^{\rm out}$ is equivariant, \eqref{eq:Cdual} applied to its projected divergence gives the first of the following bounds. The second follows directly from \eqref{eq:dualraw}.
\begin{align*}
  &\sum_{i=0}^1 \big[(\mathrm{id} - \mathcal{C}(t))\mathcal{N}(\boldsymbol{v}, \boldsymbol{z}_d)\big]_i
  \sless \|\mathbf{R}_d^{\rm out}\|_1 + \|\Div\mathbf{R}_d^{\rm out}\|_1,\\
  &\sum_{i=0}^1 \big[\mathcal{N}(\boldsymbol{v}, \boldsymbol{z}_d^{\rm diff})\big]_i
  \lesssim \|\mathcal{S}(\boldsymbol{v}, \boldsymbol{z}_d^{\rm diff})\|_1
        + \|\Div\mathcal{S}(\boldsymbol{v}, \boldsymbol{z}_d^{\rm diff})\|_1 .
\end{align*}
The first bound requires estimates only in the outer region. Its divergence includes a derivative of $\chi_R^{\rm in}$, bounded by $C/(\zeta R)$.

Suppose first that $d \le R^{4/5}$. For $\mathcal{A}_d$ we need the $L^1$ bounds of the tensors and their first derivatives. In the inner ball $\mathcal{O} = \{|\boldsymbol{x}| \le (\beta_n + 8\zeta)R\}$, use \eqref{eq:vlocalone}, \eqref{eq:vradius}, and \eqref{eq:innerdiff} to obtain
\begin{align*}
  &\int_{\mathcal{O}} \big(|\boldsymbol{v}||\boldsymbol{z}_d^{\rm diff}|
    + |\boldsymbol{v}||\nabla\boldsymbol{z}_d^{\rm diff}|
    + |\nabla\boldsymbol{v}||\boldsymbol{z}_d^{\rm diff}|\big)\\
  \sless{}& B^{-1/2} R^2 (R^{-3} + R^{-4}) N_d^*
            + \sqrt{B}\,R\cdot R^{-3} N_d^*\\
  \lesssim{}& B^{-1/2} N_d^*/R + \sqrt{B}\,N_d^*/R^2\\
  \lesssim{}& R^{-1/5} + B R^{-6/5}.
\end{align*}
In this range,
\[
  N_d^* = \sqrt{B}\,d^2\sigma_d \le \sqrt{B}\,d \le \sqrt{B}\,R^{4/5}.
\]
The final term comes from the derivative falling on $\boldsymbol{v}$. The undifferentiated factor $\boldsymbol{v}$ was estimated with the smaller local mass in \eqref{eq:vradius}. In the outer region $\mathcal{O}' = \{|\boldsymbol{x}| \ge (\beta_n + 2\zeta)R\}$, use \eqref{eq:vouter}, \eqref{eq:zall}, and \eqref{eq:loczd}. For $\boldsymbol{Y} = \boldsymbol{z}_d$ or $\widetilde{\boldsymbol{z}}_d$, we have $h_d = d$, hence
\begin{align*}
  &\int_{\mathcal{O}'} \big((1 + |\nabla\chi_R^{\rm in}|)|\boldsymbol{v}||\boldsymbol{Y}|
    + |\boldsymbol{v}||\nabla\boldsymbol{Y}|
    + |\nabla\boldsymbol{v}||\boldsymbol{Y}|\big)\\
  \sless{}& B^{-1/2} R^{-1} N_d^*(1 + d^{-1})\\
  \lesssim{}& R^{-1}\max(1, d) \le R^{-1/5}.
\end{align*}
These regions cover the torus and $\supp(1 - \chi_R^{\rm in}) \subset \mathcal{O}'$. The smallness follows from
\[
  R^{-1/5} \le B^{-19/100},\qquad
  B R^{-6/5} \le B^{1 - (19/20)(6/5)} = B^{-7/50}.
\]

For $d > R^{4/5}$, both $d$ and $h_d$ exceed one. For each of the same two choices of $\boldsymbol{Y}$, \eqref{eq:vlocalone}, \eqref{eq:zall}, and \eqref{eq:loczd} suffice on the whole torus:
\begin{align*}
  &\int_{\Om} \big(|\boldsymbol{v}||\boldsymbol{Y}|
    + |\boldsymbol{v}||\nabla\boldsymbol{Y}|
    + |\nabla\boldsymbol{v}||\boldsymbol{Y}|\big)\\
  \sless{}& \sqrt{B}\,R^2\tau d^{-3}
  \le B^{-1} R^{-2/5}.
\end{align*}
Here $h_d > 1$ controls the derivative of $\widetilde{\boldsymbol{z}}_d$ even when $d > R$. In this case apply \eqref{eq:Cdual} to the whole $\mathcal{N}(\boldsymbol{v}, \boldsymbol{z}_d)$. In the first case use it on the projected divergence of the tensor multiplied by $1 - \chi_R^{\rm in}$, which is also equivariant. Combining the two cases gives
\begin{equation}\label{eq:smalladvC}
  [\mathcal{A}_d]_0 + [\mathcal{A}_d]_1
  + \int_{\Om} |\boldsymbol{v}||\widetilde{\boldsymbol{z}}_d - \boldsymbol{z}_d|
  \sless B^{-1/10}.
\end{equation}
For $\boldsymbol{v} = \boldsymbol{0}$ this bound holds identically, regardless of $\chi_*$. In particular, summing and using \eqref{eq:zerr},
\begin{equation}\label{eq:locen}
  \biggl|\int_{\Om} \boldsymbol{v}\cdot\widetilde{\boldsymbol{z}}\biggr|
  \le \biggl|\int_{\Om} \boldsymbol{v}\cdot\boldsymbol{z}\biggr|
      + \sum_d \int_{\Om} |\boldsymbol{v}||\widetilde{\boldsymbol{z}}_d - \boldsymbol{z}_d|
  \sless B^{-7/100}.
\end{equation}
The pairing in \eqref{eq:locen} holds at every time. Indeed, $\boldsymbol{v}$, $\boldsymbol{z}$, and $\widetilde{\boldsymbol{z}}$ are continuous into $L^2$ for a fixed step. This also extends any almost everywhere bound for the pairing to all times.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:local}]
The following identities hold almost everywhere in time by the product rule justified above. With $\mathcal{C} = \mathcal{C}(t)$, the two linear identities used in applying \eqref{eq:zeq} are
\begin{align*}
  (\partial_t - \nu\Delta)\widetilde{\boldsymbol{z}}
  ={}& \mathcal{C}(\partial_t - \nu\Delta)\boldsymbol{z} + \sum_d \boldsymbol{r}_d^*,\\
  \mathcal{N}(\boldsymbol{v}, \widetilde{\boldsymbol{z}})
  ={}& \mathcal{C}\mathcal{N}(\boldsymbol{v}, \boldsymbol{z}) + \sum_d \mathcal{A}_d .
\end{align*}
Adding the old equation and the new quadratic term gives
\begin{align}
  \mathcal{D}_\nu(\boldsymbol{v} + \widetilde{\boldsymbol{z}})
  ={}& \boldsymbol{F} - \mathcal{C}\mathcal{S}_{\ell_*}\boldsymbol{F}_*
       - \mathcal{C}\PP\mathcal{S}_{\ell_*}\boldsymbol{\mu}
       + \mathcal{C}\boldsymbol{F}_{\boldsymbol{z}}\nonumber\\
  &+ \sum_d \boldsymbol{r}_d^* + \sum_d \mathcal{A}_d\nonumber\\
  &+ \PP\Div(\widetilde{\boldsymbol{z}}\otimes\widetilde{\boldsymbol{z}})
   - \mathcal{C}\PP\Div(\boldsymbol{z}\otimes\boldsymbol{z}).
  \label{eq:localres}
\end{align}
In particular, $\mathcal{C}$ stays to the left of the low-pass filters. For the last line use \eqref{eq:zz}, \eqref{eq:locz}, \eqref{eq:Cdual}, and, for a solenoidal $\boldsymbol{Y}$,
\[
  [\PP\Div(\boldsymbol{Y}\otimes\boldsymbol{Y})]_0
  + [\PP\Div(\boldsymbol{Y}\otimes\boldsymbol{Y})]_1
  \le \|\boldsymbol{Y}\|_2\|\nabla\boldsymbol{Y}\|_2 + \|\boldsymbol{Y}\|_2^2.
\]
For the sums and the projected error, \eqref{eq:smallC}, \eqref{eq:smalladvC}, \eqref{eq:Cdual}, and \eqref{eq:zerr} give
\begin{align*}
  &\sum_{i=0}^1 \biggl([\mathcal{C}\boldsymbol{F}_{\boldsymbol{z}}]_i
    + \sum_d \big([\boldsymbol{r}_d^*]_i + [\mathcal{A}_d]_i\big)\biggr)\\
  \sless{}& B^{-7/100} + \big(1 + \log(D/\ell_*)\big)B^{-1/10}
  \sless B^{-7/100}.
\end{align*}

It remains to identify the two leading sources. Almost everywhere,
\begin{equation}\label{eq:identityS}
  \mathcal{C}\boldsymbol{F} = \boldsymbol{F},\qquad
  \mathcal{C}\PP\boldsymbol{\mu} = \PP\boldsymbol{\mu}.
\end{equation}
When $\boldsymbol{F}$ is nonzero, \eqref{eq:rawF} supplies its compact input and $e > 2$, hence $\chi_* = 1$. For $\boldsymbol{\mu}$, the derivative of each amplitude vanishes almost everywhere on its zero set. A nonzero primary amplitude requires $e \ge 3/2$, and a nonzero compensating amplitude requires $e > 6\eta$. Thus $\chi_* = 1$ at almost every relevant time. The two input radii are at most $\beta_n R$ and $(\beta_n + 10\zeta)R$, respectively, by \eqref{eq:rawF} and \eqref{eq:inputpos}. Both are strictly smaller than $(\beta_n + 13\zeta)R$. Applying \eqref{eq:identityC} to these inputs proves \eqref{eq:identityS}. We obtain
\begin{align}
  \boldsymbol{F} - \mathcal{C}\mathcal{S}_{\ell_*}\boldsymbol{F}_*
  ={}& \mathcal{C}(\boldsymbol{F} - \mathcal{S}_{\ell_*}\boldsymbol{F}_*),\nonumber\\
  \PP\mathcal{S}_{\ell_*}\boldsymbol{\mu} - \mathcal{C}\PP\mathcal{S}_{\ell_*}\boldsymbol{\mu}
  ={}& (\mathrm{id} - \mathcal{C})\PP(\mathcal{S}_{\ell_*} - \mathrm{id})\boldsymbol{\mu}.
  \label{eq:filteredC}
\end{align}
For the first line, \eqref{eq:remainingF} holds by \eqref{eq:Dj} and \eqref{eq:floc}. For the second line the complete source is equivariant, and bounded overlap gives at almost every time
\[
  \|\boldsymbol{\mu}(t)\|_{\TV}
  \le \sum_{j:\, t \in \widetilde{I}_j} \|\boldsymbol{\mu}_j(t)\|_{\TV}
  \sless 1
\]
by \eqref{eq:mudata}. Set
\[
  \boldsymbol{G} = \boldsymbol{F} - \mathcal{S}_{\ell_*}\boldsymbol{F}_*,\qquad
  \boldsymbol{H} = (\mathcal{S}_{\ell_*} - \mathrm{id})\PP\boldsymbol{\mu}.
\]
The two fields are equivariant. By \eqref{eq:remainingF} and \eqref{eq:high},
\begin{align*}
  [\boldsymbol{G}]_0 + [\boldsymbol{H}]_0
  \sless{}& 1 + [\PP\boldsymbol{\mu}]_0 \sless 1,\\
  [\boldsymbol{G}]_1 + [\boldsymbol{H}]_1
  \sless{}& \ell_* + \ell_*[\PP\boldsymbol{\mu}]_0 \sless \ell_* .
\end{align*}
The right-hand sides of \eqref{eq:filteredC} are $\mathcal{C}\boldsymbol{G}$ and $(\mathrm{id} - \mathcal{C})\boldsymbol{H}$, since $\mathcal{S}_{\ell_*}$ commutes with $\PP$. Equation \eqref{eq:Cdual} therefore gives the same two bounds for their sum. This uses the full equivariant source before estimating the cutoff. We never interchange $\mathcal{C}$ and $\mathcal{S}_{\ell_*}$.

Set $\boldsymbol{v}^+ = \boldsymbol{v} + \widetilde{\boldsymbol{z}} + \boldsymbol{w}$. Equations \eqref{eq:localres} and \eqref{eq:filteredC} now show that
\begin{align*}
  \boldsymbol{F}^+
  ={}& \big(\mathcal{D}_\nu(\boldsymbol{v} + \widetilde{\boldsymbol{z}})
       + \PP\mathcal{S}_{\ell_*}\boldsymbol{\mu}\big)
       + \PP\Div\widetilde{\mathbf{R}}^{\rm mix} - \nu\Delta\boldsymbol{w}\\
  &+ \sum_k \PP\big(\boldsymbol{\psi}_k' - \mathcal{S}_{\ell_*}\boldsymbol{\mu}_k^{\rm pulse}\big)
   + \PP\Div\sum_k A_k^2\mathbf{Q}_{r_k,\boldsymbol{\xi}_k}(\cdot - \boldsymbol{X}_k).
\end{align*}
Here $\widetilde{\mathbf{R}}^{\rm mix}$ is \eqref{eq:mixdef} with $\widetilde{\boldsymbol{z}}$ in place of $\boldsymbol{z}$. Each pulse obeys \eqref{eq:center}, so the cancellation with the broad drift is exactly \eqref{eq:prod0}. The other product estimates \eqref{eq:prod1} to \eqref{eq:energycross} use separation of the new centers, their separation from the small old cores, and \eqref{eq:keepz}; these hold by the orbit construction and \eqref{eq:locz}. The bounds in \eqref{eq:viscprofile} and \eqref{eq:mod-bound} are per pulse and remain valid with at most $4m_0$ pulses from overlapping windows. Thus
\begin{gather*}
  [\boldsymbol{F}^+]_0 \sless 1,\qquad
  [\boldsymbol{F}^+]_1 \sless \ell_*,\\
  \|\Delta\boldsymbol{v}^+\|_1
  \le \|\Delta\boldsymbol{v}\|_1 + \|\Delta\boldsymbol{w}\|_1 + \|\Delta\widetilde{\boldsymbol{z}}\|_1
  \sless \sqrt{B}.
\end{gather*}
We have \eqref{eq:newinc} and \eqref{eq:newgrad} for the localized increment by \eqref{eq:w-norms}, \eqref{eq:energycross}, and \eqref{eq:locz}. For the energy use \eqref{eq:locen} as well. Exactly as in \eqref{eq:energy-final},
\[
  \big|\|\boldsymbol{v}^+\|_2^2 - \|\boldsymbol{v}\|_2^2 - M_0^2\big|
  \sless B^{-7/100} \le \eta/10.
\]
For $e \ge 8\eta$ the nominal remaining gap is $2\eta$. For $2\eta < e < 8\eta$ it lies in $[2\eta, 8\eta]$. At $e \le 2\eta$ the old velocity, the pulses, and $\mathcal{C}(t)$ vanish. This proves \eqref{eq:newgap} at every time. In the transition $2\eta < e < 5\eta$ there is no old velocity or new pulse; the term with $\chi_*'$ in \eqref{eq:linearC} still appears there.

Finally define the new input in normalized coordinates by
\begin{equation}\label{eq:gplus}
  \boldsymbol{v}^{\mathrm{c},+}
  = \boldsymbol{v}^{\mathrm{c}}
    + \sum_k A_k\,\boldsymbol{\psi}_{r_k,\boldsymbol{\xi}_k}^D(\cdot - \boldsymbol{X}_k)
    + \chi_*\,\mathcal{H}_{\widetilde{R}}\boldsymbol{z}.
\end{equation}
By \eqref{eq:periodic}, \eqref{eq:identityC}, and \eqref{eq:Ctime}, $\PP\boldsymbol{v}^{\mathrm{c},+} = \boldsymbol{v}^+$. The support of $\boldsymbol{v}^{\mathrm{c},+}$ is contained in $\overline{B}_{(\beta_n + 17\zeta)R}$ by \eqref{eq:ing}, \eqref{eq:inputpos}, and the segment support property. For $e \le 2\eta$ the input itself vanishes. The orbit sums and the last term are equivariant. The last term is locally Lipschitz in time into every $C^k$ by the argument preceding \eqref{eq:linearC}, applied before projection and summed over the finitely many bands. The constants here may depend on the step. All paths are Lipschitz on their full windows and their amplitudes vanish at the ends.

Restoring physical variables, put
\[
  \boldsymbol{v}_{n+1}^{\mathrm{c}}(s, \boldsymbol{y})
  = U_n\boldsymbol{v}^{\mathrm{c},+}(s/t_n^*, \boldsymbol{y}/L_n).
\]
Since $\beta_n + 17\zeta < \beta_{n+1}$, this proves \eqref{eq:ing} at the next step. The estimates \eqref{eq:stepclose} and \eqref{eq:lapclose} close all the remaining bounds with the original parameters. The sums \eqref{eq:qgain} and \eqref{eq:pgain}, the limit in \eqref{eq:weak}, and the argument for \eqref{eq:lower-tail} give \eqref{eq:profile} to \eqref{eq:rough}. At each fixed $s$, spatial distributional convergence gives
\[
  \curl\boldsymbol{v}_n(s) = \curl\boldsymbol{v}_n^{\mathrm{c}}(s)
  \longrightarrow \curl\boldsymbol{u}(s),\qquad
  \supp\curl\boldsymbol{u}(s) \subset \overline{B}_{(3/4)c\sqrt{E(s)}}.
\]
Indeed, every test supported off this closed ball annihilates every $\curl\boldsymbol{v}_n^{\mathrm{c}}(s)$. Translating the center back to $\boldsymbol{x}_0$ proves \eqref{eq:curl-supp}.
\end{proof}

\nontoc{AI acknowledgment}

The authors sought to understand whether convex integration for the three-dimensional Navier--Stokes equations could reach every spatial integrability exponent below the critical exponent $3$, while allowing the kinetic energy to be prescribed. The authors provided Codex with two unpublished manuscripts from their earlier research, hoping that the concentration mechanisms and localization techniques developed there might be useful in addressing this problem. A central difficulty is to control the cumulative effect of the forces generated by switching short vortex trajectories on and off without losing spatial integrability.

OpenAI's Codex (GPT-6) was used extensively to explore possible mechanisms and develop the construction. This included the selection of short trajectories of Hill's spherical vortex, the use of separate transport and heat evolution times to control the diffusion commutator, and the localization of vorticity. Codex also contributed substantially to deriving the estimates, identifying and addressing gaps in the arguments, reviewing the literature, and drafting the manuscript.

The authors formulated the research problem, directed successive examinations of the arguments, and revised the notation. Separate Codex sessions were used to scrutinize the proofs. Computer algebra and exact arithmetic were employed to check selected identities and exponent calculations.

\raggedbottom


\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{2pt plus 2pt}

\bibitem{AD}
  C.~Aistleitner and J.~Dick. Functions of bounded variation, signed measures, and a general Koksma-Hlawka inequality.
  \emph{Acta Arithmetica} 167 (2015), no.~2, 143-171.
  \href{https://doi.org/10.4064/aa167-2-4}{doi:10.4064/aa167-2-4}.

\bibitem{ABC}
  D. Albritton, E. Bru\`e, and M. Colombo. Non-uniqueness of Leray solutions of the forced Navier-Stokes equations.
    \emph{Annals of Mathematics} (2) 196 (2022), no.~1, 415-455.
  \href{https://doi.org/10.4007/annals.2022.196.1.3}{doi:10.4007/annals.2022.196.1.3}.

\bibitem{ABCg}
  D.~Albritton, E.~Bru\`e, and M.~Colombo. Gluing non-unique Navier-Stokes solutions.
  \emph{Annals of PDE} 9 (2023), no.~2, Paper No.~17.
  \href{https://doi.org/10.1007/s40818-023-00155-8}{doi:10.1007/s40818-023-00155-8}.

\bibitem{BCD}
  H.~Bahouri, J.-Y.~Chemin, and R.~Danchin. \emph{Fourier Analysis and Nonlinear Partial Differential Equations}.
  Grundlehren der mathematischen Wissenschaften, vol.~343, Springer, Heidelberg, 2011.
  \href{https://doi.org/10.1007/978-3-642-16830-7}{doi:10.1007/978-3-642-16830-7}.

\bibitem{BF}
  J.~Beck and T.~Fiala. ``Integer-making'' theorems.
  \emph{Discrete Applied Mathematics} 3 (1981), no.~1, 1-8.
  \href{https://doi.org/10.1016/0166-218X(81)90022-6}{doi:10.1016/0166-218X(81)90022-6}.

\bibitem{Bog}
  M.~E.~Bogovski\u{\i}. Solution of the first boundary value problem for the equation of continuity of an incompressible medium.
  \emph{Doklady Akademii Nauk SSSR} 248 (1979), no.~5, 1037-1040.
  \href{https://www.mathnet.ru/eng/dan43056}{Math-Net.Ru: dan43056}.

\bibitem{BP}
  J.~Bourgain and N.~Pavlovi\'c. Ill-posedness of the Navier-Stokes equations in a critical space in 3D.
  \emph{Journal of Functional Analysis} 255 (2008), no.~9, 2233-2247.
  \href{https://doi.org/10.1016/j.jfa.2008.07.008}{doi:10.1016/j.jfa.2008.07.008}.

\bibitem{BCK}
  E.~Bru\`e, M.~Colombo, and A.~Kumar. Flexibility of two-dimensional Euler flows with integrable vorticity.
  \emph{Duke Mathematical Journal} 175 (2026), no.~9, 1593-1647.
  \href{https://doi.org/10.1215/00127094-2025-0056}{doi:10.1215/00127094-2025-0056}.

\bibitem{BCV}
  T.~Buckmaster, M.~Colombo, and V.~Vicol.
  Wild solutions of the Navier-Stokes equations whose singular sets in time have Hausdorff dimension strictly less than \(1\).
  \emph{Journal of the European Mathematical Society} 24 (2022), no.~9, 3333-3378.
  \href{https://doi.org/10.4171/JEMS/1162}{doi:10.4171/JEMS/1162}.

\bibitem{BDSV}
  T.~Buckmaster, C.~De~Lellis, L.~Sz\'ekelyhidi,~Jr., and V.~Vicol. Onsager's conjecture for admissible weak solutions.
  \emph{Communications on Pure and Applied Mathematics} 72 (2019), no.~2, 229-274.
  \href{https://doi.org/10.1002/cpa.21781}{doi:10.1002/cpa.21781}.

\bibitem{BV}
  T.~Buckmaster and V.~Vicol.
  Nonuniqueness of weak solutions to the Navier-Stokes equation.
  \emph{Annals of Mathematics} (2) 189 (2019), no.~1, 101-144.
  \href{https://doi.org/10.4007/annals.2019.189.1.3}{doi:10.4007/annals.2019.189.1.3}. 
  \href{https://arxiv.org/abs/1709.10033}{arXiv:1709.10033}.

\bibitem{BVS}
  T.~Buckmaster and V.~Vicol. Convex integration and phenomenologies in turbulence.
  \emph{EMS Surveys in Mathematical Sciences} 6 (2019), no.~1/2, 173-263.
  \href{https://doi.org/10.4171/EMSS/34}{doi:10.4171/EMSS/34}.

\bibitem{CKN}
  L.~Caffarelli, R.~Kohn, and L.~Nirenberg. Partial regularity of suitable weak solutions of the Navier-Stokes equations.
  \emph{Communications on Pure and Applied Mathematics} 35 (1982), no.~6, 771-831.
  \href{https://doi.org/10.1002/cpa.3160350604}{doi:10.1002/cpa.3160350604}.

\bibitem{CLY}
  Z.~Chen, S.~Liu, and Z.~Yin. Uniqueness and non-uniqueness of smooth solutions to the incompressible Navier-Stokes equations in critical Besov spaces \(\dot B^{-1}_{\infty,q}\).
  Preprint, 2026.
  \href{https://arxiv.org/abs/2611.25612}{arXiv:2611.25612}.

\bibitem{CDP}
  A.~Cheskidov, M.~Dai, and S.~Palasek. Instantaneous Type I blow-up and non-uniqueness of smooth solutions of the Navier-Stokes equations.
  Preprint, 2025.
  \href{https://arxiv.org/abs/2511.09556}{arXiv:2511.09556}.

\bibitem{CL}
  A.~Cheskidov and X.~Luo.
  Sharp nonuniqueness for the Navier-Stokes equations.
  \emph{Inventiones Mathematicae} 229 (2022), no.~3, 987-1054.
  \href{https://doi.org/10.1007/s00222-022-01116-x}{doi:10.1007/s00222-022-01116-x}. 
  \href{https://arxiv.org/abs/2009.06596}{arXiv:2009.06596}.

\bibitem{CLtwo}
  A.~Cheskidov and X.~Luo.
  \(L^2\)-critical nonuniqueness for the 2D Navier-Stokes equations.
  \emph{Annals of PDE} 9 (2023), no.~2, Paper No.~13, 56~pp.
  \href{https://doi.org/10.1007/s40818-023-00154-9}{doi:10.1007/s40818-023-00154-9}.

\bibitem{CZZ}
  A.~Cheskidov, Z.~Zeng, and D.~Zhang. Existence and non-uniqueness of weak solutions with continuous energy to the 3D deterministic and stochastic Navier-Stokes equations.
  \emph{Advances in Mathematics} 490 (2026), Paper No.~110845.
  \href{https://doi.org/10.1016/j.aim.2026.110845}{doi:10.1016/j.aim.2026.110845}.

\bibitem{Choi}
  K.~Choi. Stability of Hill's spherical vortex.
  \emph{Communications on Pure and Applied Mathematics} 77 (2024), no.~1, 52-138.
  \href{https://doi.org/10.1002/cpa.22134}{doi:10.1002/cpa.22134}.

\bibitem{CP}
  M.~P.~Coiculescu and S.~Palasek.
  Non-uniqueness of smooth solutions of the Navier-Stokes equations from critical data.
  \emph{Inventiones Mathematicae} 244 (2026), no.~1, 165-219.
  \href{https://doi.org/10.1007/s00222-025-01396-z}{doi:10.1007/s00222-025-01396-z}.

\bibitem{CDR}
  M.~Colombo, C.~De~Lellis, and L.~De~Rosa.
  Ill-posedness of Leray solutions for the hypodissipative Navier-Stokes equations.
  \emph{Communications in Mathematical Physics} 362 (2018), no.~2, 659-688.
  \href{https://doi.org/10.1007/s00220-018-3177-x}{doi:10.1007/s00220-018-3177-x}.

\bibitem{CET}
  P.~Constantin, W.~E, and E.~S.~Titi. Onsager's conjecture on the energy conservation for solutions of Euler's equation.
  \emph{Communications in Mathematical Physics} 165 (1994), no.~1, 207-209.
  \href{https://doi.org/10.1007/BF02099744}{doi:10.1007/BF02099744}.

\bibitem{CM}
  M.~Costabel and A.~McIntosh. On Bogovski\u{\i} and regularized Poincar\'e integral operators for de Rham complexes on Lipschitz domains.
  \emph{Mathematische Zeitschrift} 265 (2010), no.~2, 297-320.
  \href{https://doi.org/10.1007/s00209-009-0517-8}{doi:10.1007/s00209-009-0517-8}.

\bibitem{DS}
  S.~Daneri and L.~Sz\'ekelyhidi,~Jr.
  Non-uniqueness and \(h\)-principle for H\"older-continuous weak solutions of the Euler equations.
  \emph{Archive for Rational Mechanics and Analysis} 224 (2017), no.~2, 471-514.
  \href{https://doi.org/10.1007/s00205-017-1081-8}{doi:10.1007/s00205-017-1081-8}.

\bibitem{DL09}
  C.~De~Lellis and L.~Sz\'ekelyhidi,~Jr.
  The Euler equations as a differential inclusion.
  \emph{Annals of Mathematics} (2) 170 (2009), no.~3, 1417-1436.
  \href{https://doi.org/10.4007/annals.2009.170.1417}{doi:10.4007/annals.2009.170.1417}.

\bibitem{DL10}
  C.~De~Lellis and L.~Sz\'ekelyhidi,~Jr.
  On admissibility criteria for weak solutions of the Euler equations.
  \emph{Archive for Rational Mechanics and Analysis} 195 (2010), no.~1, 225-260.
  \href{https://doi.org/10.1007/s00205-008-0201-x}{doi:10.1007/s00205-008-0201-x}.

\bibitem{DL12}
  C.~De~Lellis and L.~Sz\'ekelyhidi,~Jr.
  The \(h\)-principle and the equations of fluid dynamics.
  \emph{Bulletin of the American Mathematical Society (N.S.)} 49 (2012), no.~3, 347-375.
  \href{https://doi.org/10.1090/S0273-0979-2012-01376-9}{doi:10.1090/S0273-0979-2012-01376-9}.

\bibitem{DL13}
  C.~De~Lellis and L.~Sz\'ekelyhidi,~Jr.
  Dissipative continuous Euler flows.
  \emph{Inventiones Mathematicae} 193 (2013), no.~2, 377-407.
  \href{https://doi.org/10.1007/s00222-012-0429-9}{doi:10.1007/s00222-012-0429-9}.

\bibitem{DL22}
  C.~De~Lellis and L.~Sz\'ekelyhidi,~Jr.
  Weak stability and closure in turbulence.
  \emph{Philosophical Transactions of the Royal Society A} 380 (2022), no.~2218, Paper No.~20210091, 19~pp.
  \href{https://doi.org/10.1098/rsta.2021.0091}{doi:10.1098/rsta.2021.0091}.

\bibitem{DM}
  R.~J.~DiPerna and A.~J.~Majda.
  Oscillations and concentrations in weak solutions of the incompressible fluid equations.
  \emph{Communications in Mathematical Physics} 108 (1987), no.~4, 667-689.
  \href{https://doi.org/10.1007/BF01214424}{doi:10.1007/BF01214424}.

\bibitem{Doerr}
  B.~Doerr. Roundings respecting hard constraints.
  \emph{Theory of Computing Systems} 40 (2007), no.~4, 467-483.
  \href{https://doi.org/10.1007/s00224-006-1318-7}{doi:10.1007/s00224-006-1318-7}.

\bibitem{EPT}
  A.~Enciso, J.~Pe\~nafiel-Tom\'as, and D.~Peralta-Salas.
  An extension theorem for weak solutions of the 3d incompressible Euler equations and applications to singular flows.
  \emph{Forum of Mathematics, Pi} 13 (2025), Paper No.~e21.
  \href{https://doi.org/10.1017/fmp.2025.10012}{doi:10.1017/fmp.2025.10012}.

\bibitem{ESS}
  L.~Escauriaza, G.~A.~Seregin, and V.~\v{S}ver\'ak. \(L_{3,\infty}\)-solutions of the Navier-Stokes equations and backward uniqueness.
  \emph{Russian Mathematical Surveys} 58 (2003), no.~2, 211-250.
  \href{https://doi.org/10.1070/RM2003v058n02ABEH000609}{doi:10.1070/RM2003v058n02ABEH000609}.

\bibitem{FJR}
  E.~B.~Fabes, B.~F.~Jones, and N.~M.~Rivi\`ere.
  The initial value problem for the Navier-Stokes equations with data in \(L^p\).
  \emph{Archive for Rational Mechanics and Analysis} 45 (1972), 222-240.
  \href{https://doi.org/10.1007/BF00281533}{doi:10.1007/BF00281533}.

\bibitem{FT}
  A.~Friedman and B.~Turkington. Vortex rings: existence and asymptotic estimates.
  \emph{Transactions of the American Mathematical Society} 268 (1981), no.~1, 1-37.
  \href{https://doi.org/10.1090/S0002-9947-1981-0628444-6}{doi:10.1090/S0002-9947-1981-0628444-6}.

\bibitem{Fujii}
  M.~Fujii. Sharp non-uniqueness for the Navier-Stokes equations in scaling critical spaces.
  Preprint, 2026.
  \href{https://arxiv.org/abs/2602.19846}{arXiv:2602.19846}.

\bibitem{FK}
  H.~Fujita and T.~Kato. On the Navier-Stokes initial value problem. I.
  \emph{Archive for Rational Mechanics and Analysis} 16 (1964), no.~4, 269-315.
  \href{https://doi.org/10.1007/BF00276188}{doi:10.1007/BF00276188}.

\bibitem{FLRT}
  G.~Furioli, P.~G.~Lemari\'e-Rieusset, and E.~Terraneo.
  Unicit\'e dans \(L^3(\mathbb{R}^3)\) et d'autres espaces fonctionnels limites pour Navier-Stokes.
  \emph{Revista Matem\'atica Iberoamericana} 16 (2000), no.~3, 605-667.
  \href{https://doi.org/10.4171/rmi/286}{doi:10.4171/rmi/286}.

\bibitem{Galdi}
  G. P. Galdi. \emph{An Introduction to the Mathematical Theory of the Navier-Stokes Equations: Steady-State Problems}.
    Second edition, Springer Monographs in Mathematics, Springer, New York, 2011.
  \href{https://doi.org/10.1007/978-0-387-09620-9}{doi:10.1007/978-0-387-09620-9}.

\bibitem{George}
  R.~J.~George, C.~Yang, P.~Song, T.~Y.~Hou, and A.~Anandkumar. Formalizing Leray-Hopf nonuniqueness for the unforced Navier-Stokes equations.
  Preprint, 2026.
  \href{https://arxiv.org/abs/2612.04720}{arXiv:2612.04720}.

\bibitem{Giga}
  Y. Giga. Solutions for semilinear parabolic equations in \(L^p\) and regularity of weak solutions of the Navier-Stokes system.
    \emph{Journal of Differential Equations} 62 (1986), no.~2, 186-212.
  \href{https://doi.org/10.1016/0022-0396(86)90096-3}{doi:10.1016/0022-0396(86)90096-3}.

\bibitem{Hill}
  M.~J.~M.~Hill. On a spherical vortex.
  \emph{Philosophical Transactions of the Royal Society of London, Series A} 185 (1894), 213-245.
  \href{https://doi.org/10.1098/rsta.1894.0006}{doi:10.1098/rsta.1894.0006}.

\bibitem{Hopf}
  E.~Hopf.
  \"Uber die Anfangswertaufgabe f\"ur die hydrodynamischen Grundgleichungen.
  \emph{Mathematische Nachrichten} 4 (1950), 213-231.
  \href{https://doi.org/10.1002/mana.3210040121}{doi:10.1002/mana.3210040121}.

\bibitem{HQSZ}
  T.~Y.~Hou, X.~Qin, P.~Song, and W.~Zhang. A viscous cascade construction of nonunique Leray-Hopf solutions to the unforced 3D Navier-Stokes equations.
  Preprint, 2026.
  \href{https://arxiv.org/abs/2611.06117}{arXiv:2611.06117}.

\bibitem{HWY}
  T.~Hou, Y.~Wang, and C.~Yang. Nonuniqueness of Leray-Hopf solutions to the unforced incompressible 3D Navier-Stokes equation.
  Preprint, 2025.
  \href{https://arxiv.org/abs/2509.25116}{arXiv:2509.25116}.

\bibitem{Isett}
  P.~Isett.
  A proof of Onsager's conjecture.
  \emph{Annals of Mathematics} (2) 188 (2018), no.~3, 871-963.
  \href{https://doi.org/10.4007/annals.2018.188.3.4}{doi:10.4007/annals.2018.188.3.4}.

\bibitem{IO}
  P.~Isett and S.-J.~Oh.
  On nonperiodic Euler flows with H\"older regularity.
  \emph{Archive for Rational Mechanics and Analysis} 221 (2016), no.~2, 725-804.
  \href{https://doi.org/10.1007/s00205-016-0973-3}{doi:10.1007/s00205-016-0973-3}.

\bibitem{JS}
  H. Jia and V. \v{S}ver\'ak. Local-in-space estimates near initial time for weak solutions of the Navier-Stokes equations and forward self-similar solutions.
    \emph{Inventiones Mathematicae} 196 (2014), no.~1, 233-265.
  \href{https://doi.org/10.1007/s00222-013-0468-x}{doi:10.1007/s00222-013-0468-x}.

\bibitem{JSb}
  H. Jia and V. \v{S}ver\'ak. Are the incompressible 3d Navier-Stokes equations locally ill-posed in the natural energy space?
    \emph{Journal of Functional Analysis} 268 (2015), no.~12, 3734-3766.
  \href{https://doi.org/10.1016/j.jfa.2015.04.006}{doi:10.1016/j.jfa.2015.04.006}.

\bibitem{Kato}
  T. Kato. Strong \(L^p\)-solutions of the Navier-Stokes equation in \(\mathbb R^m\), with applications to weak solutions.
    \emph{Mathematische Zeitschrift} 187 (1984), no.~4, 471-480.
  \href{https://doi.org/10.1007/BF01174182}{doi:10.1007/BF01174182}.

\bibitem{KT}
  H. Koch and D. Tataru. Well-posedness for the Navier-Stokes equations.
    \emph{Advances in Mathematics} 157 (2001), no.~1, 22-35.
  \href{https://doi.org/10.1006/aima.2000.1937}{doi:10.1006/aima.2000.1937}.

\bibitem{Leray}
  J. Leray. Sur le mouvement d'un liquide visqueux emplissant l'espace.
    \emph{Acta Mathematica} 63 (1934), 193-248.
  \href{https://doi.org/10.1007/BF02547354}{doi:10.1007/BF02547354}.

\bibitem{Li}
  X.~Li.
  Space-time localized nonuniqueness for the inhomogeneous Navier-Stokes equations.
  Preprint, 2026.
  \href{https://arxiv.org/abs/2610.28130}{arXiv:2610.28130}.

\bibitem{LQZZ}
  Y.~Li, P.~Qu, Z.~Zeng, and D.~Zhang. Sharp non-uniqueness for the 3D hyperdissipative Navier-Stokes equations: beyond the Lions exponent.
  \emph{Journal de Math\'ematiques Pures et Appliqu\'ees} (9) 190 (2024), Paper No.~103602.
  \href{https://doi.org/10.1016/j.matpur.2024.103602}{doi:10.1016/j.matpur.2024.103602}.

\bibitem{LM}
  P.-L.~Lions and N.~Masmoudi.
  Uniqueness of mild solutions of the Navier-Stokes system in \(L^N\).
  \emph{Communications in Partial Differential Equations} 26 (2001), no.~11-12, 2211-2226.
  \href{https://doi.org/10.1081/PDE-100107819}{doi:10.1081/PDE-100107819}.

\bibitem{LT}
  T.~Luo and E.~S.~Titi. Non-uniqueness of weak solutions to hyperviscous Navier-Stokes equations: on sharpness of J.-L.~Lions exponent.
  \emph{Calculus of Variations and Partial Differential Equations} 59 (2020), no.~3, Paper No.~92.
  \href{https://doi.org/10.1007/s00526-020-01742-4}{doi:10.1007/s00526-020-01742-4}.

\bibitem{Luo}
  X.~Luo.
  Stationary solutions and nonuniqueness of weak solutions for the Navier-Stokes equations in high dimensions.
  \emph{Archive for Rational Mechanics and Analysis} 233 (2019), no.~2, 701-747.
  \href{https://doi.org/10.1007/s00205-019-01366-9}{doi:10.1007/s00205-019-01366-9}.

\bibitem{MNY}
  C.~Miao, Y.~Nie, and W.~Ye.
  Non-uniqueness of weak solutions to the Navier-Stokes equations in \(\mathbb{R}^3\).
  \emph{Journal de Math\'ematiques Pures et Appliqu\'ees} (9) 212 (2026), Paper No.~103920.
  \href{https://doi.org/10.1016/j.matpur.2026.103920}{doi:10.1016/j.matpur.2026.103920}.

\bibitem{MNYs}
  C.~Miao, Y.~Nie, and W.~Ye. Sharp non-uniqueness for the Navier-Stokes equations in \(\mathbb R^3\).
  Preprint, 2024.
  \href{https://arxiv.org/abs/2412.09637}{arXiv:2412.09637}.

\bibitem{MNYtwo}
  C.~Miao, Y.~Nie, and W.~Ye. Non-uniqueness of smooth solutions to the Navier-Stokes equations on torus \(\mathbb T^2\).
  Preprint, 2026.
  \href{https://arxiv.org/abs/2602.19074}{arXiv:2602.19074}.

\bibitem{MZ}
  C.~Miao and Z.~Zhao. Nonuniqueness analysis on the Navier-Stokes equation in \(C_t L^q\) space.
  Preprint, 2025.
  \href{https://arxiv.org/abs/2501.09698}{arXiv:2501.09698}.

\bibitem{MS}
  S.~Modena and L.~Sz\'ekelyhidi,~Jr.
  Non-uniqueness for the transport equation with Sobolev vector fields.
  \emph{Annals of PDE} 4 (2018), no.~2, Paper No.~18, 38~pp.
  \href{https://doi.org/10.1007/s40818-018-0056-x}{doi:10.1007/s40818-018-0056-x}.

\bibitem{NW}
  Q.-H.~Nguyen and Z.~Wang. Flexibility for the three-dimensional Navier-Stokes equations via moving Hill vortices.
  Preprint, 2026.
  \href{https://arxiv.org/abs/2608.20068}{arXiv:2608.20068}.

\bibitem{OT}
  T.~Okabe and Y.~Tsutsui. Remark on the strong solvability of the Navier-Stokes equations in the weak \(L^n\) space.
  \emph{Mathematische Annalen} 383 (2022), no.~3-4, 1353-1390.
  \href{https://doi.org/10.1007/s00208-021-02236-0}{doi:10.1007/s00208-021-02236-0}.

\bibitem{Ons}
  L.~Onsager. Statistical hydrodynamics.
  \emph{Il Nuovo Cimento} 6 (1949), suppl.~2, 279-287.
  \href{https://doi.org/10.1007/BF02780991}{doi:10.1007/BF02780991}.

\bibitem{Prodi}
  G.~Prodi.
  Un teorema di unicit\`a per le equazioni di Navier-Stokes.
  \emph{Annali di Matematica Pura ed Applicata} (4) 48 (1959), 173-182.
  \href{https://doi.org/10.1007/BF02410664}{doi:10.1007/BF02410664}.

\bibitem{Raita}
  B.~Rai\c{t}\u{a}.
  Potentials for \(\mathscr{A}\)-quasiconvexity.
  \emph{Calculus of Variations and Partial Differential Equations} 58 (2019), no.~3, Paper No.~105, 16~pp.
  \href{https://doi.org/10.1007/s00526-019-1544-x}{doi:10.1007/s00526-019-1544-x}.

\bibitem{SS}
  G.~Sattig and L.~Sz\'ekelyhidi,~Jr.
  The Baire category method for intermittent convex integration.
  \emph{Acta Mathematica Hungarica} 171 (2023), no.~1, 88-106.
  \href{https://doi.org/10.1007/s10474-023-01380-0}{doi:10.1007/s10474-023-01380-0}.

\bibitem{Sch}
  V.~Scheffer.
  An inviscid flow with compact support in space-time.
  \emph{Journal of Geometric Analysis} 3 (1993), no.~4, 343-401.
  \href{https://doi.org/10.1007/BF02921318}{doi:10.1007/BF02921318}.

\bibitem{Serrin}
  J.~Serrin. On the interior regularity of weak solutions of the Navier-Stokes equations.
  \emph{Archive for Rational Mechanics and Analysis} 9 (1962), 187-195.
  \href{https://doi.org/10.1007/BF00253344}{doi:10.1007/BF00253344}.

\bibitem{Shn}
  A.~Shnirelman.
  On the nonuniqueness of weak solution of the Euler equation.
  \emph{Communications on Pure and Applied Mathematics} 50 (1997), no.~12, 1261-1286.
  \href{https://doi.org/10.1002/(SICI)1097-0312(199712)50:12\%3C1261::AID-CPA3\%3E3.0.CO;2-6}{Publisher record}.

\bibitem{SW}
  L.~Sz\'ekelyhidi,~Jr. and E.~Wiedemann.
  Young measures generated by ideal incompressible fluid flows.
  \emph{Archive for Rational Mechanics and Analysis} 206 (2012), no.~1, 333-366.
  \href{https://doi.org/10.1007/s00205-012-0540-5}{doi:10.1007/s00205-012-0540-5}.

\bibitem{Zhao}
  X.~Zhao.
  Compactly supported finite-energy stationary solutions of the three-dimensional Navier-Stokes equations.
  Preprint, 2026.
  \href{https://arxiv.org/abs/2608.17383}{arXiv:2608.17383}.

\end{thebibliography}
\end{document}